\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\newtheorem{theorem}[lemma]{Theorem}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\Gen}{\mathfrak G}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\ex}{\operatorname{exp}}
\newcommand{\D}{\mathcal D}
\title[Genus quotients by discriminant]{Prescribed genus quotients by discriminant and independent class group quotients in division fields}
\hypersetup{pdftitle={Prescribed genus quotients by discriminant and independent class group quotients in division fields},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
For abelian extensions of the rationals with fixed group \(D\) ordered by discriminant, let \(p\) be the least prime dividing \(|D|\). We compute the limiting law of the image of multiplication by \(p\) on the ordinary genus group. The limiting probability of a prescribed finite abelian quotient is one for elementary \(p\)-groups, strictly between zero and one for other groups of exponent dividing the exponent of \(D\), and zero otherwise. We prove a uniform absolute approximation for growing targets by separating the Gaussian fluctuation of the elementary rank from the remaining group and the signature. For fixed Galois group we also obtain a relative asymptotic for rare quotients up to a sharp first-order discriminant threshold, with a correction from the remaining discriminant budget. All fixed homomorphism moments of the reduced group are finite sums of Euler products after normalization. Writing \(M=\log\log X\) for discriminant bound \(X\), we allow the order \(d\) of the Galois group to vary with fixed least prime \(p\) and \(p^s\log^2(2dM)=o(M)\), where \(s\) is its \(p\)-rank. For groups of exponent \(p^2\) with growing rank we obtain independent normal limits for the first two ranks, including wild inertia. For growing \(p\)-rank we give a joint Gaussian approximation for all primary layers, including mixed exponents that can grow faster than any fixed power of the rank. For \(2\)-groups of rank \(s\) we allow exponent \(2^k\) with \(k=o(s)\). The argument separates the kernel correction exactly and compares boxes by distance from the top of each primary chain. Higher ranks can remain correlated even for exponent eight. Over a fixed base of coprime discriminant we retain an independent norm quotient. Applications include elliptic division fields and a cyclic quartic distribution.
Several large cyclic factors allow exponent lengths beyond the rank. With one long dyadic factor we characterize the Gaussian range by an explicit prime sum and prove stabilization of the doubled genus group when the length exceeds the rank by a diverging amount.
For one long cyclic factor at any prime \(p\), we approximate the joint law of high ranks in total variation. At exponent length \((p-1)s\), convergence of a single rank is equivalent to finiteness of the primes \(1+up^t\) for each fixed positive multiplier \(u\). A separate normal law for the genus rank holds in a thin family with prescribed elliptic rank growth and simultaneous class group quotients.
For a moving upper endpoint we characterize convergence by whether at most one bounded multiplier supplies a prime and whether that prime can generate the top factor. We give arbitrarily long runs of small upper ranks along arithmetic progressions.
All subsequential laws at the transition admit a description by prime indicators with a uniform truncation bound. We also obtain growing runs of small exponents.
A recurrent pair of multipliers forces infinitely many nonzero limit laws accumulating at zero. We characterize the finite alternative and give simultaneous congruence obstructions.
Positive upper Banach density of prime occurrences for any fixed candidate forces continuum many joint limit laws. We give a countable-fiber theorem for the conditioned profile distribution.
On recurrent profiles the law recovers every lower row and leaves only finitely many choices at the top.
The multipliers giving any fixed positive upper Banach frequency are sparse in every translated interval. We bound every positive moment of the simultaneous local obstruction.

For \(k\) joint tests with multivariate polynomial exponents we bound moments of every order uniformly over arithmetic progressions of multipliers. On intervals of length \(H\) the proportion above frequency \(\delta\) is at most \(C\exp(-ct/\log(2+t))\) with \(t=\delta^{1/k}\log(2H)\). The proof chooses a separate cutoff for each sampled vector of exponents.

\end{abstract}
\maketitle
\enlargethispage{4pt}\tableofcontents
\section{Introduction}
A large genus number does not distinguish independent factors of order two from factors of order four. We study the quotient problem for genus groups and keep that quotient beside an existing class group when the base changes.

We use the ordinary genus field of \(K/\Q\), the maximal extension of \(K\) abelian over \(\Q\), unramified at finite primes of \(K\) and split at its real places. Write \(\Gen(K)\) for its Galois group over \(K\). This is the absolute abelian construction of genus theory, studied by Fr\"ohlich \cite{froh}. Our convention agrees with Frei, Loughran and Newton \cite[Definition 1.1]{fln}, who study genus numbers with conductor ordering. We use discriminant ordering. The total counting scale is the abelian scale of Wright \cite{wright}. We prove the formula needed below including constants for individual patterns of ramification.

In the work on strict Selmer groups \cite[Theorems F and G]{strict}, a quotient with many cyclic factors comes from simultaneous restrictions of cohomology classes. Here a separate quotient comes from ramification at new primes. A disjointness argument permits both quotients at once, even when their orders have common prime factors. The division field application distinguishes the input on the base from the new ramification contribution.

\subsection{Notation and main results}
Use \(\log\) for the natural logarithm and \(\log_p\) for logarithms to base \(p\). Write \(\ex A\) for the exponent of a finite abelian group \(A\), with \(\ex 0=1\). Write \(C_e=\Z/e\Z\), use additive notation for finite abelian groups, and write \(U\twoheadrightarrow A\) as a condition meaning that some surjective homomorphism exists. In particular \(pU=\{pu:u\in U\}\), including the prime-to-\(p\) part. Fix a nontrivial finite abelian group \(D\) and put
\[
 d=|D|,\quad n=\ex D,\quad p=\min\{\ell:\ell\text{ prime},\ \ell\mid d\},
\]
\[
 V=D[p],\quad s=\dim_{\F_p}V,\quad
 a=d(1-1/p),\quad h=\frac{p^s-1}{p-1}.
\]
Let \(S\) be any finite set of rational primes, possibly empty. Let \(\mathcal K(X)\) be the set of fields \(K/\Q\) with Galois group isomorphic to \(D\), unramified at \(S\) and with \(\D_K=|\disc K|\le X\). We count fields without choosing an isomorphism. Write \(\Pr_X\) for uniform probability on this set when nonempty, \(\mathcal L_X\) for its induced laws and \(\mathcal L\) for the distribution in a specified probability model. A point mass at \(g\) is denoted by \(\delta_g\). All parameters \(D,S\) and all target groups are fixed in limits unless otherwise specified.

\begin{introtheorem}[Law of the remaining elementary divisors]\label{law}
There is an explicit constant \(c(D,S)>0\) such that
\[
 \#\mathcal K(X)\sim c(D,S)X^{1/a}(\log X)^{h-1}.
\]
Index the local ramification patterns of Section~\ref{patterns}
by \(\theta\). Each admissible pattern has a group \(U_\theta\)
and a positive weight \(w_\theta\) as constructed there.
On this set with uniform probability, \(p\Gen(K)\) converges in total variation on isomorphism classes of finite abelian groups to the law
\[
 \frac{\displaystyle\sum_{\theta\ \mathrm{admissible}}
          w_\theta\,\delta_{[pU_\theta]}}
      {\displaystyle\sum_{\theta\ \mathrm{admissible}}w_\theta}.
\]
The weights are summable. For each fixed \(r\), with probability tending to one, \(\Gen(K)\) has \(C_p^r\) as a direct summand.
\abcproof{prooflaw}
\end{introtheorem}

\begin{introtheorem}[Prescribed finite quotient]\label{targets}
For each finite abelian group \(A\) the limiting proportion \(P_{D,S}(A)\) with \(\Gen(K)\twoheadrightarrow A\) exists. It is the probability in Theorem~\ref{law} of the event \(pU_\theta\twoheadrightarrow pA\). More precisely,
\[
 \begin{array}{rl}
 P_{D,S}(A)=1 &\text{if }\ex A\mid p,\\
 0<P_{D,S}(A)<1 &\text{if }\ex A\mid n\text{ and }\ex A\nmid p,\\
 P_{D,S}(A)=0 &\text{if }\ex A\nmid n .
 \end{array}
\]
In the last case no such genus quotient occurs.
\abcproof{prooftargets}
\end{introtheorem}

\begin{introtheorem}[An independent norm component]\label{base}
Write \(\Cl(B)\) for the ordinary ideal class group and \(\D_B\) for the absolute discriminant of a number field \(B\). Let \(B\) be any number field of degree \(b\) and enlarge \(S\) to contain the primes ramified in \(B\). For every field in this family \(J=BK\) has degree \(bd\) and there is a surjection
\[
 \Cl(J)\twoheadrightarrow\Cl(B)\oplus\Gen(K)
\]
with first map the norm. In particular its norm kernel surjects onto \(\Gen(K)\). For \(\ex A\mid n\), the number of distinct \(J\) with \(\D_J\le X\) arising from the condition \(\Gen(K)\twoheadrightarrow A\) is asymptotic to
\[
 c(D,S)\,P_{D,S}(A)\,\D_B^{-d/(ab)}
 b^{1-h}X^{1/(ab)}(\log X)^{h-1}.
\]
These fields also have \(\Cl(J)\twoheadrightarrow\Cl(B)\oplus A\).
\abcproof{proofbase}
\end{introtheorem}
The criterion is exact for the specified genus source. Other unramified extensions can supply quotients not detected here.

The application below uses a separate input for the base field.
It works unchanged for any \(F,E,N,c\) for which the first summand
shown is a quotient of \(\Cl(F(E[N]))\), where \(2m\) may be
replaced by its prescribed multiplicity.
\begin{introcorollary}[Division fields]\label{ell}
Let \(E:y^2=x^3+x+2\), let \(F\) be a degree \(2^m\) field in Theorem A or D of \cite{seven}, and fix \(N\ge1\). Write \(E[N]\) for the geometric \(N\)-torsion. Take \(B=F(E[N])\) and \(S\) as in Theorem~\ref{base}. For every \(A\) of exponent dividing \(n\), the family counted there satisfies
\[
 \Cl\big((FK)(E[N])\big)\twoheadrightarrow
 (C_{N/\gcd(N,2^c)})^{2m}\oplus A ,
\]
where \(c=3\) for Theorem A and \(c=2\) for Theorem D. For any target of exponent \(e>1\), one can use \(D=C_e\), of relative degree \(e\) independent of the number of generators of \(A\). This is the smallest relative degree for producing \(A\) through the genus component in Theorem~\ref{base}.
\abcproof{app}
\end{introcorollary}

\begin{introtheorem}[Uniform approximation over all quotient targets]\label{moving}
Put \(m_X=h\log\log X\), \(r_p(G)=\dim_{\F_p}(G/pG)\), and write \(\Phi\) for the standard normal distribution function. Let \(\nu\) be the probability measure of Theorem~\ref{law}, and let \(H\) have law \(\nu\). Then
\[
\begin{split}
\sup_A\bigg|\Pr_X(\Gen(K)\twoheadrightarrow A)
 &-\Pr(H\twoheadrightarrow pA)
 \left(1-\Phi\left(\frac{r_p(A)-m_X}{\sqrt{m_X}}\right)\right)\bigg|
 \longrightarrow 0 .
\end{split}
\]
Here the supremum ranges over all finite abelian groups, including groups that vary with \(X\). The same holds on each signature of positive limiting mass. Moreover the convergence of Theorem~\ref{law} holds in the stronger norm \(\sum_G |G|^u|\nu_X(G)-\nu(G)|\) for every fixed real \(u\ge0\), where \(\nu_X\) denotes the empirical law of \(p\Gen(K)\).
\abcproof{movingproof}
\end{introtheorem}
For example, for \(A=C_p^{\lfloor m_X+x\sqrt{m_X}\rfloor}\) with \(x\) fixed, the limit is \(1-\Phi(x)\). If the higher elementary divisors of the target are fixed, this factor is multiplied by the corresponding probability from Theorem~\ref{targets}. The absolute approximation alone gives no relative error estimate at vanishing probabilities. Theorem~\ref{rare20} below supplies one when the reduced target is rare and the number of elementary factors of order exactly \(p\) stays below the upper edge of the central range. For example, in cyclic quartic fields the formula of Corollary~\ref{quartic} remains relatively accurate for \(C_4^r\) up to any fixed fraction below \(r=\log X/(3\log\log X)\). Above any fixed multiple greater than one of this scale, such quotients are impossible.

Miller \cite{miller} proves an Erd\H{o}s--Kac theorem for the number of ramified primes in abelian extensions over general number fields. Our application needs the Gaussian variable jointly with a discrete group and the signature. We give the fixed-pattern argument over \(\Q\) to explain the independence and the uniformity in the target. The local choices are separated before taking this limit. This is important in view of the distinction between conductor and discriminant ordering in Wood \cite{wood}. Section~\ref{moments} gives finite sums of Euler products for all fixed homomorphism and surjection moments of the reduced group.

Theorems~\ref{movingD} and~\ref{tworanks} allow the group itself to vary. The first uses Lemma~\ref{bigcount}, Linnik's theorem and the kernel calculation. The second uses this uniformity and a separate count of the larger inertia groups. The constants are uniform for fixed least prime only.

\subsection{All elementary divisors}
For a prime \(q\) and finite abelian group \(B\) write
\[
 R_{q,j}(B)=\dim_{\F_q}(q^{j-1}B/q^jB),\qquad
 \mathcal I=\{(q,j):q\text{ prime},\ 1\le j\le v_q(n)\}.
\]
Write \(N(m,\Sigma)\) for a Gaussian vector with mean \(m\) and covariance \(\Sigma\), allowing singular covariance. Here \(v_q(n)\) is the exponent of \(q\) in \(n\). Write \(R(B)\) for this column on \(\mathcal I\), with \((p,1)\) first. It records the number of cyclic \(q\)-factors of order at least \(q^j\) in each primary decomposition. Let \(e_0\) be the first coordinate vector, and for \(e\mid n\) let \(v(e)_{q,j}=\mathbf1_{q^j\mid e}\). Put
\[
 M=\log\log X,\quad N_e=\#\{x\in D:\operatorname{ord}(x)=e\},
 \quad\beta_e=\frac{1-1/e}{1-1/p}.
\]
We use \(\mathbf1\) for an indicator. At each prime \(\ell\) outside \(S_*=S\cup\{\ell:\ell\mid 2d\}\) choose an independent vector \(Y_\ell\) by the following rule. Assign weight \(1+z_\ell/\ell\) to zero with \(z_\ell=(p^s-1)\mathbf1_{\ell\equiv1\bmod p}\). Assign weight \(N_e\ell^{-\beta_e}\) to \(v(e)\) for every \(e>p\) dividing \(\gcd(n,\ell-1)\). Normalize by the sum of these weights. Define
\[
 m=hM e_0+\sum_\ell\mathbb EY_\ell,\qquad
 \Sigma=hM e_0 e_0^{\mathsf T}+\sum_\ell\operatorname{Cov}(Y_\ell).
\]
The sums converge for each group since \(\beta_e>1\) for \(e>p\). They are evaluated before imposing generation. Write \(\mathcal E_n\) for the set of integers \(p^i\mid n\) with \(i\ge2\) and \(p q^j\mid n\) with \(q>p\) prime and \(j\ge1\). Set \(b_n=\max(\{1\}\cup\mathcal E_n)\).

\begin{introtheorem}[Joint law of all ranks]\label{allranks}
Let \(p,S\) be fixed and allow \(D\) to vary. Suppose \(s\to\infty\) and
\[
 h\log^2(2dM)=o(M),\quad b_n\le s^A\text{ for a fixed }A>0,\quad
 b_n\log s=o(s)\text{ if }p=2.
\]
For \(Z\sim N(m,\Sigma)\), uniformly over all axis-parallel boxes \(B\), including unbounded boxes and either convention at the endpoints,
\[
 \sup_B\left|\Pr_X(R(\Gen(K))\in B)-\Pr(Z\in B)\right|=o(1).
\]
In particular, uniformly over finite abelian targets \(A'\) of exponent dividing \(n\), the quotient probability is
\[
 \Pr_X(\Gen(K)\twoheadrightarrow A')=\Pr(Z\ge R(A'))+o(1),
\]
with coordinatewise comparison. It is zero for other targets. The same assertions hold on conditioning on either possible signature.
\abcproof{allrankproof}
\end{introtheorem}
This includes every fixed exponent \(p^k\) and every fixed mixed exponent. For groups of exponent \(p^k\), even \(k\) may grow when \(p^k\le s^A\) for odd \(p\), or \(2^k\log s=o(s)\) at two, subject always to the displayed discriminant range. The bound is on the individual orders in \(\mathcal E_n\). For example, take
\[
 D=C_p^s\times\prod_{p<q\le\sqrt{s},\ q\ \mathrm{prime}} C_q,\qquad M=p^{2s}.
\]
Here \(b_n\le p\sqrt{s}\), while \(\log n\sim\sqrt{s}\) by the prime number theorem and \(\log d=O_p(s)\). The limiting approximation need not be a product of tails. Proposition~\ref{criticalprofile} exhibits persistent positive correlations already for exponent eight.

\subsection{Long primary chains}

When \(p=2\), the preceding variance argument deteriorates near the last few levels of a long chain. There is still a joint approximation, with a useful correction for the actual lengths of the cyclic factors removed from the inertia group.

Here a local map is a continuous homomorphism \(\varphi_\ell:\Z_\ell^\times\to D\), with \(b_\ell\) the sum of conductor exponents of the characters of \(D\) pulled back along it. For each \(\ell\in S_*\), independently of all other choices, choose the local map of Section~\ref{patterns} with probability proportional to \(\ell^{-b_\ell(\varphi_\ell)/a}\), requiring the zero map at \(S\). Here \(b_\ell(\varphi_\ell)\) denotes a local conductor weight, as distinct from the size parameter \(b_n\). Write \(Y_\ell^*=R(\operatorname{im}\varphi_\ell)\) and put
\[
 m^\natural=m-R(D)+\sum_{\ell\in S_*}\mathbb E Y_\ell^*,\qquad
 \Sigma^\natural=\Sigma+\sum_{\ell\in S_*}\operatorname{Cov}(Y_\ell^*).
\]
Let \(w_0=\omega(n)\) count the distinct prime factors of \(n\). In the next result all limits have \(p,S\) fixed, \(s\to\infty\) and \(h\log^2(2dM)=o(M)\).

\begin{introtheorem}[Long primary chains]\label{thin7}
The conclusions of Theorem~\ref{allranks}, with normal law
\(N(m^\natural,\Sigma^\natural)\), hold in each of the following ranges.
\begin{enumerate}
\item For odd \(p\), assume \(\log n=o(s)\).
\item For \(p=2\), suppose every odd prime divisor of \(n\) is at most \(s^A\) for some fixed \(A\), and
\[
 \log n=o(s),\qquad
 \log^8(2+w_0)
 =o\!\left(\log\frac{s}{\log(2n)}\right).
\]
\end{enumerate}
\abcproof{dyadicseven}
\end{introtheorem}
In particular, for a \(2\)-group of exponent \(2^k\) one can take any \(k=o(s)\), even if just one cyclic factor has order \(2^k\). The number of primary coordinates can therefore be much larger than the smallest variance. For example \(C_2^{s-1}\times C_{2^{\lfloor s^{2/3}\rfloor}}\) is admitted with \(M=2^{2s}\), and its last coordinate has variance of order \(\log s\) in the approximating law by Corollary~\ref{last7}. The statement for odd \(p\) supplements Theorem~\ref{allranks} when an individual primary order is very large. The earlier theorem also allows many distinct prime factors, in regimes where the present bound on \(\log n\) may fail.

\subsection{When the exponent length is comparable to the rank}
Continue to assume \(s\to\infty\) and \(h\log^2(2dM)=o(M)\), with \(p,S\) fixed. The size of each subgroup killed by a selected order can replace an absolute bound on the exponent. Put \(T_e=|D[e]|\) and \(H=p^s\).

\begin{introtheorem}[Long chains with several large factors]\label{dense8}
Suppose all prime factors of \(n\) belong to a fixed finite set and, for some fixed \(\epsilon>0\), every \(e\in\mathcal E_n\) satisfies
\[
 \frac{\log e}{\log T_e}\le
 \begin{cases}
 5(p-1)/(5p+7)-\epsilon & p>2,\\
 5/17-\epsilon & p=2.
 \end{cases}
\]
At \(p=2\) assume also
\[
 \min_{e\in\mathcal E_n}\max\left\{\frac{s}{\log e},\frac{T_e}{He}\right\}\longrightarrow\infty
\]
with empty minimum infinite. Then the joint box, quotient and signature approximations of Theorem~\ref{thin7} hold.
\abcproof{denseproof8}
\end{introtheorem}
For \(D=C_p^{s-r}\times C_{p^k}^r\) this allows arbitrary \(k\) subject to the discriminant range if \(r\ge3\) at three, \(r\ge2\) at \(p\ge5\) or \(r\ge4\) at two. Indeed \(T_{p^j}=H p^{r(j-1)}\). For \(r=1\) at odd \(p\) one may take \(\limsup k/s<5(p-1)/12\). Even \(r=2\) at two allows \(\limsup k/s<5/7\). These sufficient constants come from the available prime distribution estimates. They are not asserted to be sharp.

A single long dyadic factor behaves differently. Take
\(D=C_2^{s-1}\times C_{2^k}\), \(k\ge2\). For \(2\le j\le k\) put
\[
 \mu_j=\sum_{\ell\notin S_*}\Pr((Y_\ell)_{2,j}=1).
\]
These are means in the independent model before generation, excluding the possible contribution at two.

\begin{introtheorem}[Transition for one long dyadic factor]\label{transition8}
There is no further restriction on \(k\). For any \(2\le b\le k\) the approximation by \(N(m^\natural,\Sigma^\natural)\) on boxes in the first \(b\) coordinates holds if and only if \(\mu_b\to\infty\). In particular this holds if
\[
 b\le (5/12-\epsilon)s,\qquad k-b\longrightarrow\infty
\]
for fixed \(\epsilon>0\). The entire chain admits the approximation precisely when \(\mu_k\to\infty\).

If \(k-s\to+\infty\), the final rank is zero with probability tending to one. In this range the law of \(2\Gen(K)\) stabilizes in total variation in the following sense. On the same \(s,S\) use the unconditioned independent prime model with the cyclic length uncapped at odd primes and omit the prime two, as defined in Section~\ref{transitionproof8}. Its doubled inertia group approximates \(2\Gen(K)\) with error \(o(1)\), independently of \(k\). All assertions persist on either possible signature.
\abcproof{transitionproof8}
\end{introtheorem}
For example, when \(k=s\), the last rank stays tight whereas the first \(\lfloor 2s/5\rfloor\) ranks have a joint normal approximation. The proof also describes the possible discrete limits at the last level and the localization of the genus exponent. Corollary~\ref{gap8} gives explicit subsequences on which the gap between \(s\) and the base-two logarithm of the genus exponent diverges at least as fast as \((1-o(1))\log_2\log_2 s\), even for \(k\ge s\). The criterion uses only explicit sums over primes. It need not evaluate their asymptotic behavior at every fixed ratio \(k/s\).

\subsection{The critical length for any prime}
For fixed \(p,S\) assume \(s\to\infty\), \(h\log^2(2dM)=o(M)\), and take
\[
 D=C_p^{s-1}\times C_{p^k},\qquad \kappa=(p-1)s,\qquad k\ge2 .
\]
At \(k=\kappa\) one rank suffices to exhibit a prime-value obstruction. For \(p=2\) this is the penultimate rank, counting factors of length at least \(k-1\).

\begin{introtheorem}[A prime-value criterion at the critical length]\label{critical9}
Take \(k=\kappa\), with \(s\) running through all sufficiently large integers and any admissible choice of discriminant cutoffs. Write \(U_s=R_{p,k-(p-1)}(\Gen(K))\). The following are equivalent.
\begin{enumerate}
\item The laws of \(U_s\) converge weakly.
\item \(U_s\) converges in probability to zero.
\item \(\kappa-\log_p\ex\Gen(K)\) tends to \(+\infty\) in probability.
\item For every fixed positive integer \(u\) coprime to \(p\), only finitely many \(1+u p^t\), \(t\ge1\), are prime.
\end{enumerate}
For any \(k\) such that \(k-\kappa\to+\infty\), \(R_{p,k}(\Gen(K))\) tends to zero in probability. These statements hold on each possible signature.
\abcproof{criticalproof9}
\end{introtheorem}

The criterion does not assume a conjecture on primality. In the dyadic case the multiplier \(u=1\) alone includes the finiteness problem for Fermat primes. Grantham and Granville \cite{gg9} discuss heuristic predictions for prime terms of exponential sequences. The transfer here concerns an equivalence of limiting properties, without predicting how many terms are prime. Proposition~\ref{band9} below also gives a joint approximation in total variation on growing intervals of levels. Its probabilities are elementary functions of the candidate multipliers and the ratio \(p^{j/(p-1)-s}\) at each level \(j\).

\subsection{Moving upper endpoints}
Keep the group and growth conditions just stated. Fix \(c\in\Z\), put \(b_s=(p-1)s+c\), and allow \emph{any} sequence \(k=k(s)\ge b_s\). Discard the finitely many indices with \(b_s<2\). Set \(R_s=R_{p,b_s}(\Gen(K))\). For \(A\ge1\) let
\[
 \mathcal P_s(A)=\{1+u p^{b_s}:1\le u\le A,\ 1+up^{b_s}\ \text{prime}\}.
\]

\begin{introtheorem}[One-prime obstruction with a moving endpoint]\label{window10}
The laws of \(R_s\) converge weakly if and only if for every fixed \(A\), eventually \(\mathcal P_s(A)\) contains at most one prime and any such prime is \(1\bmod p^k\). In that case the limit is zero in probability and the whole vector of ranks from \(b_s\) through \(k\) vanishes with probability tending to one. If \(k-b_s\ge p-1\) eventually, the criterion is equivalent to condition \textup{(4)} of Theorem~\ref{critical9}.

Unconditionally, for every fixed tolerance \(\epsilon>0\) and integer \(L\ge1\), a full infinite arithmetic progression of starting indices \(s\) has
\[
 \Pr(R_{s+i}>0)<\epsilon\qquad(0\le i<L)
\]
for all sufficiently large starts in that progression. The progression does not depend on the choice of \(k\). Each assertion applies on either available signature.
\abcproof{windowproof10}
\end{introtheorem}
At the endpoint \(k=b_s\), convergence thus excludes recurring \emph{pairs} of bounded multipliers. A lone recurring prime need not prevent convergence. The difference is caused by removal of the generator in the genus quotient.

\subsection{All subsequential laws at the transition}
Retain the notation of Theorem~\ref{window10}. Pad the vector of ranks at \(b_s,b_s+1,\ldots,k\) by zeros to the right. Put \(h_s=k-b_s\) and let \(I_s(v)\) indicate primality of \(1+vp^{b_s}\) for \(v\ge1\). In the profile statements \(h\) denotes only an endpoint offset. A limiting profile is a coordinatewise subsequential limit \((h,I)\) of \((h_s,I_s)\), with \(h\in\Z_{\ge0}\cup\{\infty\}\), allowing divergence to infinity. Here is a law for any profile. For each \(v\) with \(I(v)=1\) set
\[
 z=\min(v_p(v),h),\qquad u=v/p^z,\qquad
 w(v)=\left(1+p\,p^{(c+z)/(p-1)}u^{p/(p-1)}
                      +2\mathbf 1_{\{p=2\}}u\right)^{-1}.
\]
Independently retain \(v\) with probability \(w(v)\), then assign it offset \(z-t\), with independent mark \(t\ge0\) of probability \((1-1/p)p^{-t}\). Ignore negative offsets. If \(h<\infty\) and some eligible \(v\) has \(z=h\), condition on at least one offset \(h\) and remove one such offset. Otherwise perform neither operation. Let \(\mathcal L(h,I)\) denote the law of the counts of remaining offsets at least \(i\), simultaneously for \(i=0,1,\ldots\).

\begin{introtheorem}[Critical profiles and growing runs]\label{profile11}
All subsequential weak limits of the padded vector are precisely \(\mathcal L(h,I)\) for limiting profiles. Convergence along each convergent profile is in total variation. Uniformly in profiles, deleting candidate multipliers \(v>A\) before applying the rule costs at most
\[
 O_{p,c}\big((1+\log A)A^{-1/(p-1)}\big)
\]
in total variation for \(A\ge2\).
Moreover fix \(0<\delta<1/2\). For every admissible sequence with \(k(s)\ge(p-1)s\), there are explicit starting indices \(s\to\infty\) such that, uniformly for integers \(0\le i<(\log s)^\delta\),
\[
 \Pr\left(\log_p\ex\Gen(K)\le(p-1)(s+i)
 -(1-2\delta)\log_p\log s+O_{p,\delta}(\log\log\log s)\right)\to1 ,
\]
using the field law at \(s+i\) and a deterministic nonnegative allowance.
\abcproof{profileproof11}
\end{introtheorem}
The profile description is conditional only on which prime patterns actually recur. It does not assume that any prescribed nonzero pattern occurs. The run statement is uniform for the individual probabilities. No joint coupling of the fields for different indices is used.

\subsection{Isolation of the zero law}
In Theorem~\ref{profile11}, call a pair of distinct positive integers \(v,w\) recurrent if \(I_s(v)=I_s(w)=1\) for infinitely many \(s\). Call \(v\) visible if infinitely often \(I_s(v)=1\) and \(v_p(v)<h_s\). Denote the set of visible integers by \(D_{\rm vis}\). The zero law is the point mass at the vector of zeros.

\begin{introtheorem}[Finite spectra and accumulation at zero]\label{visible12}
The zero law always occurs as a subsequential limit. If there is a recurrent pair or \(D_{\rm vis}\) is infinite, there are infinitely many distinct nonzero limit laws converging in total variation to the zero law. This holds also after projection onto the first rank.

Otherwise the complete set of limit laws consists of the zero law and one law for each \(v\in D_{\rm vis}\), allowing coincidences. In the latter law put \(z=v_p(v)\), \(u=v/p^z\), and use the weight \(w(v)\) above with this \(z\). With probability
\[
 (1-1/p)p^{-t}w(v)\quad (0\le t\le z)
\]
the first \(z-t+1\) ranks are one and the rest zero. The remaining probability is at zero. In particular, if \(h_s\to\infty\), convergence to zero and accumulation of nonzero laws at zero are the only alternatives.
\abcproof{visibleproof12}
\end{introtheorem}
The alternative for pairs needs no lower bound on \(h_s\). At \(h_s=0\) both primes can be at the top and the subtraction of one generator is essential. We further give simultaneous periodic obstructions for any finite pattern of candidates.

\subsection{Frequency of the limiting profiles}
Use the notation of Theorem~\ref{profile11}. Write \(\nu_s\) for the
law of the padded vector there, and \(\mathbf0\) for its zero vector.
For a set \(A\) of indices its upper Banach density is
\(\limsup_{l\to\infty}\sup_{a\ge0}|A\cap(a,a+l]|/l\), with integer
endpoints. An empirical limit means a weak limit of the uniform
distributions of \(\nu_s\) along intervals of lengths tending to infinity.
On the space of vector laws we use total variation distance. Finitely
many undefined initial terms may be set to the zero law.

\begin{introtheorem}[A frequency alternative]\label{freq13}
For every admissible endpoint sequence the following are equivalent.
\begin{enumerate}
\item For some fixed \(v\ge1\), primality of \(1+vp^{b_s}\) holds
on a set of positive upper Banach density.
\item The interval averages of \(\Pr(R_s>0)\) fail to tend uniformly
to zero as the interval length tends to infinity.
\item Some empirical limit has a nonzero nonatomic component.
\end{enumerate}
In this case there are continuum many distinct nonzero subsequential
vector laws. Every empirical limit in either case has no possible atom
other than the zero law. In particular if the spectrum of vector laws
is countable then the convergence in interval mean is uniform. The
same equivalence holds for initial intervals with upper natural
density in place of upper Banach density.
\abcproof{freqproof13}
\end{introtheorem}
In this assertion a candidate occurring alone at the endpoint may be
invisible at an individual index. No hypothesis on divergence of
\(k-b_s\) is needed. The argument recovers a profile up to a countable
ambiguity from the \emph{joint} law. It does not settle whether an
individual candidate is prime infinitely often or with positive
upper density.

\subsection{Recovery and large values in interval averages}
An interval limit of profiles is a weak limit of uniform measures
on the pairs \((h_s,I_s)\) along intervals of increasing length.
For a vector \((Z_i)_{i\ge0}\) of law \(\mathcal L(h,I)\), put
\(D_i=Z_i-Z_{i+1}\). A multiplier \(v\) is occupied if \(I(v)=1\).
Row \(i\) is the set of \(u=v/p^i\) for occupied \(v\) with
\(\min(v_p(v),h)=i\). There is a top row only for finite \(h\),
in which case it is row \(h\).
A recurrent binary profile here means one for
which each occupied \(v\) has infinitely many occupied multiples
\(vp^{(p-1)j}\), \(j\ge1\).

\begin{introtheorem}[Recovery on recurrent profiles]\label{tails14}
Every interval limit of profiles is concentrated on recurrent binary
profiles. Among nonempty recurrent profiles, the vector law determines
\(h\), determines every row strictly below \(h\), and has only
finitely many possible top rows. Distinct possible top rows are
disjoint. The first coordinate has unbounded support.
In Theorem~\ref{freq13} one may replace the event
\(R_s>0\) by \(R_s\ge r\) for any or simultaneously all fixed
\(r\ge1\), using the same intervals witnessing positive density.
More precisely, suppose \(I_s(v)\) has lower limiting mean \(\delta_0>0\)
on those intervals. Choose \(J\) with \(J\delta_0\ge2(r+1)\).
For \(a\ge1\) let \(\lambda(a)\) be the minimum of
\((1-1/p)w(a)\) over the choices \(0\le z\le v_p(a)\) in
Theorem~\ref{profile11}, using \(u=a/p^z\).
The lower limiting mean of \(\Pr(R_s\ge r)\) is at least
\[
 \frac{\delta_0}2\prod_{j=0}^{J-1}\lambda(vp^{(p-1)j}).
\]
\abcproof{tailproof14}
\end{introtheorem}
This concerns almost every profile for each interval limit.
Isolated subsequences need not have this recovery property.

\subsection{Sparse high frequencies}
Keep \(p,c,b_s\) as above. For \(v\ge1\) let \(\Delta(v)\)
be the upper Banach density of the indices \(s\) with
\(1+vp^{b_s}\) prime. Set \(a=p^{p-1}\), and take \(z\) with
normalized Haar probability on \(\widehat{\Z}\), the inverse limit
of the finite cyclic groups. For a prime \(\ell\ne p\) interpret
\(a^z\bmod\ell\) using \(z\) modulo the order of \(a\).
Write \(\beta(v)\) for the probability that
\(1+vp^ca^z\ne0\bmod\ell\) for every such prime.

\begin{introtheorem}[Sparse multipliers at fixed frequency]\label{sparse15}
For every real \(r>0\) and every interval \(I\) of \(H\ge2\)
consecutive positive integers,
\[
 \sum_{v\in I}\Delta(v)^r\le\sum_{v\in I}\beta(v)^r
 \ll_{p,r} \frac{H}{(\log(2H))^r}.
\]
For each \(\delta>0\) and \(A>0\) at most
\(O_{p,A,\delta}(H/(\log(2H))^A)\) multipliers in \(I\)
have \(\Delta(v)\ge\delta\). Moreover
\(\sum_{v\ge1}\beta(v)^r/v<\infty\) for \(r>1\).
All assertions are uniform in \(c\).
\abcproof{sparseproof15}
\end{introtheorem}
The existence question in Theorem~\ref{freq13} concerns a
single multiplier and remains open.

\subsection{A uniform upper tail}
\begin{introtheorem}[A moving frequency threshold]\label{large16}
There are constants \(c_0,C_0>0\) depending only on \(p\) such that for \(0<\delta\le1\) and intervals as in Theorem~\ref{sparse15},
\[
 \#\{v\in I:\beta(v)\ge\delta\}
 \le C_0 H\exp\left(-c_0\delta\frac{\log H}{\log\log(16H)}\right).
\]
The bound is uniform in \(c\) and holds also for \(\Delta\). For fixed \(\delta>0\) and \(0<\xi<c_0\),
\[
 \sum_{\substack{v\ge1\\\beta(v)\ge\delta}}
 \frac{\exp(\xi\delta\log(2v)/\log\log(16v))}{v}<\infty .
\]
For \(1+vba^s\), with arbitrary fixed integers \(a\ge2,b\ge1\), use Haar tests at \(\ell\nmid ab\) and the corresponding upper Banach density. The constants may then depend on \(a\) and the prime support of \(b\).
\abcproof{tailproof16}
\end{introtheorem}

\subsection{Simultaneous primality along polynomial exponents}
Fix integers \(a\ge2\), \(b,k\ge1\). For \(1\le j\le k\), take
positive integers \(A_j,B_j\) and a nonconstant polynomial
\(P_j\in\Z[X_1,\ldots,X_b]\) nonnegative on positive integer
vectors. Consider the \(k\) expressions
\[
       A_j+B_jv a^{P_j(\mathbf n)},\qquad
            \mathbf n\in\Z_{\ge1}^b,\quad v\in\Z_{\ge1}.
\]
When \(P_i-P_j=t\) is constant for \(i\ne j\), assume
\(A_i B_j\ne A_j B_i a^t\), so the two tests are genuinely
distinct. Write \(\Delta_{\rm pol}(v)\) for the limsup, as
\(M\to\infty\), of the largest proportion of simultaneous prime
values in any translated box of \(M\) consecutive positive integers
per coordinate. On taking independent Haar coordinates
\(\mathbf z\in\widehat{\Z}^{\,b}\), write \(\beta_{\rm pol}(v)\)
for the probability that none of the expressions vanishes modulo
any prime \(\ell\nmid a\prod_j A_jB_j\). Reduce each exponent
modulo the multiplicative order of \(a\) at that prime.

\begin{introtheorem}[Polynomial phases and joint tests]\label{polytail18}
One has \(\Delta_{\rm pol}(v)\le\beta_{\rm pol}(v)\).
Let \(I=\{v_0+qw:0\le w<H\}\) with \(v_0,q\ge1\)
and \(H\ge2\) integers. Write \(\varphi\) for Euler's
totient function. For \(u>0\) put
\[
      L_q=\frac{\varphi(q)}q\log(2H),\qquad u_*=\max(1,u).
\]
For constants \(c_1,C_1>0\) depending only on the fixed
test data, all \(u>0\) and \(0<\delta\le1\),
\[
 \begin{split}
 \left(\frac1H\sum_{v\in I}\beta_{\rm pol}(v)^u\right)^{1/(ku)}
   &\le C_1\,\frac{u_*\log(2+u_*)}{L_q},\\
 \#\{v\in I:\beta_{\rm pol}(v)\ge\delta\}
   &\le C_1 H\exp\left(-c_1\frac{t}{\log(2+t)}\right),
       \qquad t=\delta^{1/k}L_q .
 \end{split}
\]
If \(J\subseteq I\) has \(h\ge1\) elements and
\(y=\log(eH/h)\), then
\[
 \left(\frac1h\sum_{v\in J}\beta_{\rm pol}(v)\right)^{1/k}
       \le C_1\,\frac{y\log(2+y)}{L_q}.
\]
All the upper bounds also hold for \(\Delta_{\rm pol}\).
In particular \(\sum_{v\ge1}\beta_{\rm pol}(v)^u/v<\infty\)
for \(ku>1\).
\abcproof{polyproof18}
\end{introtheorem}

For example, the simultaneous tests with \(A_j=B_j=1\) and
exponents \(n_1,n_2,n_1+n_2\) satisfy this theorem, despite
the exact additive relation among the exponents. Taking
\(P_j(n)=n+j\) gives the bound for runs of \(k\) consecutive
prime values. For a single linear exponent on consecutive integers the
bound improves the denominator in Theorem~\ref{large16}
when \(\delta\log H\) grows slowly. Indeed the logarithm in
the new bound is taken at the scaled threshold. The subset
estimate applies in particular to the \(h\) largest frequencies
in any one progression.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Sample admissible phases};
\node[block] (v) at (0,0) {Bound pair collisions};
\node[main] (w) at (4.65,0) {Sieve with growing dimension};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Local tests\\Proposition~\ref{prof14}};
\node[block] (v) at (0,0) {Orders and sieve\\Section~\ref{sparseproof15}};
\node[main] (w) at (4.65,0) {Frequency moments\\Theorem~\ref{sparse15}};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Invariant marginal\\Theorem~\ref{freq13}};
\node[block] (b) at (0,0) {Conditioned\\generating function};
\node[main] (c) at (4.65,0) {Finite ambiguity\\Theorem~\ref{tails14}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Brun--Titchmarsh\\\cite{bt7}};
\node[block] (b) at (0,0) {Joint law\\Lemma~\ref{fiber13}};
\node[main] (c) at (4.65,0) {Interval averages\\Theorem~\ref{freq13}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Profile law\\Theorem~\ref{profile11}};
\node[block] (b) at (0,0) {Fixed shifts\\and truncation};
\node[main] (c) at (4.65,0) {Limit laws\\Theorem~\ref{visible12}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

Theorem~\ref{profile11} combines the same approximation with Lemma~\ref{truncate11} to treat a conditioning probability tending to zero. A separate product of totients controls growing runs.
The proof of Theorem~\ref{window10} uses the high-level approximation of Proposition~\ref{band9}, the first-success coupling and simultaneous congruences. The arithmetic progression argument is independent of the normal approximations.

\begin{center}
\begin{tikzpicture}[y=9mm]
\node[ext] (c) at (-4.6,0) {Cyclotomic fields\\and reciprocity \cite{wash,neuk}};
\node[block] (g) at (-4.6,-2) {Genus quotient\\Lemma~\ref{gen}};
\node[block] (t) at (0,-2) {Local choices\\Section~\ref{patterns}};
\node[ext] (i) at (4.6,0) {Counting ideals\\\cite{landau}};
\node[block] (l) at (4.6,-2) {Count of choices\\Lemma~\ref{count}};
\node[block] (r) at (4.6,-4) {Spanning and signs\\Lemma~\ref{typical}};
\node[block] (u) at (0,-4) {Kernel decomposition\\Lemma~\ref{kernel}};
\node[main] (a) at (0,-6) {Limit law\\Theorem~\ref{law}};
\node[main] (b) at (4.6,-6) {Quotient test\\Theorem~\ref{targets}};
\node[main] (j) at (-4.6,-6) {Norm and counting\\Theorem~\ref{base}};
\node[ext] (v) at (4.6,-8) {Selmer quotients\\\cite[Theorem G]{strict}};
\node[main] (e) at (0,-8) {Division fields\\Corollary~\ref{ell}};
\draw[arr](c)--(g);\draw[arr](c)--(t);\draw[arr](i)--(l);\draw[arr](t)--(l);
\draw[arr](l)--(r);\draw[arr](r)--(u);\draw[arr](g)--(u);\draw[arr](t)--(u);
\draw[arr](u)--(a);\draw[arr](a)--(b);\draw[arr](g)--(j);\draw[arr](a)--(j);
\draw[arr](j)--(e);\draw[arr](v)--(e);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{base} also uses the positive probability from Theorem~\ref{targets} for its counting assertion. The assertion on norms alone needs only the genus calculation and class field theory.

The uniform result in Theorem~\ref{moving} adds Lemma~\ref{normal} to Lemma~\ref{kernel}. It keeps \(D,S\) fixed throughout. Proposition~\ref{momentprop} below uses restrictions of characters on local torsion subgroups.
\subsection{From patterns to all ranks}
\begin{center}
\begin{tikzpicture}[y=9mm]
\node[ext] (l) at (-4.65,0) {Ideal count, Linnik\\\cite{landau,linnik}};
\node[ext] (sw) at (0,0) {Siegel--Walfisz\\\cite{mv6}};
\node[ext] (be) at (4.65,0) {Normal comparison\\\cite{raic6}};
\node[block] (c) at (-4.65,-1.9) {Uniform count\\Lemma~\ref{bigcount}};
\node[block] (d) at (0,-1.9) {Generation, covariance\\Lemma~\ref{directions6}};
\node[block] (g) at (4.65,-1.9) {Pattern comparison\\Lemma~\ref{comparison6}};
\node[main] (m) at (-4.65,-3.8) {Pattern law\\Theorem~\ref{movingD}};
\node[block] (k) at (0,-3.8) {Elementary ranks\\Lemma~\ref{kernel}};
\node[main] (a) at (0,-5.7) {All ranks\\Theorem~\ref{allranks}};
\node[main] (t) at (-4.65,-5.7) {Two ranks\\Theorem~\ref{tworanks}};
\node[block] (x) at (4.65,-5.7) {Critical ranks\\Prop.~\ref{criticalprofile}};
\draw[arr](l)--(c);\draw[arr](c)--(m);\draw[arr](sw)--(d);
\draw[arr](d)--(g);\draw[arr](be)--(g);\draw[arr](m)--(t);
\draw[arr](k)--(a);\draw[arr](m)--(a);\draw[arr](g.south)--++(0,-1.6)--(a.north east);
\draw[arr](a)--(x);
\end{tikzpicture}
\legendtext
\end{center}
Theorem~\ref{movingD} uses the kernel and signature arguments of the first diagram as well. Theorem~\ref{allranks} also uses generation in Lemma~\ref{directions6} directly. The Siegel--Walfisz step in that lemma is combined with the fundamental lemma of sieve theory \cite{sieve6}. Proposition~\ref{criticalprofile} uses only fixed progressions in its integral evaluation.

\begin{center}
\begin{tikzpicture}[y=9mm]
\node[ext] (pr) at (-4.65,0) {Primes in progressions\\\cite{ap7,tz8}};
\node[block] (sp) at (0,0) {Exact splitting\\Lemma~\ref{split7}};
\node[ext] (na) at (4.65,0) {Anti-concentration\\\cite{naz7}};
\node[block] (ma) at (-4.65,-1.8) {Variance and spanning\\Lemma~\ref{mass7}};
\node[main] (md) at (0,-1.8) {Pattern law\\Theorem~\ref{movingD}};
\node[block] (re) at (4.65,-1.8) {Grouped comparison\\Lemma~\ref{rect7}};
\node[main] (th) at (0,-3.7) {Long chains\\Theorem~\ref{thin7}};
\draw[arr](pr)--(ma);\draw[arr](na)--(re);
\draw[arr](ma)--(th);\draw[arr](re)--(th);\draw[arr](md)--(th);
\draw[arr](sp.south west)--++(-0.30,-0.3)--++(0,-1.85)--(th.north west);
\end{tikzpicture}
\legendtext
\end{center}
The new comparison branches directly from Theorem~\ref{movingD}. In particular its proof uses neither the least-eigenvalue bound nor the size restriction on \(b_n\) of Lemma~\ref{directions6}.

Theorem~\ref{critical9} uses Proposition~\ref{band9} and Corollary~\ref{offsets9}. The latter compare restricted ranks directly, even if generation has vanishing probability. Theorem~\ref{dense8} replaces the prime count in Lemma~\ref{mass7} by an estimate for moduli of bounded radical. Theorem~\ref{transition8} instead uses the coupling of Lemma~\ref{force8} and the comparison of Lemma~\ref{net8} to handle a possibly rare generation event.

\section{Local descriptions and discriminants}\label{patterns}
By Kronecker--Weber \cite{wash}, giving a marked abelian extension with group \(D\) amounts to giving a continuous surjection
\[
 \varphi:\prod_\ell\Z_\ell^\times\longrightarrow D.
\]
Each unmarked field contributes \(|\Aut D|\) such maps. We include nonsurjective maps temporarily in upper bounds. Only finitely many local maps \(\varphi_\ell\) are nonzero, by continuity. They vanish at \(S\). Put \(I_\ell=\im\varphi_\ell\), retaining separate copies even if the images coincide in \(D\), and write
\[
 T=\bigoplus_\ell I_\ell,\quad
 f:T\to D,\quad (t_\ell)\mapsto\sum_\ell t_\ell,\quad
 c=(\varphi_\ell(-1))_\ell\in T .
\]
The field \(M_T\) given by the componentwise map to \(T\) contains \(K\). Its inertia at \(\ell\) is precisely the coordinate \(I_\ell\), by total ramification of the local cyclotomic factor and unramifiedness of the others.

\begin{lemma}[The genus group of a surjection]\label{gen}
For a surjective \(\varphi\),
\[
 \Gen(K)\simeq\ker f\,/\,(\ker f\cap\langle c\rangle).
\]
In particular its exponent divides \(n\).
\end{lemma}
\begin{proof}
The coordinate inertia maps injectively into \(D\). Thus \(M_T/K\) is unramified at finite primes. Any finite abelian extension of \(\Q\) containing \(K\) and unramified over it at finite primes has the same inertia orders as \(K/\Q\). The quotient map on each inertia group is onto and injective, so the local maps from \(\Z_\ell^\times\) have the same kernels as for \(K\). Kronecker--Weber then puts the extension in \(M_T\). If \(K\) is imaginary it has no real place to split, and \(f(c)\ne0\). If \(K\) is real, the maximal subfield of \(M_T\) split at these places is the fixed field of \(c\). This proves the formula including \(c=0\).
\end{proof}

For a local map define its discriminant weight by
\[
 b_\ell(\varphi_\ell)=\sum_{\chi\in\widehat D}
      \mathrm{cond}_\ell(\chi\circ\varphi_\ell).
\]
Here \(\mathrm{cond}_\ell\) is the exponent of the local conductor, zero for the trivial character. A character with positive conductor has exponent the least \(j\ge1\) for which it is trivial on \(1+\ell^j\Z_\ell\). For a surjection the product \(\prod\ell^{b_\ell}\) equals \(\D_K\) by the conductor--discriminant formula \cite{neuk}. For \(\ell\nmid 2d\), the pro-\(\ell\) part maps trivially. After fixing a generator of \(\F_\ell^\times\), a local map corresponds to a choice of \(x\in D\) with \((\ell-1)x=0\). If \(x\) has order \(e>1\), then
\[
 b_\ell=a_e=d(1-1/e).
\]
Indeed \(d/e\) characters are trivial on its image and each remaining character contributes one. At primes dividing \(2d\) there are finitely many choices, since the maps factor through \(\Z_\ell^\times/(\Z_\ell^\times)^n\), finite by the local unit structure. We therefore include wild ramification without a tameness hypothesis.

\subsection{Discrete parameters}
Set \(S_*=S\cup\{\ell:\ell\mid2d\}\). A pattern \(\theta\) specifies the local maps on \(S_*\), zero at \(S\), together with a finite set of further primes and at each such prime one local map with image of order \(e>p\). Put \(R_\theta\) equal to \(S_*\) union that finite set. With these maps put
\[
 T_\theta=\bigoplus_{\ell\in R_\theta} I_\ell,\quad
 f_\theta:T_\theta\to D,\quad
 U_\theta=\ker(T_\theta\xrightarrow{f_\theta}D\to D/V),\quad
 Q_\theta=\prod_{\ell\in R_\theta}\ell^{b_\ell},
\]
where \(f_\theta\) adds the coordinates. Call \(\theta\) admissible when \(f_\theta(T_\theta)+V=D\). Set \(z_\ell=p^s-1\) if \(\ell\equiv1\bmod p\), and zero otherwise. The weights are
\[
 w_\theta=Q_\theta^{-1/a}
       \prod_{\ell\in R_\theta\setminus S_*}(1+z_\ell/\ell)^{-1}.
\]
At a prime outside \(R_\theta\) one may use the zero map or one of exactly \(z_\ell\) nonzero choices of order \(p\). If the product of these further ramified primes is \(u\), the total discriminant weight is \(Q_\theta u^a\). A nonadmissible pattern cannot give a surjection.

Even \(\sum_\theta Q_\theta^{-1/a}\) converges. The primes in \(S_*\) give a finite factor. Outside them the series of local additions is bounded by \(d\sum_\ell\ell^{-\beta}\), where \(\beta=\min_{e\mid n,\,e>p}a_e/a>1\). If this minimum ranges over the empty set there are no such additions.

\section{Counting by discriminant and the limiting law}\label{prooflaw}
Fix \(D\) and the local exclusions \(S\). We first keep the data \(\theta\) fixed. At every remaining eligible prime there is one choice to omit the prime and one choice for each nonzero vector in \(V\), after fixing a generator of the order-\(p\) quotient of the local units. There is no further choice of a generator of the image. We temporarily count maps without requiring surjectivity.

\subsection{The sum over primes of minimal inertia order}
Write \(L=\Q(\mu_p)\), \(\rho_L=\operatorname{Res}_{z=1}\zeta_L(z)\). For a finite set \(R\supseteq S_*\) of rational primes put
\[
 A_R(Y)=\sum_{\substack{1\le u\le Y\\ \ell\mid u\Rightarrow \ell\notin R}}
      \mu^2(u)\prod_{\ell\mid u} z_\ell,\qquad
 G_R(z)=\prod_\ell\left[
 (1+\mathbf 1_{\ell\notin R}z_\ell\ell^{-z})
 \prod_{\mathfrak l\mid\ell}(1-(N\mathfrak l)^{-z})^h\right].
\]
Here \(\mu\) is the M\"obius function, the empty product is one, and the inner product runs over primes of \(L\). For \(Y<1\) set \(A_R(Y)=0\).

\begin{lemma}[A fixed exceptional set]\label{count}
For fixed \(R\), as \(Y\to\infty\),
\[
 A_R(Y)\sim b_R Y(\log Y)^{h-1},\qquad
 b_R=\frac{\rho_L^hG_R(1)}{(h-1)!}
 = b_{S_*}\prod_{\ell\in R\setminus S_*}(1+z_\ell/\ell)^{-1}>0 .
\]
The product for \(G_R\) converges absolutely for \(\Re z>1/2\). Uniformly for all such \(R\) and \(Y\ge1\),
\[
 A_R(Y)\ll_{D,S} Y(1+\log Y)^{h-1}.
\]
\end{lemma}
\begin{proof}
For \(\Re z>1\), the Dirichlet series of the sum is \(\zeta_L(z)^hG_R(z)\). Outside \(R\) a prime \(\ell\equiv1\bmod p\) splits into \(p-1\) primes of norm \(\ell\) in \(L\), and otherwise every residue degree exceeds one. This follows from the order of Frobenius \(\ell\bmod p\) in the cyclotomic group. In particular the coefficient of \(\ell^{-z}\) in the local polynomial for \(G_R\) is zero, since \(h(p-1)=p^s-1\). All remaining coefficients are bounded in terms of \(D\) and the degree of each polynomial is bounded as well. This proves absolute convergence, including that of its Dirichlet coefficients \(g_R(v)\) with weights \(v^{-\sigma}\) for every \(\sigma>1/2\). The finitely many primes in \(R\), including \(p\), cause no difficulty. All local factors at one are positive, so the product is positive. Removing primes from the allowed set divides the product by precisely the factors in the statement.

For clarity, the exponent \(h\) is integral, so only ideal counting and convolution are needed. Let \(B_j(Y)=\sum_{m\le Y}b_j(m)\) be the summatory function of the coefficients of \(\zeta_L(z)^j\). The ideal counting estimate \cite{landau} gives
\[
 B_1(Y)=\rho_L Y+O_L(Y^{1-\delta}),\qquad \delta=1/[L:\Q].
\]
For \(p=2\) this is the integer count in \(\Q\). We claim
\[
 B_j(Y)\sim \frac{\rho_L^j}{(j-1)!}Y(\log Y)^{j-1},\qquad
 B_j(Y)\ll_{L,j}Y(1+\log Y)^{j-1}\quad(Y\ge1).
\]
Given these assertions for \(j\), expand
\[
 B_{j+1}(Y)=\rho_L Y\sum_{m\le Y}\frac{b_j(m)}m+
 O_L\left(Y^{1-\delta}\sum_{m\le Y}b_j(m)m^{\delta-1}\right).
\]
By partial summation the first sum equals
\(B_j(Y)/Y+\int_1^Y B_j(t)t^{-2}\,dt\), asymptotic to
\(\rho_L^j(\log Y)^j/j!\). Indeed one can bound the relative error in the integrand above a fixed cutoff and then let that cutoff tend to infinity. The sum in the error term is bounded by a constant times \(Y^\delta(1+\log Y)^{j-1}\) by the same partial summation, using \(\delta>0\). This proves the induction, enlarging the constant on bounded intervals.

Now \(A_R(Y)=\sum_{v\le Y}g_R(v)B_h(Y/v)\). Upon division by \(Y(\log Y)^{h-1}\) for \(Y\ge 2\), the absolute value of each summand is bounded by a constant times \(|g_R(v)|/v\). This sequence is summable. Taking the limit for fixed \(v\) and summing proves the formula for \(b_R\). For the bound independent of \(R\) use nonnegativity and \(A_R(Y)\le A_{S_*}(Y)\).
\end{proof}

\subsection{Typical local maps}
For \(R=R_\theta\), give the \(A_R(Y)\) choices equal probability. Denote by \(k\) the number of prime divisors of the chosen \(u\). The map from their inertia factors is
\[
 g:C_p^k\longrightarrow V.
\]
Write \(c=(c_\theta,c_{\rm var})\) for the vector of images of \(-1\) in \(T_\theta\oplus C_p^k\).

\begin{lemma}[Typical generation]\label{typical}
For every fixed \(\theta\), as \(Y\to\infty\), \(k\) tends to infinity in probability and \(g\) is onto with probability tending to one. If \(p=2\), with probability tending to one some chosen prime is \(3\bmod4\), and hence \(c_{\rm var}\ne0\).
\end{lemma}
\begin{proof}
Let \(B\) be any finite set of eligible primes outside \(R\). Prescribe the exact subset \(B'\) of them that occurs and one particular nonzero vector at each occurring prime. The number of choices is \(A_{R\cup B}(Y/\prod_{\ell\in B'}\ell)\). Dividing by \(A_R(Y)\) and using Lemma~\ref{count} gives the limiting probability
\[
 \prod_{\ell\in B\setminus B'}\frac{\ell}{\ell+z_\ell}
 \prod_{\ell\in B'}\frac{1}{\ell+z_\ell}.
\]
Thus for fixed finite sets the limiting choices are independent. For any given nonzero \(v\in V\), the probability of selecting \(v\) at \(\ell\) tends to \(1/(\ell+z_\ell)\). The sum of these numbers diverges over primes \(\ell\equiv1\bmod p\) outside \(R\) by the reciprocal-prime form of Dirichlet's theorem \cite{dirap}. Given \(\varepsilon>0\), choose a finite block of such primes with product of the probabilities of missing \(v\) below \(\varepsilon\), using \(1-x\le e^{-x}\). Repeating on disjoint blocks gives any fixed number of occurrences with probability tending to one, by taking the limit in \(Y\) first and then letting \(\varepsilon\) decrease to zero. Applying this to a basis of \(V\) proves both assertions about \(k\) and \(g\).

For \(p=2\) the reciprocal sum still diverges when restricted to \(\ell\equiv3\bmod4\). The same argument gives a selected prime of that type. Its order-two quotient of the units is the square-class quotient of \(\F_\ell^\times\), in which \(-1\) is nontrivial.
\end{proof}

\subsection{The ordinary genus quotient}
\begin{lemma}[The kernel after completion]\label{kernel}
Suppose \(\theta\) is admissible, \(g\) is onto and \(k>s\). If \(p=2\), assume also \(c_{\rm var}\ne0\). The completed map \(f:T_\theta\oplus C_p^k\to D\) is onto and its field satisfies
\[
 \Gen(K)\simeq U_\theta\oplus C_p^{\,k-s-\varepsilon_K},
 \qquad p\Gen(K)\simeq pU_\theta,
\]
where \(\varepsilon_K=1\) if \(p=2\) and \(f(c)=0\), and \(\varepsilon_K=0\) otherwise.
\end{lemma}
\begin{proof}
The image contains \(V\) and maps onto \(D/V\), giving surjectivity. With \(Z=\ker g\), choose a linear section \(j:V\to C_p^k\) of \(g\). By definition \(U_\theta=f_\theta^{-1}(V)\), and the map
\[
 (t,z)\longmapsto(t,z-j(f_\theta(t)))\qquad(t\in U_\theta,\ z\in Z)
\]
is an isomorphism \(U_\theta\oplus Z\to\ker f\). Its inverse adds \(j(f_\theta(t))\) to the second coordinate. For odd \(p\) the group \(D\) has odd order, so every inertia factor has odd order and \(c=0\). For \(p=2\) and \(f(c)\ne0\) the intersection \(\ker f\cap\langle c\rangle\) is trivial as well.

In the remaining case choose \(j\) with \(c_{\rm var}\notin j(V)\). If \(g(c_{\rm var})=0\) every section works, by \(c_{\rm var}\ne0\). Otherwise extend \(g(c_{\rm var})\) to a basis and lift that basis vector to \(c_{\rm var}+z_0\) for \(0\ne z_0\in Z\), possible since \(k>s\). Lift the other basis vectors arbitrarily. In the displayed coordinates \(c\) becomes \((c_\theta,z_*)\) with \(z_*=c_{\rm var}-j(g(c_{\rm var}))\ne0\). Choose a linear functional \(\lambda:Z\to\F_2\) with \(\lambda(z_*)=1\). Since \(2c_\theta=0\), the automorphism \((t,z)\mapsto(t-\lambda(z)c_\theta,z)\) carries this element to \((0,z_*)\). The ordinary quotient therefore drops exactly one direct factor \(C_2\). Multiplication by \(p\) kills all the displayed elementary factors, proving the final isomorphism.
\end{proof}

\subsection{Summation over the fixed data}
\begin{proof}[Proof of Theorem~\ref{law}]
For each admissible \(\theta\) put \(Y_\theta=(X/Q_\theta)^{1/a}\). There are \(A_{R_\theta}(Y_\theta)\) possible completions before requiring a surjection. Nonadmissible data have no surjective completion. For fixed admissible data, Lemmas~\ref{typical} and~\ref{kernel} show that all but a proportion tending to zero yield surjections with \(p\Gen(K)\simeq pU_\theta\). Moreover for every fixed \(r\ge1\) one can require a direct summand \(C_p^r\) in \(\Gen(K)\) by imposing \(k\ge s+1+r\), with the same limiting proportion.

Set \(B(X)=X^{1/a}(\log X)^{h-1}\). For fixed admissible \(\theta\), Lemma~\ref{count} gives
\[
 \frac{A_{R_\theta}(Y_\theta)}{B(X)}
 \longrightarrow
 b_{S_*}a^{1-h}w_\theta .
\]
Here \(\log Y_\theta=(\log X-\log Q_\theta)/a\). For \(X\ge2\) the uniform bound in that lemma gives a majorant \(O_{D,S}(Q_\theta^{-1/a})\) for this ratio, including when \(Y_\theta<1\). The majorant is summable by the convergence proved above.

For precision, form a measure for each \(\theta\) by placing mass \(1/B(X)\) at \([p\Gen(K)]\) for every surjective completion. Its distance in \(\ell^1\) from \(b_{S_*}a^{1-h} w_\theta\delta_{[pU_\theta]}\) tends to zero. Indeed the distance is bounded by the error in total mass plus twice the mass outside the indicated point. Both terms tend to zero for fixed admissible \(\theta\), and the sum of their majorants is finite. Summing therefore gives convergence in \(\ell^1\) on the countable set of group isomorphism classes. The identical domination shows that the mass failing the direct summand condition for any fixed \(r\) tends to zero.

The sum of the admissible weights is positive. For instance, assign generators of \(D/V\) by choosing lifts in \(D\) with nonzero image in \(D/V\), using distinct primes \(1\bmod n\) away from \(S_*\), where \(n=\ex D\). Each lift has order greater than \(p\), and such local maps exist since its order divides \(\ell-1\). Take the maps on \(S_*\) to be zero. For \(D=V\) no additional primes are needed. Each field is counted exactly \(|\Aut D|\) times because the identifications of its Galois group with \(D\) form a torsor under this group. Consequently
\[
 \#\mathcal K(X)\sim c(D,S) B(X),\qquad
 c(D,S)=\frac{b_{S_*}}{a^{h-1}|\Aut D|}
       \sum_{\theta\ {\rm admissible}}w_\theta .
\]
All identifications give the same abstract genus group. Normalizing the measures by their positive limiting mass yields total variation convergence to
\[
 \frac{\sum_{\theta\ {\rm admissible}}w_\theta\,\delta_{[pU_\theta]}}
      {\sum_{\theta\ {\rm admissible}}w_\theta}.
\]
The fixed direct summand conclusion survives this normalization.
\end{proof}

\subsection{Independence of the signature}
\begin{corollary}[Signatures at two]\label{signature}
For \(p=2\), the limiting proportion of totally real fields is \(2^{-s}\). The limiting law of \(2\Gen(K)\) in Theorem~\ref{law} and the conclusion about arbitrarily many direct \(C_2\)-summands hold separately in the totally real and totally imaginary subfamilies. In particular the constant \(c(D,S)\) is multiplied by \(2^{-s}\) and \(1-2^{-s}\), respectively. For odd \(p\) every field is totally real.
\end{corollary}
\begin{proof}
For \(p=2\), keep admissible \(\theta\) fixed. The value of complex conjugation in \(D\) is \(f_\theta(c_\theta)\) plus the sum of the assigned vectors at the selected primes \(3\bmod4\). It belongs to \(V\). For \(s\ge2\) and fixed support these vectors are independent uniform nonzero elements of \(V\) before imposing surjectivity. The mean of any nontrivial character of \(V\) on a nonzero element chosen this way is \(-1/(2^s-1)\), since its sum over \(V\) vanishes. If \(j\) such primes are selected, each nonconstant Fourier coefficient has absolute value \((2^s-1)^{-j}\). The disjoint blocks in the proof of Lemma~\ref{typical} show that \(j\to\infty\) in probability. Thus all those coefficients tend to zero after averaging. Fourier inversion gives the uniform limit on \(V\).

For \(s=1\) put \(P_\theta=\prod_{\ell\in R_\theta}\ell\). The vector at every selected prime is forced. The nontrivial Fourier coefficient of their sum has numerator
\[
 \sum_{\substack{u\le Y\\(u,P_\theta)=1}}\mu^2(u)\chi_4(u)
 =
 \sum_{\substack{v\le\sqrt Y\\(v,P_\theta)=1}}\mu(v)
 \sum_{\substack{b\le Y/v^2\\(b,P_\theta)=1}}\chi_4(b),
\]
where \(\chi_4\) is the nontrivial character modulo four. Indeed \(2\mid P_\theta\), so \(\chi_4(v^2)=1\) for every allowed \(v\). By inclusion and exclusion over divisors of \(P_\theta\), the inner sums are bounded in terms of \(P_\theta\) since the partial sums of \(\chi_4\) are bounded. The numerator is \(O_{P_\theta}(\sqrt Y)\) and the denominator is asymptotic to \(b_{R_\theta}Y\) by Lemma~\ref{count}. This again gives uniformity, also after translation by the fixed contribution.

By Lemma~\ref{typical} the exceptional completions omitted in the proof of Theorem~\ref{law} have vanishing proportion. The zero vector corresponds to total reality, and every nonzero vector gives a totally imaginary field because the extension is Galois. The two multipliers are independent of \(\theta\), so the same summable majorant applies to each signature. Dividing by the resulting masses proves the conditional limit laws. Finally an odd order group has no nontrivial element of order two.
\end{proof}

\section{From the limit law to prescribed quotients}\label{prooftargets}
\begin{proof}[Proof of Theorem~\ref{targets}]
A quotient \(H\twoheadrightarrow A\) always gives \(pH\twoheadrightarrow pA\). The latter condition suffices as soon as \(H\) has at least as many factors of exact order \(p\) in its elementary divisor decomposition as \(A\). Indeed all prime-to-\(p\) requirements are unchanged. For the \(p\)-part order the exponents decreasingly. A surjection onto a finite abelian \(p\)-group exists precisely when each requested exponent is bounded by the corresponding available one, padding by zeros. Necessity follows by reducing the induced surjections on \(p^{j-1}H/p^jH\) for each \(j\ge1\), which count the factors of exponent at least \(j\). Sufficiency follows by coordinate projection and reduction. Multiplication by \(p\) subtracts one from each positive exponent, so a surjection after multiplication already matches every requested exponent at least two. The available factors of order exactly \(p\) account for the remainder. Theorem~\ref{law} now proves the probability formula.

If \(\ex A\mid p\), the reduced target vanishes. If \(\ex A\nmid n\), use Lemma~\ref{gen}. Suppose \(\ex A\mid n\) but \(pA\ne0\). Choose a decomposition of \(D\) into cyclic factors. Assign one distinct prime to each factor of order \(e>p\) as above, with all maps at \(S_*\) zero. Then \(f_\theta\) is injective, the pattern is admissible and \(U_\theta\) embeds in \(V\). Thus \(pU_\theta=0\), giving a positive mass of failures.

For a positive mass of successes, use this same construction with a cyclic factor of order \(n\) in an invariant factor decomposition, and add \(r\) primes congruent to one modulo \(n\), each mapping onto this factor. Here \(r\) is the number of generators of \(A\) and \(n>p\). Differences with the original coordinate embed \(C_n^r\) into \(\ker f_\theta\) as a direct summand of \(U_\theta\), since projection onto the new coordinates is a left inverse. Thus \(pU_\theta\) maps onto \(pA\). The pattern has strictly positive weight. This proves both strict inequalities.
\end{proof}

\subsection{Effective truncation of the mixing measure}
When some \(e>p\) occurs, let \(W_L\) be the total admissible weight with all extra primes at most \(L\), taking \(L\ge2\) integral. Once \(W_L>0\), let \(P_L\) be the probability from this truncation. Put
\[
 H_*=\prod_{\ell\in S_*}\ \sum_{\varphi_\ell}
       \ell^{-b_\ell(\varphi_\ell)/a},
 \qquad
 E_L=H_* \exp\!\left(\frac{d}{\beta-1}\right)
              \frac{d L^{1-\beta}}{\beta-1},
\]
where maps at \(S\) must be zero. The omitted weight is at most \(E_L\). To see this, choose one omitted prime, sum its possible contributions and majorize all remaining choices by the unrestricted product. The inequalities \(\sum_{j>L} j^{-\beta}\le L^{1-\beta}/(\beta-1)\) and \(1+x\le e^x\) give the claim. For any event the error of the normalized probability is at most \(E_L/(W_L+E_L)\), by writing the full law as a mixture of the truncation and its tail. If \(n=p\), there is no infinite tail. This estimates the limiting measure, without an error estimate for counting fields up to finite discriminant.

\subsection{The cyclic quartic case}
\begin{corollary}[The cyclic quartic case]\label{quartic}
Take \(D=C_4\) and \(S=\{2\}\). For \(r\ge1\), the limiting probability of an ordinary genus quotient \(C_4^r\) is
\[
 1-\frac{\sum_{j=1}^r e_j}{H-1},\qquad
 H=\prod_{\ell\equiv1\bmod4}(1+q_\ell),\qquad
 q_\ell=\frac{2}{(\ell+1)\sqrt{\ell}},
\]
where the product runs over primes and \(e_j\) is the elementary symmetric sum of degree \(j\) in the \(q_\ell\). For \(S=\varnothing\), append the additional variable \(q_2=1/(12\sqrt2)\) both to the product and to the elementary symmetric sums. In particular
\[
 \begin{aligned}
 0.098314 &\ \le P_{C_4,\{2\}}(C_4)\le\ 0.098338,\\
 0.126698 &\ \le P_{C_4,\varnothing}(C_4)\le\ 0.126720.
 \end{aligned}
\]
The same law holds separately for each signature.
\end{corollary}
\begin{proof}
Here \(a=2\). First exclude ramification at two. The pattern consists of a nonempty set of primes of inertia order four. Each allows two choices of generator, has discriminant exponent three and displaces the elementary factor \(1+1/\ell\). This gives \(q_\ell\). For \(j\) such primes the kernel to \(D/V\) consists of the tuples in \(C_4^j\) with even coordinate sum. Subtracting multiples of the first coordinate generator from the other generators gives \(U_\theta\simeq C_4^{j-1}\oplus C_2\). Thus \(j\ge r+1\) is necessary and sufficient in the law. Apply Theorem~\ref{targets} and Corollary~\ref{signature}.

Now allow ramification at two. The images of \(-1,5\) in \(C_4\) determine a local map from \(\Z_2^\times\), with two choices for the former and four for the latter. The zero map and the three quadratic maps have total mass
\(W_0=1+2^{-2}+2\cdot 2^{-3}=3/2\).
Indeed the nonzero quadratic maps have conductor exponents \(2,3,3\), each occurring twice among the four characters. Their inertia images vanish modulo \(V\) and only add elementary factors. For each of the four surjections the two faithful characters have conductor exponent four and the square has exponent three, since \(5\) generates \(1+4\Z_2\) topologically and \(v_2(5^{2^i}-1)=i+2\) by squaring. The summed discriminant exponent is eleven. Dividing the total surjective mass \(4\cdot 2^{-11/2}\) by \(W_0\) gives exactly \(q_2\). Each surjection adds one order-four coordinate. At least one such coordinate, dyadic or odd, is required.

For the numerical enclosures write \(S_L,H_L\) for the partial sum of the \(q_\ell\) and product of \(1+q_\ell\) through \(L=10^8\), including the dyadic term when allowed. Every omitted prime belongs to one of \(5760\) reduced residue classes congruent to one modulo four for the modulus \(w=4\cdot3\cdot5\cdot7\cdot11\cdot13=60060\), by the Chinese remainder theorem. Bounding the first term in each progression and integrating the rest gives a tail sum
\[
 u\le 2\cdot5760\left(L^{-3/2}+\frac{2}{w\sqrt L}\right)
 <t=0.0000384.
\]
Appending a weight \(q\) increases \(1-S_L/(H_L-1)\) since \(1-1/H_L\le S_L\). The remaining product is at most \(\exp(u)\le1/(1-u)\). Hence
\[
 1-\frac{S_L}{H_L-1}
 \le P_{C_4,S}(C_4)
 \le 1-\frac{S_L+t}{H_L/(1-t)-1}.
\]
Indeed \((S_L+u)/(H_L/(1-u)-1)\) is decreasing on \([0,t]\), since the denominator at zero is at most \(S_LH_L\) and the denominator has nonnegative second derivative. The code uses scale \(M=10^{30}\). The integer part of \(Mq_\ell\) is the integer square root of \(\lfloor4M^2/((\ell+1)^2\ell)\rfloor\). At two use the integer square root of \(\lfloor M^2/288\rfloor\). Upper and lower approximations differ by \(1/M\) before multiplication. Rounding each product outward and rounding the final bounds outward to six decimals gives the two intervals.
\end{proof}
As a small caution, two ramified quartic coordinates alone need not give \(C_4\) in the ordinary genus group. For the two primes \(5,13\) and both local maps of order four, \(T=C_4^2\), \(f\) may be taken to be addition, and \(c=(2,2)\). The kernel is cyclic of order four but the ordinary quotient has order two. This is why the real-place step of Lemma~\ref{kernel} is essential.

\section{Growing targets and weighted convergence}\label{movingproof}
\begin{lemma}[Normal limit conditional on a pattern]\label{normal}
In the model of Lemma~\ref{typical}, fix \(R=R_\theta\). Then
\[
 \frac{k-h\log\log Y}{\sqrt{h\log\log Y}}\ \Longrightarrow\ N(0,1).
\]
For \(p=2\) the limit is independent of the image of complex conjugation in \(V\).
\end{lemma}
\begin{proof}
We supply a uniform estimate for deleting a bounded number of extra primes. In the notation of Lemma~\ref{count}, for any fixed integer \(j\ge0\) and set \(J\) of at most \(j\) primes outside \(R\), one has
\[
 A_{R\cup J}(T)=b_{R\cup J}T(\log T)^{h-1}
      +O_{R,j,D}\big(T(\log T)^{h-2}\big)\qquad(T\ge3).
\]
Indeed for \(h\ge2\) the induction for \(B_h\) there gives the corresponding one-logarithm saving. For \(B_2\) the integrated error in \(B_1(t)/t^2\) is bounded, and thereafter integrating \((1+\log t)^{i-2}/t\) for \(i\ge2\) costs only one power of the logarithm. In the final convolution the absolute sum of the coefficients of \(G_{R\cup J}\) at any fixed \(\sigma\in(1/2,1)\) is uniformly bounded. At the extra primes replace the original local polynomials by the local factors of \(\zeta_L^{-h}\), each of bounded coefficient norm at \(\sigma\). For \(v\le\sqrt T\), replacing \((\log(T/v))^{h-1}\) by \((\log T)^{h-1}\) costs \(O_h((\log T)^{h-2}\log v)\) for \(h\ge2\). The tail \(v>\sqrt T\) costs a relative \(O(T^{-(1-\sigma)/2})\) by absolute convergence. For \(h=1\) use the power saving in \(B_1(T/v)\) on the same short range and the identical tail bound. The leading constants for these sets are bounded below by a positive constant by Lemma~\ref{count}.

Put \(L_0=\log\log Y\) and \(Z=Y^{1/\exp(L_0^{1/3})}\). For allowed primes \(\ell\le Z\) put \(q_\ell=z_\ell/(\ell+z_\ell)\). Ignore primes with \(q_\ell=0\). For distinct primes in a set \(J\) of size at most \(j\), put \(b=\prod_{\ell\in J}\ell\). Their joint inclusion probability is
\[
 \frac{A_{R\cup J}(Y/b)\prod_{\ell\in J}z_\ell}{A_R(Y)}
 =\left(\prod_{\ell\in J}q_\ell\right)
   \big(1+O_{R,j,D}(\exp(-L_0^{1/3}))\big).
\]
Here \(b\le Z^j\), so \(\log(Y/b)/\log Y=1+O_j(\exp(-L_0^{1/3}))\). For independent Bernoulli variables with these probabilities the mean and variance both equal \(hL_0+O_{R,D}(1+L_0^{1/3})\) by Mertens' theorem in arithmetic progressions \cite{mertens} and convergence of \(\sum q_\ell^2\).

For clarity, let \(k_Z\) be the sum of the actual inclusion indicators through \(Z\). Expand its \(j\)-th moment centered at the independent mean. In each monomial merge repeated indicators using idempotence. The total difference from the independent moment is \(O_{R,j,D}((1+L_0)^j\exp(-L_0^{1/3}))\), since the sum of weights of products on \(i\) distinct indices is at most \((\sum q_\ell)^i\). This tends to zero for each fixed \(j\). The independent centered moments divided by \((hL_0)^{j/2}\) tend to the Gaussian moments. Indeed singletons disappear and each block of size at least two contributes at most the sum of variances. Only pair partitions survive, with collisions between their indices negligible since individual variances are bounded. The Gaussian distribution is determined by its moments. Finally the expected number of prime factors above \(Z\) is
\[
 \ll_{R,D}\sum_{Z<\ell\le Y}z_\ell/\ell=O_{R,D}(1+L_0^{1/3})
\]
by the upper bound in Lemma~\ref{count} applied at \(Y/\ell\). Markov's inequality removes this tail at the square-root scale.

For \(p=2,\ s\ge2\) the character estimate in Corollary~\ref{signature} holds conditionally on the entire support, and the expectation of its bound tends to zero. For \(p=2,\ s=1\), weight the preceding moment expansion by \(\chi_4(u)\). The estimate in Corollary~\ref{signature} with \(R\cup J\) gives a signed numerator \(O_{R,j}(\sqrt{Y/b})\) for joint inclusion, since at most \(2^{|R|+j}\) terms enter inclusion--exclusion. After division by \(A_R(Y)\) even the crude bound \(O_{R,j}((1+L_0)^j(1+Z)^j/\sqrt Y)\) for the total signed contribution tends to zero. Thus each sign separately has half the unsigned limiting moments before conditioning. Its probability tends to one half, and the discarded tail remains negligible conditionally. This proves independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{moving}]
For each fixed admissible pattern, discard the exceptional completions of Lemma~\ref{kernel}, of conditional probability tending to zero. Then \(p\Gen(K)\simeq pU_\theta\) and \(r_p(\Gen(K))=k+O_\theta(1)\). Since \(Y=(X/Q_\theta)^{1/a}\), changing \(h\log\log Y\) to \(m_X\) also costs only \(O_\theta(1)\). Lemma~\ref{normal} gives a continuous limit, so convergence of distribution functions is uniform on the real line, by subdivision into finitely many intervals of arbitrarily small Gaussian mass. This holds on either permitted signature. The same argument works for strict inequalities by continuity.

For finite abelian groups \(G,A\), a surjection \(G\twoheadrightarrow A\) exists exactly when \(pG\twoheadrightarrow pA\) and \(r_p(G)\ge r_p(A)\). This follows by sorting the exponents of cyclic factors for each prime. Multiplication by \(p\) subtracts one from the positive \(p\)-exponents and preserves the other parts. Thus for fixed \(\theta\) the error is uniform over \(A\), since its group condition is simply an indicator times the normal tail. First sum over a finite set of patterns. The complement is controlled uniformly by the summable bound in Section~\ref{prooflaw}. Taking increasing finite sets proves the first assertion.

Even on exceptional completions \(p\Gen(K)\) is a quotient of a subgroup of \(pT_\theta\), by the description of the ordinary genus group. For any fixed \(u\ge0\) the majorant
\(\sum_\theta |pT_\theta|^u Q_\theta^{-1/a}\)
is finite, since the extra factor at each new prime is at most \(d^u\), while the exponent \(\beta\) of Section~\ref{patterns} is strictly greater than one whenever new primes occur. The same finite-set argument in weighted total variation proves the last assertion, on each permitted signature as well.
\end{proof}

\subsection{Relative errors for rare quotients}\label{rareproof20}
Keep \(D,S\) fixed and take targets \(A\) of exponent dividing \(n\).
Write \(t(A)=r_p(A)-r_p(pA)\) for the number of elementary
divisors equal to \(p\). For each \(e\mid n\) with \(e>p\)
use the tame discriminant exponent \(a_e=d(1-1/e)\). Define
\[
 C(A)=\min\left\{\sum_e a_e j_e:
    \bigoplus_e (pC_e)^{j_e}\twoheadrightarrow pA,\quad
                       j_e\in\Z_{\ge0}\right\}.
\]
Set \(g(v)=(2+v)\log(3+v)\) for \(v\ge0\), and put
\[
 L(A)=C(A)\log g(C(A)),\qquad F_X(A)=\log X-L(A).
\]
The empty choice is allowed. The minimum is finite by using
copies of \(C_n\) if \(n>p\), and \(pA=0\) if \(n=p\).
Let \(\mathcal E_A\) consist of admissible patterns with
\(pU_\theta\twoheadrightarrow pA\), and let \(\mathbb E_A\)
denote expectation under their normalized weights \(w_\theta\).
Their probability among all admissible patterns is
\(P_A=P_{D,S}(A)>0\) by Theorem~\ref{targets}.

\begin{theorem}[Discriminant threshold and relative asymptotic]\label{rare20}
Fix \(B\in\R\). Along every sequence with
\(F_X(A)/(1+C(A))\to+\infty\) and
\(t(A)\le m_X+B\sqrt{m_X}\),
\[
\begin{split}
 \Pr_X(\Gen(K)\twoheadrightarrow A)
 &\sim P_A\left(1-\frac{L(A)}{\log X}\right)^{h-1}\\
 &\quad{}\times
 \mathbb E_A\left[1-\Phi\left(
 \frac{r_p(A)-r_p(U_\theta)+s-m_X}{\sqrt{m_X}}\right)\right].
\end{split}
\]
This holds also on each signature of positive limiting mass.
If \(D\) is a \(p\)-group, the expectation can be replaced by
\(1-\Phi((t(A)-m_X)/\sqrt{m_X})\). For any \(D\), it can be
replaced by one if \((m_X-t(A))/\sqrt{m_X}\to\infty\).
Conversely if \(F_X(A)/(1+C(A))\to-\infty\), then for all
sufficiently large \(X\) no field in the family has the quotient,
with no restriction on \(t(A)\).
\end{theorem}

\begin{proof}
Write \(C=C(A)\), \(L_A=L(A)\), \(F=F_X(A)\) and
\(W_A=\sum_{\theta\in\mathcal E_A}w_\theta\).
The key point is a necessary condition even on completions for
which Lemma~\ref{kernel} does not apply. In the notation of that
lemma every element of \(\ker f\) projects into \(U_\theta\).
Multiplication by \(p\) kills all the variable coordinates.
Thus \(p\ker f\) embeds in \(pU_\theta\), and \(p\Gen(K)\)
is its quotient. A subgroup of a finite abelian group is
isomorphic to a quotient of it, by dualizing the inclusion
and using the cyclic decomposition. Hence any success requires
\(\theta\in\mathcal E_A\).

\emph{Cost of the exceptional primes.}
Let \(j_e\) count the extra primes of order \(e\) outside \(S_*\).
On \(\mathcal E_A\) we have \(\sum a_e j_e\ge C-O_{D,S}(1)\).
Indeed \(pT_\theta\) surjects onto \(pA\) by the same subgroup
argument. The finitely many possible contributions at \(S_*\)
are covered by boundedly many copies of \(pC_n\) if \(n>p\).
For \(n=p\) they vanish. List the extra primes in increasing
order and write \(b_i\) for their discriminant exponents and
\(J=\sum_i b_i\). The \(i\)-th such prime is at least
a constant times \(i\log(2+i)\) by the prime counting bound.
Assign its \(b_i\) consecutive positions in a list of length
\(J\). Each such position \(j\) has \(j\le di\), so the prime
is at least a constant depending on \(D\) times \(g(j)\). Hence
\[
 \log Q_\theta\ge\sum_{j=1}^J\log g(j)-O_D(J)
         \ge J\log g(J)-O_D(J+1).
\]
For the last inequality use \(g(J)/g(j)\le(J/j)^2\) and
the factorial estimate. Since \(J\ge C-O_{D,S}(1)\) and
\(v\log g(v)-c v\) is eventually increasing for any fixed
\(c\), this yields \(\log Q_\theta\ge L_A-O_{D,S}(C+1)\). This already proves impossibility above the stated
threshold since \(\D_K\ge Q_\theta\).

For a lower bound on \(W_A\), choose the minimizing list of
inertias and first add fixed coordinates giving an isomorphism
onto the product of the cyclic factors of \(D\) of order \(>p\)
in an invariant factor decomposition. Take all maps at \(S_*\)
zero. Assign each listed inertia to the factor of order \(n\),
using a subgroup of the specified order. Projection from
\(U_\theta\) onto the listed coordinates is onto since the
fixed coordinates can cancel their entire sum. Use the first
available distinct primes \(1\bmod n\) outside \(S_*\).
The prime number theorem for this fixed progression bounds
their largest member by \(O_{D,S}((C+2)\log(C+3))\).
The denominator factors in \(w_\theta\) cost \(O_{D,S}(C+1)\)
in the logarithm. Consequently, as \(C\to\infty\),
\[
 \log W_A\ge -L_A/a-O_{D,S}(C+1).
\]
For bounded \(C\), the possible \(pA\) form a finite list
and \(W_A\) is bounded away from zero.

Choose a fixed \(0<\eta<1/a\) so small that
\((1/a-\eta)a_e>1\) for every listed type \(e\).
For either \(u=1/a-\eta\) or \(u=1/a\), we claim
\[
 \sum_{\theta\in\mathcal E_A} Q_\theta^{-u}
       \le \exp\{-u L_A+O_{D,S,\eta}(C+1)\}.
\]
If there are no types this is immediate. Otherwise put
\(x=g(C)\), multiply each possible local weight of type \(e\)
by \(x^{u a_e}\), then divide by \(x^{u(C-O_{D,S}(1))}\)
using the necessary cost bound. The unrestricted product
after multiplication is at most a fixed factor times
\(\prod_e\prod_\ell(1+d(x/\ell)^{u a_e})\) over primes
\(\ell\), since at most \(d\) maps occur at a tame prime.
For fixed \(\alpha>1\) the logarithm of
\(\prod_\ell(1+d(x/\ell)^\alpha)\) is \(O(x/\log x)=O(C+1)\).
Below \(\sqrt x\) the trivial bound costs \(O(\sqrt x\log x)\).
From there to \(x\), sum \(O(1+j)\) per prime in
\((2^{-j-1}x,2^{-j}x]\) using
\(\pi(y)\ll y/\log y\). Above \(x\), the intervals
\((2^jx,2^{j+1}x]\) cost \(O(2^{(1-\alpha)j}x/\log x)\) each.
This proves the claim. In particular
\(\log P_A=-L_A/a+O_{D,S}(C+1)\).

For every fixed \(\delta>0\), the contribution with
\(\log Q_\theta>L_A+\delta F\) satisfies
\[
 \frac1{W_A}\sum_{\substack{\theta\in\mathcal E_A\\
                  \log Q_\theta>L_A+\delta F}}
           Q_\theta^{-1/a}\le \exp(-\eta\delta F+O(C+1)) .
\]
Indeed extract \(\exp(-\eta(L_A+\delta F))\) and apply
the tilted estimate and the lower bound for \(W_A\).
In the positive range \(C+1=o(F)\) and
\(F/(\log X/\log\log X)\to\infty\). Indeed either
\(F\ge(\log X)/2\) or \(C\gg\log X/\log\log X\) by
the definition of \(L_A\). By Lemma~\ref{count}, after division
by \(X^{1/a}F^{h-1}W_A\), the count of completions
omitted here is also \(o(1)\). This controls omitted fields
even relative to the rare event.

\emph{Uniform completion.}
It remains to justify the normal limit and signature argument
uniformly for \(\log Q_\theta\le L_A+F/2\).
Put \(Y=(X/Q_\theta)^{1/a}\), \(R=R_\theta\) and
\(M=\log\log X\). Then \(\log Y\ge F/(2a)\)
and \(|R|\ll_{D,S}\log X/\log\log X\) by the factorial bound
on the product of distinct primes. For \(T\ge\sqrt Y\) and
\(R'\) obtained by adding any bounded number of primes to \(R\),
the count in Lemma~\ref{normal} holds with relative error
\(O(e^{-M/2})\). Here are the bounds giving this uniformity.
Take \(\sigma=1-1/M\). For large \(X\),
\[
 \sum_v |g_{R'}(v)|v^{-\sigma}+ b_{R'}^{-1}\ll M^{O(1)} .
\]
The allowed factors after the linear cancellation in
Lemma~\ref{count} cost \(O_D(\sum_\ell\ell^{-2\sigma})\)
in the logarithm, treating finitely many small primes separately.
The excluded factors cost \(O_D(\sum_{\ell\in R'}\ell^{-\sigma})\).
Up to \(e^{2M}\) this is \(O_D(\log M)\) by Mertens' theorem,
and above that point the cardinality bound suffices. The same
estimates apply to the reciprocal at one. In the convolution
of Lemma~\ref{normal} the tail beyond \(\sqrt T\) thus costs
\(M^{O(1)}T^{-1/(2M)}\) relatively. For the remaining terms
use \(\log v/v^{1/M}\ll M\) when replacing the logarithmic
power. The resulting relative error including the ideal count
is \(O(M^{O(1)}/\log T)\), proving the assertion.

Use the cutoff \(Z\) of Lemma~\ref{normal}. The joint inclusion
estimate there now holds uniformly for each fixed moment order.
The extra exclusions change the independent means and variances
by \(O_D(\log M)\), and \(\log\log Y=M+O_D(\log M)\).
For primes between \(Z\) and \(\sqrt Y\) apply the new estimate
at \(T=Y/\ell\), giving inclusion probability at most
\(2z_\ell/\ell\). At most one larger prime occurs. Hence
the discarded count has expectation \(O_D(1+M^{1/3})\).
For \(p=2\) the same moment comparison on primes \(3\bmod4\)
has leading mean \(hM/2\), so their count tends to infinity
in probability. The character argument for \(s\ge2\) applies
unchanged. For \(s=1\) the signed moment bound at order \(j\)
is at most
\[
 O_j\big(2^{|R|+j} M^{O_j(1)} (1+Z)^j/\sqrt Y\big)=o(1)
\]
since \(|R|=o(\log Y)\) and \(\log Z=o(\log Y)\). Finally failure to span given \(k\)
has probability at most \(p^s p^{-k}\) by summing over
hyperplanes, and \(k\to\infty\) in probability. These estimates
prove the uniform normal limit centered at \(m_X\), on each
signature, and show that exceptional completions have uniformly
vanishing probability.

The count of all completions at such a pattern, before imposing
surjectivity, is therefore
\[
 (1+o(1))\,b_{S_*}a^{1-h} X^{1/a}(\log X)^{h-1}
      w_\theta(1-\log Q_\theta/\log X)^{h-1}.
\]
On typical completions use Lemma~\ref{kernel} and the two tests
in Theorem~\ref{moving}. The bounded signature correction in
the rank gives a uniform \(o(1)\) error in the normal tail.
Under the weights on \(\mathcal E_A\) the ratio
\((\log X-\log Q_\theta)/F\) tends to one in probability by
the two cost bounds. On the retained patterns it lies between
\(1/2\) and \(1+O((C+1)/F)\). Consequently after summation
the last factor can be replaced by \((F/\log X)^{h-1}\)
with error \(o(W_A(F/\log X)^{h-1})\) after removing the
common counting scale.
Divide by the count in Theorem~\ref{law}, cancelling also the
fixed signature fraction when appropriate. The resulting error
is \(o(P_A(F/\log X)^{h-1})\). Since \(r_p(U_\theta)\ge r_p(pA)\), the normal
tail is bounded below by \(1-\Phi(B+s/\sqrt{m_X})\), which stays positive.
This gives relative error and the asserted replacement by one
far below the central range.

\emph{Removing the mixture for a \(p\)-group.}
Let \(D\) be a \(p\)-group. Among the extra coordinates of
a successful pattern, keep a bounded set whose images generate
\(D/V\) together with the fixed coordinates at \(S_*\).
Projection need not preserve the kernel, so we justify deletion
by a torsion count. Write \(P=pD\) and \(T'=pT_\theta\).
The map \(T'\to P\) is onto and its kernel is \(pU_\theta\).
For every \(1\le i\le\log_p n\), keep additionally a bounded
set of extra coordinates whose \(p^i\)-torsion images span
the image of \(T'[p^i]\) in \(P\), together with the fixed
coordinates. Such a set exists by successively increasing the
subgroup order, at most \(\log_2|P|\) times per level.
Thus deleting any remaining coordinates keeps all these images
and admissibility unchanged. It subtracts precisely the deleted
cyclic summands of \(T'\) from the elementary divisors of the
kernel, by the formula
\[
 |(pU_\theta)[p^i]|=|T'[p^i]|/|\im(T'[p^i]\to P)|.
\]
To ensure enough factors even after this subtraction, keep also
the largest extra coordinates in number
\(r_p(pA)+\lceil\log_p|P|\rceil\), or all if fewer.
At each level where a deleted summand of \(T'\) contributes,
all these largest summands contribute as well. The kernel
loses at most \(\log_p|P|\) in the count at that level relative
to the retained source, by taking successive ratios in the
display. Other levels are unchanged from the original kernel.
The smaller pattern \(\theta'\) still belongs to \(\mathcal E_A\).

Consequently at most \(r_p(pA)+O_D(1)\) extra coordinates
need be retained. Let \(\Lambda\) be the finite sum of all
individual extra local weights over primes and maps. For a
given retained pattern the total weight of reinserting \(j\)
coordinates is at most \(w_{\theta'}\Lambda^j/j!\), by ordering
the additions and allowing repetitions in the upper bound.
Summing over all smaller successful patterns and dividing by
\(W_A\) bounds the probability of needing at least \(b\)
deletions in this construction by
\(\sum_{j\ge b}\Lambda^j/j!\). Since the fixed coordinates
contribute bounded rank, \(r_p(U_\theta)-r_p(pA)\) is uniformly
tight and nonnegative. The bounded derivative of \(\Phi\)
on each fixed truncation and the factorial tail prove the
remaining replacement.
\end{proof}

\begin{example}[Cyclic quartic fields]
Fix \(0<\epsilon<1\). For \(D=C_4\), \(A=C_4^r\) one has \(C(A)=3r\),
\(t(A)=0\) and \(h=1\). Thus on either signature the actual
probability is asymptotic to the expression in
Corollary~\ref{quartic} uniformly for
\(1\le r\le(1-\epsilon)\log X/(3\log\log X)\).
For general fixed \(S\), start with the expression for \(S=\varnothing\)
and omit the variables \(q_\ell\) with \(\ell\in S\) from both
the product and the symmetric sums. Indeed each excluded prime
admits only the zero map, so it contributes no order-four
coordinate, and the common elementary factors cancel on normalization.
Indeed the upper endpoint has \(L(A)/\log X\to1-\epsilon\),
so \(F_X(A)/(1+C(A))\) tends uniformly to infinity.
At \(r\ge(1+\epsilon)\log X/(3\log\log X)\) the same comparison
gives impossibility. More precisely, writing \(M=\log\log X\),
the same alternatives apply with \(1\mp\epsilon\) replaced by
\(1\mp b(X)/M\) for any \(b(X)\to\infty\) with \(b(X)=o(M)\).
At either endpoint \(\log g(3r)=M+o(1)\), so
\(F_X(A)/(1+3r)\) tends to the corresponding signed infinity.
For smaller or larger \(r\) respectively, use the increase of
\(g\) and the decrease of \(\log X/(1+3r)\).
The distinction between relative and
absolute error matters here since
\(\log P_A\sim-(3/2)r\log r\) as \(r\to\infty\).
\end{example}

\subsection{Moments as finite sums of Euler products}\label{moments}
Let \(P=pD\). At a prime \(\ell\in S_*\), take the local choices \(\phi\) of Section~\ref{patterns} with weights \(w_\ell(\phi)=\ell^{-b_\ell/a}\). At any other prime take an empty choice of weight one or one of the maps of order greater than \(p\) with weight \(\ell^{-b_\ell/a}/(1+z_\ell/\ell)\). Write \(B_\phi=p\im\phi\le P\), zero for an empty choice. Denote by \(\mu(H,P)\) the M\"obius function of the subgroup lattice, characterized by \(\sum_{J\le H\le P}\mu(H,P)=\mathbf 1_{J=P}\).

\begin{proposition}[Homomorphism moments]\label{momentprop}
For \(A=\bigoplus_{i=1}^b C_{q_i}\), let \(\widehat P\) be the character group of \(P\), and define
\[
 M(A)=\frac{1}{|P|^b}\sum_{H\le P}\mu(H,P)
  \sum_{\chi\in\widehat P^b}\prod_\ell
  \left(\sum_{\substack{\phi:\ B_\phi\le H\\
       \chi_i|_{B_\phi[q_i]}=1\ (1\le i\le b)}}
    w_\ell(\phi)\prod_{i=1}^b |B_\phi[q_i]|\right).
\]
All products converge absolutely. With \(0\) denoting the trivial group, \(M(0)>0\) and
\[
 \lim_{X\to\infty}\mathbb E_X|\operatorname{Hom}(p\Gen(K),A)|
 = M(A)/M(0).
\]
The corresponding surjection limit is \(\sum_{J\le A}\mu(J,A)M(J)/M(0)\). The formulas hold for either permitted signature and give mixed moments by taking sums of targets and applying inclusion--exclusion in each variable.
\end{proposition}
\begin{proof}
Multiplication by \(p\) identifies \(D/V\) with \(P\). Thus admissibility means \(f_\theta:B=pT_\theta\to P\) is onto, and \(C=pU_\theta=\ker(f_\theta|_B)\). Indeed \(f_\theta(pt)=0\) exactly when \(f_\theta(t)\in V\). For admissible data,
\[
 |\operatorname{Hom}(C,C_q)|=|C[q]|
 =\frac{|B[q]|}{|P|}
        \#\{\chi\in\widehat P:\chi|_{f_\theta(B[q])}=1\}.
\]
The first equality follows on cyclic summands. The second counts the kernel on \(B[q]\) by counting characters of \(P/f_\theta(B[q])\). Each local summand \(B_\phi\) is mapped by inclusion, so the character restrictions are exactly the local ones in the product. Multiply these identities, insert the subgroup sum to require surjectivity, and expand. The displayed character expression can be evaluated on every pattern before multiplying by the indicator, so the sum over nonadmissible patterns cancels. The extra multiplicities are at most \(d^b\) per prime. Absolute convergence follows from the estimate in Section~\ref{patterns}. Thus \(M(0)\) is the positive admissible mass. Since the homomorphism count is bounded by \(|C|^b\), weighted convergence proves the claimed limits. Grouping homomorphisms according to their image and inverting on the subgroup lattice gives the surjection formula.
\end{proof}

\section{The norm component over a fixed base}\label{proofbase}
\begin{proof}[Proof of Theorem~\ref{base}]
Let \(K^g\) denote the ordinary genus field. Write \(\widetilde B\) for the normal closure of \(B\) and \(H_B\) for its ordinary Hilbert class field, meaning the Hilbert class field of \(B\). The normal closure of \(H_B\) is unramified outside \(S\) at finite primes. Indeed each conjugate is unramified there by the tower formula for ramification indices and composita of unramified local fields remain unramified. Every prime in \(S\) is unramified in \(K^g\). Therefore the intersection of these two Galois extensions is everywhere unramified at finite primes over \(\Q\). Minkowski's discriminant bound \cite{neuk} forces it to be \(\Q\). This proves linear disjointness and in particular \([BK:\Q]=bd\).

The field \(H_BK^g\) is abelian over \(BK\), with group
\[
 \Gal(H_BK^g/BK)=\Gal(H_B/B)\times\Gal(K^g/K).
\]
Both factors come from unramified extensions split at real places, properties preserved by base change and compositum. Artin reciprocity \cite{neuk} gives a surjection from \(\Cl(BK)\). Its first component is the norm to \(\Cl(B)\), by restriction of Frobenius and the residue-degree formula for the norm of a prime. Surjectivity of the joint map gives the asserted quotient from the norm kernel. In particular no coprimality of the target group orders has been used.

We verify the multiplicity in passing to composita. If \(B K_1\) and \(B K_2\) are isomorphic over \(\Q\), their normal closures coincide in a fixed algebraic closure. They equal \(\widetilde B K_1=\widetilde B K_2\). The compositum \(K_1 K_2\) is unramified at \(S\), hence disjoint from \(\widetilde B\) by the preceding argument. Intersecting the equality with \(K_1 K_2\) gives \(K_1=K_2\).

Finally \(\D_J=\D_B^d\D_K^b\). Locally at each prime at least one factor is an unramified algebra. Tensoring its ring of integers with that of the other gives a product of integrally closed unramified local extensions of the latter, by finite \'etaleness. Thus the product basis computes the full discriminant, and its trace matrix is the tensor product of the two trace matrices. Substitute \((X/\D_B^d)^{1/b}\) for the bound in Theorems~\ref{law} and~\ref{targets}, giving the stated constant.
\end{proof}

In particular, with \(B\) fixed, apply Theorem~\ref{moving} at \(X'=(X/\D_B^d)^{1/b}\) to the bijection with these composita. It gives the same uniform quotient approximation for the specified genus contribution, whether or not \(\Cl(B)\) has common factors with the target.

\section{Applications to elliptic curves}\label{app}
\begin{proof}[Proof of Corollary~\ref{ell}]
Compose the first component of Theorem~\ref{base} with \cite[Theorem G]{strict} and the second with the chosen map to \(A\). The field equality follows since the torsion coordinates are unchanged by extension of the base. A group of order \(d\) has exponent dividing \(d\). By Lemma~\ref{gen} every target of exponent \(e\) from this genus construction requires \(e\mid n\mid d\). Theorem~\ref{targets} gives positive density for \(D=C_e\), including the case \(e\) prime. This proves the degree assertion.
\end{proof}

For example take a fixed generating quadratic field in \cite[Theorem D]{seven}. For \(N=3\), the quoted odd-level theorem gives two factors of order three. Choose \(D=C_3\). For any fixed \(r\), the limiting proportion among these cubic extensions with \(r\) additional genus factors of order three is one. Thus the class group of the composite has a quotient \(C_3^{r+2}\) on that subfamily. Even if the two old factors are themselves supplied by genus theory, the joint norm map prevents double counting.

For an arbitrary non-CM \(E_0/\Q\) take instead a field of \cite[Theorem F]{seven} with all generating signs positive. For a requested integer \(q\ge2\) put \(L=q\prod_{\ell\mid q}\ell^{a_\ell'+2b_\ell'}\), where \(a_\ell',b_\ell'\) are the constants of \cite[Theorem F]{strict} at exponent two over \(\Q\). Its full-level bound and \(h_\ell\ge m\) give a quotient \(C_q^{2m}\) over \(B=F(E_0[L])\). Applying Theorem~\ref{base} now gives \(C_q^{2m}\oplus A\) in the same way. Only the genus factor has been used in the relative degree constraint. Neither this argument nor a norm surjection implies a splitting of the class group sequence.

\section{Uniformity in the Galois group}\label{growing}
Write \(M=\log\log X\), \(L_*=\log(2dM)\) and \(\bar\Phi=1-\Phi\). Fix \(p,S\) and any positive function \(\xi(M)\to0\). Allow all nontrivial abelian \(D\) of least prime divisor \(p\) in the range
\[
 hL_*^2\le \xi(M)M .
\]
All little-oh estimates in the varying-group theorem are uniform in this range. Equivalently the theorem holds along every sequence with \(hL_*^2=o(M)\). In particular any common bound \(d\le D_0(M)\) with \(D_0(M)\log^2 M=o(M)\) suffices, since \(h\le d\). For bounded \(p\)-rank the order can satisfy the much weaker restriction \(\log d=o(\sqrt M)\). The condition implies \(h\le M\), \(\log d=o(\sqrt M)\) and \(hL_*=o(M)\).

Put \(W=\sum_{\rm adm} w_\theta\). For the pattern law, after sampling a field uniformly, choose an isomorphism of its Galois group with \(D\) uniformly. For unmarked fields one may instead push both measures forward to \(\Aut D\)-orbits of patterns. The abstract quotient conditions and the signature do not depend on the marking.

\begin{theorem}[Varying group and target]\label{movingD}
The count in Theorem~\ref{law} holds with relative error \(o(1)\). The pattern law has total variation distance \(o(1)\) from \(w_\theta/W\) on admissible patterns. For every finite abelian group \(A\), uniformly in \(A\),
\[
 \Pr_X(\Gen(K)\twoheadrightarrow A)=
 \sum_{\substack{\theta\ {\rm adm}\\ pU_\theta\twoheadrightarrow pA}}
 \frac{w_\theta}{W}\,
 \bar\Phi\left(\frac{r_p(A)-hM-r_p(U_\theta)+s}{\sqrt{hM}}\right)+o(1).
\]
The same approximations to the two probability laws hold conditionally on either possible signature. For \(p=2\) the totally real fraction is \(2^{-s}(1+o(1))\). If \(d\log^2 M=o(\sqrt{hM})\), the term \(r_p(U_\theta)-s\) may be dropped.
\end{theorem}

\begin{lemma}[Summation with variable multiplicity]\label{bigcount}
Put \(Y_0=X^{1/a}\). For \(Y_0^{1/3}\le T\le Y_0\) and \(R\supseteq S_*\) of size at most \((dM)^2\),
\[
 A_R(T)=b_R T(\log T)^{h-1}\big(1+O(e^{-M/2})\big).
\]
For all \(R\supseteq S_*\) and \(T\ge1\) one has
\(A_R(T)\le \exp(O_{p,S}(d\log(2d)))T(1+\log T)^{h-1}\).
\end{lemma}
\begin{proof}
Keep the field \(L=\Q(\mu_p)\) fixed. In the induction in Lemma~\ref{count} one may take, for \(j\ge2\),
\[
 \left|B_j(t)-\frac{\rho_L^j}{(j-1)!}t(\log t)^{j-1}\right|
 \le C_p^j t(1+\log t)^{j-2}.
\]
Indeed the power saving at \(j=1\) has bounded integral against \(dt/t^2\). At subsequent steps the integrated error costs at most \(C_p^j(1+\log t)^{j-1}\), the endpoint at most \((C_p^j+\rho_L^j)(1+\log t)^{j-1}\). Partial summation against the power in the other error costs only a further factor depending on \(\delta\), since \(\int_1^t x^{\delta-1}dx\le t^\delta/\delta\). One fixed sufficiently large \(C_p\) thus works by induction.

Take \(\sigma=1-1/(10L_*)\). With the notation of Lemma~\ref{count} we claim
\[
 \sum_v |g_R(v)|v^{-\sigma}+G_R(1)^{-1}
 \le \exp(O_p(hL_*)).
\]
The prime factors of \(\zeta_L^{-h}\) above a rational prime supply at most \((p-1)h\) factors, each of the form \(1-x^f\) with \(f\ge1\). The coefficient \(z_\ell\) in the remaining linear factor is at most \((p-1)h\). For primes in \(R\) or up to \(N=100(d+1)^2\), multiplying the absolute local polynomials costs \(O_p(h/\ell^\sigma)\) in the logarithm of the coefficient norm. This also bounds the negative logarithm of the value at one from above, by dropping the positive linear factor. The sum of \(\ell^{-\sigma}\) over any \(O((dM)^2)\) distinct integers \(\ell\ge2\) is \(O(L_*)\) by comparison with the initial segment, where \(\ell^{1-\sigma}=O(1)\).

For larger allowed primes the linear term vanishes. At \(x=\ell^{-\sigma}\) the absolute coefficient norm of the terms of degree at least two is \(O_p(h^2 x^2)\). Indeed the single factors of higher degree cost \(O_p(hx^2)\), and products of at least two nonconstant terms cost \(O_p(h^2x^2)\) by the exponential series, since \((p-1)hx\le d/\ell^\sigma<1/4\). The same estimate controls the absolute logarithm at one by Taylor expansion. Summing over integers costs \(O_p(h^2N^{1-2\sigma})=O_p(1)\). This proves the claim and gives \(b_R^{-1}\le\exp(O_p(hL_*))\), including the factorial in the definition of \(b_R\). At \(\sigma=1,\ R=S_*\) the same argument costs \(O_{p,S}(d\log(2d))\) in the exponent, since \(|S_*|=O_S(\log(2d))\). Convolution and monotonicity in \(R\) prove the global upper bound.

For the asymptotic split the convolution at \(\sqrt T\). Above it the absolute sum with weights \(1/v\) gains \(T^{-(1-\sigma)/2}\). Below it the change in the main logarithmic power relative to \((\log T)^{h-1}\) is at most \(h\log v/\log T\), and \(\log v/v^{1-\sigma}\ll L_*\). The one-logarithm error for \(h\ge2\) contributes at most \(\exp(O_p(hL_*))/\log T\) after division by the main term, absorbing \((1+1/\log T)^h\) and the factorial. For \(h=1\) use \(T^{-\delta/2}\) instead. All these bounds are \(O(e^{-M/2})\) since \(\log T\ge e^M/(3d)\), \(\log d=o(\sqrt M)\) and \(hL_*=o(M)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{movingD}]
Write \(B_\theta=Q_\theta^{1/a}\). There is a fixed \(\gamma>0\) depending only on \(p\) such that
\[
 \sum_{\theta} B_\theta^{-1+\gamma}\le
 \exp(O_{p,S}(d+\log^2(2d))),\qquad
 W\ge\exp(-O_{p,S}(\log^2(2d))).
\]
Indeed \(a_e/a\ge1+1/(p^2-1)\) for \(e>p\). Choose \(\gamma\) so that the exponent after multiplication by \(1-\gamma\) still exceeds one. Sum the Euler majorant with at most \(d\) choices outside \(S_*\) and at most \(d^2\) at each prime of \(S_*\) by the local unit structure. For the lower bound, generate \(D/V\) with at most \(\log_2 d\) elements, lifting nonzero generators to \(D\) of orders \(>p\). Choose distinct primes \(1\bmod n\) outside \(S_*\) of size at most \((2d)^{O_S(1)}\). To see this, take by Bertrand a prime \(q>d+5+\sum_{\ell\in S}\ell\) less than twice this bound, and impose distinct nonzero classes modulo \(q\) as well. Exclude the classes of primes in \(S_*\). Linnik's theorem \cite{linnik} for the reduced classes modulo \(nq\) suffices. Assign one lift at each of these primes and zero elsewhere. Each factor in the resulting weight is at least \((2d)^{-O_{p,S}(1)}\), as required.

Discard patterns with \(\log B_\theta>dL_*^2\). By the first estimate and Lemma~\ref{bigcount}, both their relative weight and their contribution divided by
\(b_{S_*}Y_0(\log Y_0)^{h-1} W\) are bounded by
\[
 \exp\{-\gamma dL_*^2+O_{p,S}(d\log(2d))\}.
\]
This is smaller than any fixed inverse power of \(M\). For the remaining patterns \(|R_\theta|\ll_S dL_*^2=o((dM)^2)\), since every added prime costs at least \(\log 2\). Put \(Y=Y_0/B_\theta\), \(R=R_\theta\). The count before imposing surjectivity is
\[
 b_{S_*}Y_0(\log Y_0)^{h-1} w_\theta(1+O(e^{-M/2})),
\]
by the lemma and \(h\log B_\theta/\log Y_0\ll h d^2 L_*^2e^{-M}=e^{-M+o(M)}\).

We choose the truncation so that only moments of fixed order are needed. Put
\[
 \lambda=\min\{\log M,\xi(M)^{-1/4}\},\qquad Z=Y^{M^{-\lambda}}.
\]
Then \(\lambda\to\infty\), \(\lambda\log M\le \log^2 M\), and
\[
 \sqrt{h/M}\,(L_*+\lambda\log M)
 \le \sqrt{\xi(M)}+\xi(M)^{1/4}=o(1).
\]
For at most \(j\) distinct allowed primes through \(Z\), with \(j\) fixed, their product \(b\) satisfies \(\log b/\log Y\le jM^{-\lambda}\), so \(Y/b\ge Y_0^{1/3}\) for large \(M\). The inclusion formula in Lemma~\ref{normal} holds with relative error \(O_j(M^{-\lambda/2})\) by Lemma~\ref{bigcount}, since the change in the logarithmic power is \(O_j(hM^{-\lambda})\). For the independent model the mean and variance are both
\[
 hM+O_{p,S}\big(h(L_*+\lambda\log M)\big).
\]
Indeed \(\log\log Z=M-\log a-\lambda\log M+o(1)\). Apply \cite{mertens} to \(z_\ell/\ell\), charging the excluded primes \(O_p(hL_*)\) by the bound on \(|R|\). For \(\ell\le p^s\) charge the same bound to replacing the linearized probabilities by \(q_\ell\) or \(q_\ell(1-q_\ell)\). Above this cutoff the quadratic errors sum to \(O_p(h)\). Thus the error in the mean is \(o(\sqrt{hM})\).

The centered moment comparison of Lemma~\ref{normal} costs \(O_j((1+hM)^j M^{-\lambda/2})=o(1)\) for each fixed \(j\), even before normalization. Hence the truncated count has the asserted normal limit. Its probability of being below \(hM/2\) is \(O_j((hM)^{-j})\) by taking moment \(2j\). From \(Z\) through \(\sqrt Y\), apply Lemma~\ref{bigcount} to \(Y/\ell\) and \(R\cup\{\ell\}\), bounding each probability by \(2z_\ell/\ell\). The expected omitted count is \(O_p(h(1+\lambda\log M))=o(\sqrt{hM})\) by \cite{mertens}, including at most one larger prime. Markov's inequality completes the normal approximation. Uniformity in the distribution function follows by a finite grid for the continuous limit, since the proof applies along every sequence of allowed data.

The chance of failure to span given \(k\) is at most \(p^s p^{-k}\) by the hyperplane bound. Together with the lower-tail estimate, this shows that failure to span or \(k\le s\) has probability \(o(p^{-s})\), since \(p^s=1+(p-1)h\). For \(p=2,\ s\ge2\), the same truncated moment argument on primes \(3\bmod4\) has leading mean \(hM/2\), with probability \(o(2^{-s})\) of fewer than \(hM/4\) such primes. Otherwise the character bound in Corollary~\ref{signature} gives relative error at most \((2^s-1)^{1-hM/4}\) for each vector, conditionally on the support. In particular for any support event \(E\), the joint probability of \(E\) and total reality is \(2^{-s}\Pr(E)+o(2^{-s})\) before imposing surjectivity. This preserves the normal approximation and the negligible omitted count in probability under conditioning on either signature. Removing nonsurjective maps changes these conditional probabilities by \(o(1)\).

For \(s=1,\ p=2\), the signed moment error in Lemma~\ref{normal} is bounded by
\[
 O_j\left(2^{|R|+j} e^{O(hL_*)}(1+M)^j(1+Z)^j/\sqrt Y\right)=o(1).
\]
Indeed \(|R|\ll_S dL_*^2=\exp(o(M))\), whereas \(\log Y=\exp(M+o(M))\) and \(\log Z=o(\log Y)\). The probability of no prime \(3\bmod4\) tends to zero by the preceding progression argument, also conditionally since both signs have limiting probability one half. For odd \(p\) every field is real.

Now sum over admissible patterns and divide by \(|\Aut D|\) as in Theorem~\ref{law}. The discarded probabilities are negligible even relative to the smaller signature. The uniform relative estimate before summation gives the asserted total variation estimate. Apply Lemma~\ref{kernel} and the two quotient tests of Theorem~\ref{moving}. The bounded signature correction changes the Gaussian tail by \(O((hM)^{-1/2})\). Finally \(r_p(U_\theta)\le2|R_\theta|\) since each local inertia group has at most two generators and the \(p\)-rank cannot increase in a subgroup. Under the last hypothesis \(d\le M\) eventually, so \(L_*=O(\log M)\) and \(|R_\theta|=o(\sqrt{hM})\) on retained patterns. This gives the last assertion.
\end{proof}

\subsection{Two independent fluctuations}
For a transparent case of the shift, take \(D=C_{p^2}^r\oplus C_p^{s-r}\) with \(1\le r\le s\), \(s\to\infty\), and \(p^s\log^2 M=o(M)\). This is the range above along sequences, since \(p^s\le d=p^{s+r}\le p^{2s}\) and \(h\asymp_p p^s\). Keep any fixed \(S\), including the possibility of ramification at \(p\). For primes \(\ell\notin S_*=S\cup\{2,p\}\) with \(\ell\equiv1\bmod p^2\), put
\[
 q_\ell^*=\frac{p^s(p^r-1)}{(\ell+p^s-1)\ell^{1/p}},
 \quad \pi_\ell=\frac{q_\ell^*}{1+q_\ell^*},
 \quad \mu=\sum_\ell\pi_\ell,\qquad \sigma^2=\sum_\ell\pi_\ell(1-\pi_\ell).
\]
Both sums use only the indicated primes. They concern the pattern before conditioning on generation.

\begin{theorem}[Two ranks]\label{tworanks}
With \(G=\Gen(K)\), the vector
\[
 \left(\frac{r_p(G)-hM-\mu+s}{\sqrt{hM}},
       \frac{r_p(pG)+r-\mu}{\sigma}\right)
\]
converges to two independent standard normals. Uniformly over targets with exponent dividing \(p^2\), the quotient probability is
\[
 \bar\Phi\left(\frac{r_p(A)-hM-\mu+s}{\sqrt{hM}}\right)
 \bar\Phi\left(\frac{r_p(pA)+r-\mu}{\sigma}\right)+o(1).
\]
The probability is zero for all other targets. Both assertions persist after conditioning on either possible signature.
\end{theorem}
\begin{proof}
Under the weights \(w_\theta\) normalized over all patterns before conditioning on admissibility, let \(J\) count primes outside \(S_*\) of inertia order \(p^2\). The Euler product makes \(J\) a sum of independent Bernoulli variables with probabilities \(\pi_\ell\), independent of the local maps at \(S_*\). Indeed the exponent ratio is \(1+1/p\), the number of nonminimal nonzero choices is \(p^s(p^r-1)\), and the denominator of the local weight removes the order-\(p\) choices. The sums converge by comparison with \(d\sum\ell^{-1-1/p}\). Conditional on these primes, their projections to \(D/V\) are independent uniform nonzero vectors of dimension \(r\), because each coset has size \(p^s\). Thus the probability that these projections alone fail to span, which majorizes the probability of failure of admissibility, is at most
\[
 (p^r-1)\mathbb E(p^{-J})\le p^r\exp(-(1-1/p)\mu).
\]

To bound the variance below, set \(H=p^s\), \(C=H(p^r-1)\), \(T=\max(H,C^{p/(p+1)})\). On \([T,2T]\) the odds are comparable to \(CT^{-1-1/p}\le1\). The prime number theorem in the fixed progression gives
\[
 \sigma^2\gg_{p,S} CT^{-1/p}/\log T
 \gg_{p,S} H^{1-1/p}/s .
\]
Indeed when \(T>H\) the numerator equals \(T\), and \(\log T=O_p(s)\). The fixed-progression lower bound also follows by partial summation from the prime ideal theorem for \(\Q(\mu_{p^2})\), retaining the degree-one primes. Hence \(\sigma^2\to\infty\), the failure bound tends to zero, and \(\sigma^2\le\mu=O_p(d)=o(hM)\). For the central limit theorem truncate the convergent sums with omitted mean below \(1/s\). The centered summands have absolute value at most one, so the Lindeberg condition holds. The omitted variables vanish in probability, and conditioning on admissibility changes every probability by \(o(1)\).

Write \(T_\theta=C_{p^2}^J\oplus W_0\), where \(W_0\) is the sum of inertia factors at \(S_*\). Only primes in \(\{2,p\}\setminus S\) contribute to \(W_0\), so \(r_p(W_0)\le4\) by the local unit structure. On the event that the projections from outside \(S_*\) span, \(U_0=U_\theta\cap C_{p^2}^J\) is the preimage under reduction modulo \(p\) of a codimension \(r\) subspace in \(\F_p^J\). A basis change lifts invertibly over \(\Z/p^2\Z\). Thus
\[
 U_0\simeq C_{p^2}^{J-r}\oplus C_p^r,\qquad
 r_p(U_0)=J,\quad r_p(pU_0)=J-r.
\]
The quotient \(U_\theta/U_0\) injects into \(W_0\), and \(pU_\theta/pU_0\) is a quotient of \(U_\theta/U_0\). Since the rank of a finite abelian \(p\)-group is monotone on subgroups and subadditive in exact sequences, we have
\[
 0\le r_p(U_\theta)-J\le4,\qquad
 0\le r_p(pU_\theta)-(J-r)\le4 .
\]
The spanning event has probability \(1-o(1)\) in the admissible law and hence, by Theorem~\ref{movingD}, in the empirical law also on each signature.

The proof of Theorem~\ref{movingD} gives a uniform Gaussian approximation for the first coordinate conditional on each retained spanning pattern, with \(J\) in place of \(\mu\), since a bounded rank change is negligible at scale \(\sqrt{hM}\). In the pattern law \((J-\mu)/\sqrt{hM}\to0\) in probability by the variance estimate and total variation. On the good completions of Lemma~\ref{kernel} the second coordinate differs from \((J-\mu)/\sigma\) by at most \(4/\sigma=o(1)\). Its replacement is valid uniformly over thresholds by convergence to a continuous law. The normal distribution function has bounded derivative. Summation of the first conditional approximation against any threshold indicator for \(J\) now proves the joint assertion uniformly in both thresholds. The quotient criterion proves the formula.
\end{proof}

\subsection{Enclosures at finite group sizes}\label{tableinertia}
For \(p=2,\ r=1,\ S=\{2\}\), the independent sums above have the following enclosures. In particular for \(s=1\) the law used here still includes \(J=0\), whereas a cyclic quartic field requires \(J\ge1\).
\begin{center}
\begin{tabular}{rcc}
\toprule
\(s\)& \(\mu\)& \(\sigma^2\)\\
\midrule
1 & [0.269808, 0.269841]& [0.250477, 0.250510]\\
4 & [1.004104, 1.004361]& [0.892542, 0.892799]\\
8 & [3.763541, 3.767635]& [3.459626, 3.463720]\\
12& [12.088560, 12.154045]& [11.596794, 11.662279]\\
16& [37.710523, 38.758271]& [37.065590, 38.113337]\\
\bottomrule
\end{tabular}
\end{center}
Here is the error calculation. Put \(N=12000^2,\ B=10^{20},\ H=2^s\).
For each prime \(\ell\equiv1\bmod4\) through \(N\) put \(v=\lfloor B\sqrt\ell\rfloor\) by integer square root, then compute
\[
 u=B^{-1}\left\lfloor\frac{HB^2}{(\ell+H-1)v+HB}\right\rfloor .
\]
The denominator before flooring uses a lower approximation to the square root. As a function of that root the probability has derivative of magnitude at most one on \([1,\infty)\). The two errors have opposite signs and \(|u-\pi_\ell|\le1/B\). The same bound holds for the variance summand by the derivative of \(u(1-u)\). Above \(N\) majorize each summand by \(H\ell^{-3/2}\). There are \(5760\) classes modulo \(60060\) prime to the modulus and one modulo four. The first term and integral bound on each progression give an error at most
\[
 5760H\left(N^{-3/2}+2/(60060\sqrt N)\right)
\]
for either sum. The table uses outward rounding and the sum of the individual rounding bounds.

\section{A joint normal approximation in all primary layers}\label{allrankproof}
The individual summands in the covariance matrix of Theorem~\ref{allranks} encode two effects. Inertia of order divisible by \(q^{j+1}\) also contributes at \(q^j\). At a fixed prime the different exact orders, on the other hand, are mutually exclusive. We first show that enough primes contribute in linearly independent directions.

Write \(s_{q,i}=R_{q,i}(D)\), \(s_q=s_{q,1}\), \(l=|\mathcal I|\) and \(H=p^s\). Each coordinate other than the first corresponds to a distinct order \(p^j\) or \(pq^j\) in \(\mathcal E_n\). Hence \(l=1+|\mathcal E_n|\le 1+b_n=O_A(s^A)\), and \(H\ll_p M\) by the discriminant hypothesis. For \(e\in\mathcal E_n\) put
\[
 T_e=|D[e]|,\qquad L_e=\frac{T_e^{\,2-\beta_e}}{e\log T_e\log s}.
\]
Every \(T_e\ge H\), and for \(e=p q^j,\ q>p\), we also have \(T_e\ge H q^{s_q}\). All statements in this section use the growth assumptions of Theorem~\ref{allranks}.

\begin{lemma}[Independent directions and generation]\label{directions6}
In positive semidefinite order one has
\[
 \Sigma\succeq hM e_0 e_0^{\mathsf T}
       +c\sum_{e\in\mathcal E_n} L_e\,v(e)v(e)^{\mathsf T}
\]
for some \(c>0\) independent of the varying group for sufficiently large \(X\). For every fixed \(B>0\), \(L_e/(\log T_e)^B\to\infty\) uniformly in \(e\). Under the independent pattern weights before conditioning, the probability of admissibility is \(1-o(1)\).
\end{lemma}
\begin{proof}
For \(q^j\Vert e\), the proportion of elements of \(D[q^j]\) having exact order \(q^j\) is \(1-q^{-s_{q,j}}\). Multiplying these proportions gives \(N_e/T_e\ge1/4\), since our selected \(e\) have at most two prime divisors.

Fix a selected order \(e\) and put \(T=T_e\). We claim that
\[
 \#\{\ell\text{ prime}: T<\ell\le 2T,\ \gcd(\ell-1,n)=e\}
 \gg \frac{T}{e\log T\log s}.
\]
The modulus \(n\) itself may be too large for Siegel--Walfisz. Start with primes in this interval satisfying \(\ell\equiv1\bmod e\), giving unit weight to each integer \((\ell-1)/e\) so obtained. Remove multiples of every prime \(r\mid n/e\). The survivors satisfy exactly the required gcd condition, including when \(r\mid e\) as well. All prime divisors of \(d\) divide \(n\) and are less than \(z=2(p+s^A)\). Thus for large \(s\) the interval already avoids \(S_*\).

Define a multiplicative function on squarefree integers by
\[
 g(r)=
 \begin{cases}
  1/r & r\mid n/e,\ r\mid e,\\
  1/(r-1) & r\mid n/e,\ r\nmid e,\\
  0 & r\nmid n/e
 \end{cases}
 \qquad(r\text{ prime}).
\]
The second case only occurs for odd \(r\), since \(2\mid n\) implies \(p=2\mid e\). Put \(P_e(y)=\prod_{r<y}(1-g(r))\) over primes. For \(2\le y\le z\),
\[
 \frac{P_e(y)}{P_e(z)}
 \ll \prod_{y\le r<z}(1-1/r)^{-1}
 \ll \frac{\log z}{\log y}.
\]
Indeed the extra factors in the second case are \(1+1/(r(r-2))\), with convergent product. The last bound is Mertens' theorem. In particular \(P_e(z)\gg 1/\log z\).

Use sieve level \(z^u\) with \(u\) a sufficiently large fixed constant. For squarefree \(f\le z^u\) supported on the primes of \(n/e\), the simultaneous divisibility conditions amount to \(\ell\equiv1\bmod ef\), and \(g(f)=\varphi(e)/\varphi(ef)\). Write
\[
 J_e=\frac{1}{\varphi(e)}\int_T^{2T}\frac{dt}{\log t}.
\]
As \(ef\le ez^u\ll_{p,A,u}(\log T)^{A(1+u)}\), Siegel--Walfisz \cite[Corollary 11.21]{mv6} gives intersection weight \(J_e g(f)+\rho_f\), where
\[
 |\rho_f|\ll_{p,A,u,B} T(\log T)^{-B}
\]
for any fixed \(B>0\), including \(f=1\). Here the modulus is at most \((\log T)^{A(1+u)+1}\) eventually, so the exponential saving in Siegel--Walfisz absorbs any chosen log power. The resulting threshold need not be effective. For other primes use empty forbidden sets, giving \(\rho_f=0\) off this support. The dimension-one fundamental lemma \cite[Corollary 19]{sieve6} now gives survivor weight
\[
 (1+O(\exp(-u)))J_e P_e(z)
 +O\left(\sum_{\substack{f\le z^u\\ f\ \mathrm{squarefree}}}|\rho_f|\right).
\]
The product bound above has an absolute constant, so we may fix \(u\) to make the first coefficient at least \(1/2\), uniformly in \(e,D\). Since \(J_e P_e(z)\gg T/(e\log T\log s)\), choosing \(B>A(1+u)+3\) makes the total remainder
\[
 \sum_{\substack{f\le z^u\\ f\ \mathrm{squarefree}}}|\rho_f|\ll T(\log T)^{Au-B}=o\left(\frac{T}{e\log T\log s}\right)
\]
uniformly, using \(\log T\ge s\log p\). This proves the claim. Distinct selected orders give disjoint sets of primes.

At each of these primes all allowable inertia elements lie in \(D[e]\). The sum of the nontrivial weights, including \(z_\ell/\ell\), is at most \(T_e/\ell\le1\). Thus zero has probability at least \(1/2\), and \(v(e)\) has probability \(\gg T_e^{1-\beta_e}\). For a scalar random variable with possible values \(x_i\) and probabilities \(t_i\), its variance is \(\sum_{i<j}t_it_j(x_i-x_j)^2\). Apply this to every linear projection and keep just the zero and \(v(e)\) pair. Summation proves the matrix bound.

For \(p\ge3\), \(2-\beta_e\ge1/2\). For \(p=2\), \(2-\beta_e=2/e\). Hence
\[
 \inf_{e\in\mathcal E_n}\frac{(2-\beta_e)\log T_e}{\log\log T_e}
 \longrightarrow\infty
\]
when the set is nonempty, by monotonicity of \(x/\log x\) for large \(x\), \(\log T_e\ge s\log p\), and the bound on \(b_n\). Since \(\log e\le A\log s=O_{p,A}(\log\log T_e)\), this proves the asserted uniform growth.

To prove generation, decompose the \(q\)-part of \(D\) into blocks of exact order \(q^j\), of multiplicity \(a_{q,j}=s_{q,j}-s_{q,j+1}\). For \(q=p\) keep only \(j\ge2\), as the target is \(D/V\). For \(q>p\) keep every \(j\ge1\). Use the chosen primes for \(e=p^j\) or \(e=pq^j\), respectively. Conditional on exact order \(e\), the \(q\)-component is uniform of order \(q^j\). In all blocks longer than \(j\) it reduces to zero modulo \(q\). The residues in the block of length \(j\), together with the digits obtained after removing the forced powers of \(q\) in the longer blocks, are uniform on the nonzero vectors of dimension \(s_{q,j}\). Indeed the order is exact precisely when at least one of those digits is nonzero, and all lifts have equal multiplicity. For \(q=p\), passing to \(D/V\) shortens the retained blocks by one and preserves these ordinary residues in their original lengths \(j\ge2\).

For any hyperplane on a nonempty block of length \(j\), the chance that this projection lies in it is at most \(1/q\). Independence across the selected primes gives failure probability at most
\[
 q^{a_{q,j}}\exp(-c' L_e)
\]
by a union bound on linear forms, since each prime selects exact order \(e\) with the lower probability proved above. The exponent \(a_{q,j}\log q\) is at most \(\log T_e\). Since \(L_e/\log T_e\to\infty\) uniformly and \(\log T_e\ge s\log p\), these errors sum to \(o(1)\) over the \(O_A(s^A)\) blocks. Generators for successive lengths form a block triangular spanning system modulo \(q\), proceeding from shorter to longer blocks. A subgroup surjecting onto every primary quotient modulo its prime equals the full finite abelian group, since a nonzero quotient would admit a quotient of prime order. This proves admissibility with probability tending to one, without imposing conditions on the inertia at \(S_*\).
\end{proof}

\begin{lemma}[Uniform normal comparison]\label{comparison6}
Let \(Z_0\) be a standard real normal independent of all \(Y_\ell\), and put
\[
 W=(hM+\sqrt{hM} Z_0)e_0+\sum_\ell Y_\ell .
\]
Then the laws of \(W\) and \(Z\) in Theorem~\ref{allranks} differ by \(o(1)\) on all axis-parallel boxes, uniformly in their endpoints.
\end{lemma}
\begin{proof}
The columns \(e_0\) and \(v(e)\), \(e\in\mathcal E_n\), form a basis. In the \(p\)-chain consecutive differences give successive coordinate vectors starting at \(e_0\), while in each \(q\)-chain for \(q>p\) start with \(v(pq)-e_0\), then take consecutive differences. Thus the matrix of columns has inverse of Frobenius norm at most \(\sqrt{2l}\). Lemma~\ref{directions6} implies
\[
 \lambda_{\min}(\Sigma)\ge
 \frac{\min(\{hM\}\cup\{cL_e:e\in\mathcal E_n\})}{2l},
\]
which exceeds every fixed power of \(s\) eventually. Here \(hM\ge c_p p^s\), and the other entries satisfy the preceding lemma.

For completeness truncate the prime sum, using its own covariance matrix \(\Sigma'\) including the normal part. Once the finite truncation includes the selected prime intervals, the same lower bound holds. Center and multiply by \((\Sigma')^{-1/2}\). Each transformed prime contribution has norm at most \(2\sqrt l/\sqrt{\lambda_{\min}(\Sigma')}\). The sum of their expected squared norms is at most \(l\), by taking the trace of the normalized covariance. Split the independent transformed normal term into \(J\) independent normals of equal covariance. Its total third absolute moment summed over these terms is \(O(J^{-1/2})\), since the rank-one normalized covariance is bounded by the identity. The convex-set inequality of Rai\v c \cite[Theorem 1.1]{raic6} now gives an error at most
\[
 (42l^{1/4}+16)
 \left(\frac{2l^{3/2}}{\sqrt{\lambda_{\min}(\Sigma')}}+O(J^{-1/2})\right).
\]
The variables are independent, centered, have finite third moments and the sum has identity covariance. Invertible affine changes preserve convexity. Send \(J\) to infinity and then remove the cutoff for each fixed \(X,D\). The probability of any omitted nonzero summand tends to zero by summability, and the comparison normals converge with nonsingular covariance, hence on each box including its endpoints. The resulting box error is \(O(l^{7/4}/\sqrt{\lambda_{\min}(\Sigma)})=o(1)\), since \(l=O_A(s^A)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{allranks}]
First work with a uniformly marked field. By Theorem~\ref{movingD} the empirical law of its pattern differs in total variation by \(o(1)\) from the weighted law on admissible patterns. This comparison already holds separately on each possible signature. Use \(Y_\ell\) temporarily for the local rank vector read from the marked pattern at \(\ell\notin S_*\), without assuming independence.

The number \(k\) of order-\(p\) primes outside the pattern has a uniform conditional normal approximation with center \(hM\) and variance \(hM\) on the retained admissible patterns, by the proof of Theorem~\ref{movingD}. This applies separately on each possible signature. For a box event involving \(ke_0+\sum Y_\ell\), only the first interval is tested conditionally on the pattern once the other coordinates pass. Its endpoints may depend on that pattern. Uniform convergence of distribution functions to the continuous normal, including their left limits, therefore allows replacement by an independent scalar normal with error \(o(1)\) after averaging. Discarded patterns and failures of Lemma~\ref{kernel} have total probability \(o(1)\).

After this scalar comparison, replace the empirical pattern by the weighted admissible law using total variation. Lemma~\ref{directions6} then allows us to drop admissibility from the model at cost \(o(1)\) in total variation. In particular this error is never divided by the probability of total reality. The unrestricted weights factor into independent choices, including separate choices at \(S_*\). At every other prime they induce exactly the stated distribution of \(Y_\ell\), by the factor \(1/(1+z_\ell/\ell)\) in \(w_\theta\). Lemma~\ref{comparison6} applies to the resulting law.

It remains to account for the kernel. Write \(s_q=R_{q,1}(D)\) and \(w=2\omega(2n)\), where \(\omega\) counts distinct prime divisors. The difference between \(R(T_\theta)\) and the sum of the \(Y_\ell\) is bounded coordinatewise by \(w\), since each possibly nonzero local factor at \(S_*\) has at most two generators. Also
\[
 0\le R_{q,j}(T_\theta)-R_{q,j}(U_\theta)\le s_q.
\]
Indeed \(q^{j-1}U_\theta\subseteq q^{j-1}T_\theta\), with quotient an image of \(T_\theta/U_\theta\subseteq D/V\). Take primary ranks, using monotonicity for subgroups of finite abelian groups and subadditivity in exact sequences. By Lemma~\ref{kernel}, on the good event the total coordinate error is at most
\[
 d_{q,j}=w+s_q+(s+1)\mathbf1_{(q,j)=(p,1)}.
\]
For a Gaussian box the cost of expanding or contracting both endpoints by these errors is bounded by a constant times
\(\sum_{(q,j)} d_{q,j}/\sqrt{\Sigma_{q,j;q,j}}\), by the one-dimensional density bound. This tends to zero. The first denominator is at least \(\sqrt{hM}\), and for every other coordinate the corresponding \(L_e\) gives squared denominator at least \(c L_e\), with \(s_q\le\log_2 T_e\). Since \(w\le 2(l+1)\), \(l=O_A(s^A)\) and \(\log T_e\ge s\log p\), each such term is uniformly \(o(s^{-A})\) by Lemma~\ref{directions6}, even if \(s_q\) grows faster than any power of \(s\). The box sandwich proves the rank comparison, including boxes too narrow to survive contraction. A finite abelian quotient exists precisely when each primary column length of the source is at least that of the target, by the elementary divisor classification. Finally every inertia summand has exponent dividing \(n\), so the same holds for the genus group. Forgetting the marking proves all assertions.
\end{proof}

\subsection{When the limiting coordinates are dependent}
The covariance in Theorem~\ref{allranks} cannot generally be replaced by independent scalar variances.

\begin{proposition}[A simultaneous scale for all higher ranks]\label{criticalprofile}
Fix \(k\ge2\). Let \(D\) have exponent \(p^k\) with
\[
 s_i=R_{p,i}(D)=s/p^{i-1},\quad p^{k-1}\mid s,\quad
 s\to\infty,\quad p^s\log^2 M=o(M).
\]
Put \(H=p^s\), \(B_H=H/\log H\) and \(\alpha_b=1/\varphi(p^b)-\mathbf1_{b<k}/\varphi(p^{b+1})\). For \(2\le j,b\le k\) put
\[
 F_j(b,x)=\frac{\sum_{i=j}^{b}x^{-\beta_{p^i}}}{1+\sum_{i=1}^{b}x^{-\beta_{p^i}}},\quad x>0
\]
with empty numerator zero. Define a matrix on \(2,\ldots,k\) by
\[
 C_{ij}=\sum_{b=2}^k\alpha_b\int_0^\infty
 \big(F_{\max(i,j)}(b,x)-F_i(b,x)F_j(b,x)\big)\,dx .
\]
Then \(C\) is positive definite with strictly positive entries. With the exact centers \(m_j\) of Theorem~\ref{allranks}, and \(G=\Gen(K)\),
\[
 \left(\frac{R_{p,1}(G)-hM}{\sqrt{hM}},
   \left(\frac{R_{p,j}(G)-m_j}{\sqrt{B_H}}\right)_{j=2}^k\right)
 \ \Longrightarrow\ N(0,1)\otimes N(0,C).
\]
This also holds conditionally on the signature. For \(k\ge3\) the pairwise correlations of the higher coordinates in the limiting law lie strictly between zero and one.
\end{proposition}
\begin{proof}
Here \(d=p^{\sum_i s_i}\) and \(\log(2dM)=O_{p,k}(\log M)\), so Theorem~\ref{allranks} applies. For each exact order,
\[
 N_{p^i}=(1-p^{-s_i})p^{\sum_{j=1}^i s_j}
       =(1-p^{-s_i})H^{\beta_{p^i}}.
\]
Divide primes into the classes \(b=\min(k,v_p(\ell-1))\). Only \(b\ge2\) contributes to the higher ranks. For \(\ell/H=x\) in any compact interval in \((0,\infty)\), the probability that the selected order reaches \(p^j\), \(j\ge2\), tends uniformly to \(F_j(b,x)\). This uses the weight \(1+z_\ell/\ell\) of zero. The product of two threshold indicators equals the indicator for the larger threshold. Thus the covariance summand tends to the displayed integrand. The prime number theorem in fixed progressions on subintervals, followed by approximation by step functions, gives the integrals on each compact interval after division by \(B_H\).

For \(0<\delta<1\), the contribution below \(\delta H\) after normalization has limit superior \(O(\delta)\), by the prime number theorem. Beyond \(TH\), \(T>1\), the probabilities and absolute covariance entries are \(O_k((H/\ell)^{1+1/p})\). Summing on dyadic intervals using \(\pi(x)\ll x/\log x\) costs \(O_k(B_H T^{-1/p})\). This proves convergence of the covariance and gives the same integral rule for \(m_j/B_H\) with integrand \(F_j\). This equivalence alone would not justify replacing the exact centers in a central limit theorem.

For \(b=k\) and fixed \(x>0\), the vector of higher thresholds has positive mass at zero and at every nonempty prefix of ones. These vectors span, so the covariance is positive definite. Every off-diagonal integrand for this class equals \(F_{\max(i,j)}(1-F_{\min(i,j)})>0\), and the integrands for other classes are nonnegative. Finally the first coordinate of the heavy contribution equals the second coordinate. Its mean is \(O(B_H)=o(\sqrt{hM})\) and its variance is \(O(B_H)=o(hM)\). The normalized Gaussian comparison therefore has the required product limit.
\end{proof}

\subsection{A check at exponent eight}\label{layertable}
Take \(p=2,\ k=3,\ S=\{2\}\) in Proposition~\ref{criticalprofile}. For the independent pattern sum restricted to primes through \(2^{26}\), before conditioning, write \(U,V'\) for its second and third coordinates. Each entry is the lower endpoint of an interval of width \(10^{-6}\). These are finite sums, with no estimate of the infinite tail implicit in the decimals.
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
\(s\)&\(\mathbb EU\)&\(\mathbb EV'\)&\(\operatorname{Var}U\)&\(\operatorname{Var}V'\)&\(\operatorname{Cov}(U,V')\)\\
\midrule
8 &40.991815&8.559749&28.308513&6.915177&5.228100\\
12&499.914023&119.820876&344.993032&93.303974&70.157113\\
16&6195.369687&1564.262673&4306.230495&1213.069549&922.036668\\
\bottomrule
\end{tabular}
\end{center}
Put \(B=10^{16}\) and \(z=\lfloor B\ell^{1/4}\rfloor\). For primes \(\ell\equiv1\bmod4\) the three unnormalized weights after multiplying by a common factor are approximated by
\[
 (\ell+H-1)z^3,\qquad N_4 zB^2,\qquad
 \mathbf1_{\ell\equiv1\bmod8}N_8 B^3 .
\]
The exact ratios use \(z/B=\ell^{1/4}\) before rounding. Any normalized subset sum of these monomials in \(x=z/B\) has derivative of magnitude at most \(3/x\), since the logarithmic derivatives of numerator and denominator lie in \([0,3/x]\) for a nonzero numerator. Round the two probabilities down to multiples of \(1/B\). The error in a probability is at most \(4/B\), and in each covariance term at most \(8/B\). The scripts check positive definiteness on the resulting intervals.

\section{Long primary chains and a box comparison by depth}\label{dyadicseven}

We use the notation of Section~\ref{allrankproof}, initially with the hypotheses of Theorem~\ref{thin7}. Sections~\ref{denseproof8} and~\ref{transitionproof8} use their own hypotheses. Three issues arise together. The kernel may remove several large blocks, a narrow interval of primes need not supply enough variance, and a comparison costing a power of the number of coordinates is too expensive. We treat them in this order.

\subsection{Splitting off selected inertia factors}
For \((q,j)\ne(p,1)\) put \(e(q,j)=p^j\) for \(q=p\) and \(e(q,j)=pq^j\) otherwise. In \(D\) choose a cyclic decomposition and let \(a_{q,j}=s_{q,j}-s_{q,j+1}\) be the number of factors of exact order \(q^j\). Write \(A\) for the sum of all these blocks except \((p,1)\).

\begin{lemma}[An exact correction to the rank vector]\label{split7}
Suppose for every nonempty block of \(A\) that, at primes outside \(S_*\) with image of exact order \(e(q,j)\), the \(q\)-parts of the inertia generators span that block modulo \(q\) after projection. Then the pattern is admissible. For good completions as in Lemma~\ref{kernel}, with \(k_0\) further ramified primes of order \(p\),
\[
 R(\Gen(K))=(k_0-\varepsilon_K)e_0+R(T_\theta)-R(D).
\]
\end{lemma}
\begin{proof}
For each block choose \(a_{q,j}\) generating columns independent in the specified projection. Take their corresponding cyclic primary summands of \(T_\theta\), separating the primary parts even when an inertia group is mixed. The sum \(A'\) of the chosen summands has order \(|A|\). Composing \(f_\theta\) with projection to \(A\) gives an isomorphism \(A'\to A\). Indeed the induced matrices modulo \(q\) for each primary part are block triangular, since an element killed by \(q^j\) is zero modulo \(q\) in every longer block. Their diagonal blocks are invertible. Surjectivity follows on each primary part by reduction modulo \(q\), and the orders coincide.

Consequently \(T_\theta=A'\oplus W'\), where \(W'\) is the kernel of the composite to \(A\). Its image in \(D\) is in the omitted elementary block. The map \(A'\to D/V\) is onto with kernel corresponding to \(A[p]\), so \(U_\theta\simeq W'\oplus A[p]\). All columns of length at least two at \(p\), and all columns at primes \(q>p\), lose exactly their ranks in \(D\). The first \(p\)-rank of \(U_\theta\) is that of \(T_\theta\). Lemma~\ref{kernel} supplies the remaining correction.
\end{proof}

\subsection{Finding enough primes at a long level}

We work under unrestricted independent pattern weights. For \(e=e(q,j)\) and \(\ell\notin S_*\) define \(\pi_{\ell,e}\) as the probability of exact order \(e\), and \(\pi_{\ell,0}\) as the probability of the zero vector in the pattern, including the local weight reserved for minimal inertia. Define
\[
 B_e=\sum_{\substack{\ell\notin S_*\\(\ell-1,n)=e}}\pi_{\ell,e}\pi_{\ell,0},
 \qquad
 L=\log(2+w_0),\qquad
 B=\begin{cases}
 s &p>2,\\[2pt]
 L^{-1}\log(s/\log(2n)) &p=2 .
 \end{cases}
\]
In both cases \(B/L^7\to\infty\). For odd \(p\) this follows from \(w_0\le\log_2 n\).

\begin{lemma}[Variance and spanning at each level]\label{mass7}
Uniformly over the selected orders one has \(B_e\gg B\). With probability \(1-o(1)\) all the spanning conditions of Lemma~\ref{split7} hold simultaneously.
\end{lemma}
\begin{proof}
Write \(T=T_e=|D[e]|\) and recall \(N_e\ge T/4\). At primes with \((\ell-1,n)=e\) all available elements belong to \(D[e]\). First consider odd \(p\). A reduced class \(a_0\bmod n\) with \((a_0-1,n)=e\) exists. At a prime \(r\mid n\), use \(1\) modulo the full prime power if it divides \(e\), and \(1+r^{v_r(e)}\) otherwise. This works also for \(v_r(e)=0\), since \(r\) is odd.

We record the progression estimate used in both cases. Suppose
\(\log n=o(\log x)\). For each reduced class \(a_0\bmod n\)
put \(\lambda_{a_0}=1\) unless there is an exceptional real
zero \(\beta\) for a real character \(\chi\) modulo \(n\)
in the sense of \cite[Theorem~1.1]{tz8}. In that case put
\[
 \lambda_{a_0}=\frac1x\int_x^{2x}(1-\chi(a_0)t^{\beta-1})\,dt .
\]
Uniformly in the classes,
\[
 \frac{\varphi(n)}{x}\sum_{\substack{x<\ell\le 2x\\
            \ell\ {\rm prime},\ \ell\equiv a_0\bmod n}}\log\ell
                =\lambda_{a_0}(1+o(1)).
\]
Indeed \(\lambda_{a_0}\gg n^{-1/2}\) by
\cite[(1.2) and (1.7)]{tz8}, using also
\(1-e^{-y}\gg\min(1,y)\) for \(y\ge0\). Apply the cited
theorem with upper endpoint \(2x\) and interval length \(x\).
Its main term is at least a constant times \(xn^{-3/2}\),
which exceeds \((2x)^{32/37+1/20}\) eventually. This meets
the size condition even in the exceptional case. The relative
error tends uniformly to zero since the denominator of the
exponent in that theorem is
\(O(\log n+(\log x)^{2/5}(\log\log x)^{1/5}+1)=o(\log x)\).

For odd \(p\) apply this at \(x=T\), where \(T\ge p^s\).
We obtain at least \(\gg T/(n^2\log T)\) primes between \(T\) and \(2T\) in the chosen class. These primes are outside \(S_*\). On this interval \(\pi_{\ell,0}\gg1\) and \(\pi_{\ell,e}\gg T^{1-\beta_e}\) as in Lemma~\ref{directions6}. Thus
\[
 B_e\gg T^{2-\beta_e}/(n^2\log T)\gg T^{1/3}
\]
for large \(s\), using \(2-\beta_e\ge1/2\).

Now let \(p=2\), \(H=2^s\), and \(u=\sqrt{s\log(2n)}=o(s)\). For \(x\ge\exp u\) we claim
\[
 \#\{\ell\text{ prime}:x<\ell\le 2x,\ (\ell-1,n)=e\}
 \gg \frac{x}{eL\log x}.
\]
Here \(\log n=o(u)\), so we may average the preceding estimate over the reduced classes with \((a_0-1,n)=e\). Their proportion, by the Chinese remainder theorem, is
\[
 \frac1{\varphi(e)}\prod_{r\mid n/e}(1-g(r))\gg\frac1{eL},
\]
where \(r\) runs over primes and \(g\) is as in Lemma~\ref{directions6}. For the lower bound retain all primes through \((2+w_0)^2\) in the Mertens estimate of that lemma, with the same bounded correction. The remaining at most \(w_0\) factors have total deficiency \(O(w_0/(2+w_0)^2)\) and product bounded away from zero.

To control a possible exceptional zero, suppose first that the primitive conductor has a prime factor \(r\ge5\) not dividing \(e\). Its local character is a nontrivial quadratic character modulo \(r\), since the kernel of reduction has odd order. The allowed residues modulo \(r\) are all units except one, with equal multiplicities and independent of the other prime components. The local average is \(-1/(r-2)\). Hence the full character average has absolute value at most \(1/3\). Otherwise the conductor is at most \(24\operatorname{rad}(e)\ll s^{A}+1\). Indeed the conductor at two divides eight and \(e\) has at most one odd prime factor. Since \(\log x\ge u\gg\sqrt s\), Siegel's theorem with sufficiently small fixed exponent gives \((1-\beta)\log x\to\infty\). In either case the averaged integral divided by \(x\) is bounded below by a positive constant. Averaging the uniform relative error against the nonnegative weights \(\lambda_{a_0}\) gives the prime count claimed above. All such primes exceed every prime in \(S_*\). The thresholds may be ineffective.

In the dyadic case first suppose \(\log(T/H)\le u/4\). For \(\exp u\le\ell\le H\) with the selected gcd, the zero weight is comparable to \(H/\ell\) and the total weight of larger orders is at most \(T\ell^{-4/3}\ll H/\ell\). Here we allow order three, which has exponent \(\beta_3=4/3\), and use \(T/H\le\exp(u/4)\) with \(\ell\ge\exp u\). Thus \(\pi_{\ell,0}\gg1\) and \(\pi_{\ell,e}\gg (T/H)/\ell\), since \(\beta_e\le2\). Summing the preceding prime estimate over whole dyadic intervals gives
\[
 B_e\gg \frac{T}{HeL}\log\frac{\log H}{u}
 \gg \frac{T}{He} B .
\]
Indeed the sum of \(1/\log x\) over these intervals is comparable to \(\log((\log H)/u)\), which equals \(\tfrac12\log(s/\log(2n))+O(1)\). Since \(T/H\ge e/2\), this gives the assertion in this case.

If \(\log(T/H)>u/4\), use the range \(T^{4/5}\le\ell\le T^{9/10}\), where the total higher weight is at most \(T\ell^{-4/3}\le T^{-1/15}\). Then \(\pi_{\ell,0}\gg1\) and
\(\pi_{\ell,e}\gg T/(\ell(\ell+H))\). The same dyadic summation gives
\[
 B_e\gg \frac{\min(T/H,T^{1/10})}{eL}.
\]
This exceeds \(B\) and also dominates \(\log T\) by a factor tending to infinity. To see the latter, if \(T\le H^2\) use \(T/H>\exp(u/4)\), \(T\ge H\), \(\log e=o(u)\) and \(\log T=O(s)\). If \(T>H^2\) use \(\min(T/H,T^{1/10})=T^{1/10}\). In both cases \(B_e\) exceeds any fixed power of \(s\) for all sufficiently large \(s\).

For generation, use the exact-order digit calculation in Lemma~\ref{directions6}. For each nonempty block the chance of missing a fixed hyperplane is at most \(\exp(-B_e/2)\), since \(\sum\pi_{\ell,e}\ge B_e\) and a selected generator avoids it with probability at least \(1-1/q\). Here missing means that all projected generators lie in that hyperplane. There are at most \(2q^{a_{q,j}-1}\) hyperplanes. For odd \(p\) and in the second dyadic case the above estimates dominate the logarithm of this number, bounded by \(\log(2T)\). The number of blocks is at most \(\log_2 n\), which is \(o(s)\) in both cases. Hence the total error for these blocks is \(o(1)\).

In the first dyadic case consider the nonempty blocks from longest to shortest. If \(a_{q,j}>0\), every longer nonempty block adds at least one further factor of \(q\) to the quotient \(2T/(He)\) when the separated factor is chosen from the block of length \(j\). More explicitly,
\[
 2T/(He)=q^{\sum_{i=i_0}^j(s_{q,i}-1)},\qquad
 i_0=2\ (q=2),\quad i_0=1\ (q>2).
\]
Thus the logarithm of the hyperplane count costs \(O(1+\log(2T/(He)))\). After absorbing this in the exponential for large \(s\), the failure probability is at most \(\exp(-c B q^\ell)\), where \(\ell\) is the number of longer nonempty blocks of the same prime. The sum over lengths for each prime is \(O(\exp(-c' B))\). Since \(\log(2+w_0)=o(B)\), summing over primes completes the proof.
\end{proof}

\subsection{A comparison using the distance from the top}
For each coordinate \((q,j)\) put \(r_{q,j}=v_q(n)-j+1\). The variance of the pattern contribution in that coordinate for \((q,j)\ne(p,1)\) is at least
\[
 \sum_{t=j}^{v_q(n)} B_{e(q,t)}\gg r_{q,j} B .
\]
Indeed the sets used for distinct orders are disjoint, and on each such set the two outcomes of exact order and zero have different coordinate values. In the first coordinate \(hM\gg r_{p,1}B\) suffices. We show why even the slowly growing lower bound at the top of a chain gives simultaneous control of a long list of inequalities. The comparison uses the smooth maximum method of \cite{cck7} and Gaussian anti-concentration. We include a proof to track the different bounds along each chain and avoid dependence on the number of prime summands.

\begin{lemma}[Grouped rectangle comparison]\label{rect7}
Consider a finite dimensional centered sum \(Z=G+\sum_i X_i\) of independent centered vectors, with \(G\) Gaussian, and all coordinate variances of \(Z\) one. Allow finitely many \(X_i\). Suppose the coordinates are partitioned into groups indexed by integers \(g\ge0\), of sizes at most \(D_0 2^g\) for \(D_0\ge1\), such that
\[
 |X_{ij}|\le C(B2^g)^{-1/2}\quad(j\text{ in group }g).
\]
If \(B/\log^7(2+D_0)\to\infty\), the discrepancy from the centered Gaussian of the same covariance over all boxes is
\[
 O_C\left(B^{-1/8}\log^{7/8}(2+D_0)\right).
\]
No lower bound on the smallest eigenvalue is required.
\end{lemma}
\begin{proof}
Duplicate coordinates with opposite signs to treat both endpoints by upper inequalities, deleting redundant infinite endpoints. For a nonempty group put
\[
 L_g=\log(4+4D_0)+g,\quad
 \delta_g=(B2^g)^{-1/8}L_g^{3/8},\quad
 \tau_g=L_g/\delta_g.
\]
For upper thresholds \(a_j\), let
\[
 F_g(x)=\tau_g^{-1}\log\sum_{j\in g}e^{\tau_g(x_j-a_j)},\qquad
 w_j(x)=\partial_j F_g(x).
\]
The function \(F_g\) is between the group maximum of \(x_j-a_j\) and this maximum plus \(\delta_g\). Fix a smooth function \(\psi\) valued in \([0,1]\), one on \((-\infty,0]\) and zero on \([1,\infty)\). Use the products
\[
 f^\pm(x)=\prod_g\psi((F_g(x)\mp\delta_g)/\delta_g).
\]
These bound any endpoint convention from above and below. The cost for the comparison Gaussian of enlarging or shrinking all group thresholds by \(2\delta_g\) is at most
\(C'\sum_g\delta_g\sqrt{L_g}\ll B^{-1/8}\log^{7/8}(2+D_0)\)
by Nazarov's inequality \cite[Theorem 1]{naz7} applied separately in each group and the union bound.

For either product \(f\), and three fixed ordered groups \(g,h,r\) with largest index \(m\), the absolute third derivatives satisfy
\[
 |\partial_{jkl}f(x)|\ll
 (B2^m)^{3/8}L_m^{7/8}\,P_{jkl}(x),
 \quad j\in g,\ k\in h,\ l\in r .
\]
Here \(P\) is a sum of a bounded number of nonnegative arrays of total mass one over these three indices. Each array is obtained by partitioning the three positions into blocks lying within the same group, requiring equality of indices within each block and taking one factor \(w\) per block. To verify the bound, use \(\partial_k w_j=\tau_g(w_j\mathbf1_{j=k}-w_jw_k)\) within a group and zero across groups. A derivative of order \(a=1,2,3\) on one group factor costs at most \(C_\psi L_g^{a-1}\delta_g^{-a}=C_\psi(B2^g)^{a/8}L_g^{5a/8-1}\). For a product split as \(2+1\) or \(1+1+1\) the negative powers of the \(L_g\)'s can be dropped and the remaining power is at most \(L_m^{7/8}\). The mass assertion follows by summing the probabilities for each block. Under a displacement bounded coordinatewise in group \(g\) by \(C(B2^g)^{-1/2}\), each array changes by at most a bounded multiplicative factor, since \(\sup_g\tau_g(B2^g)^{-1/2}=O(1)\).

Let \(Y\) be an independent centered Gaussian with the covariance of \(\sum_i X_i\), and set
\[
 Z_t=G+\sqrt{t}\sum_i X_i+\sqrt{1-t}Y,\qquad
 Z_t^{(i)}=Z_t-\sqrt t X_i.
\]
For \(0<t<1\), differentiating \(\mathbb Ef(Z_t)\) and using Gaussian integration by parts gives
\[
 \frac{1}{2\sqrt t}\sum_{i,j}\mathbb E[X_{ij}\partial_j f(Z_t)]
 -\frac12\sum_{i,j,k}\mathbb E[X_{ij}X_{ik}]\mathbb E[\partial_{jk}f(Z_t)] .
\]
Expand the first derivatives about \(Z_t^{(i)}\) through first order. Independence and centering kill the constant terms. The linear terms cancel the second sum with \(Z_t\) replaced there by \(Z_t^{(i)}\). Estimate both the Taylor remainder and the cost of this replacement by the third-derivative bound along the segment. Its arrays can be evaluated at \(Z_t^{(i)}\) by stability, factored off by independence, and replaced in expectation by a constant times \(\mathbb E P_{jkl}(Z_t)\), again by stability. The remaining sums over \(i\), for fixed \(j,k,l\), are bounded by
\[
 \sum_i\big(\mathbb E|X_{ij}X_{ik}X_{il}|+
       |\mathbb E X_{ij}X_{ik}|\,\mathbb E|X_{il}|\big)
 \le 2C(B2^m)^{-1/2}.
\]
Indeed bound the coordinate in group \(m\) by its deterministic bound and use Cauchy--Schwarz for the other two, whose sums of second moments are at most one. There are \(O((m+1)^2)\) triples of groups with maximum \(m\). The derivative is therefore bounded by a constant times
\[
 \sum_{m\ge0}(m+1)^2 (B2^m)^{-1/8}L_m^{7/8}
 \ll B^{-1/8}\log^{7/8}(2+D_0).
\]
Integration and the two smooth bounds complete the proof. Gaussian integration by parts here also holds for singular covariance, by expressing the vector as a linear map of independent standard normals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thin7}]
Repeat the first, conditional scalar comparison in the proof of Theorem~\ref{allranks}. Lemmas~\ref{split7} and~\ref{mass7} show both that conditioning on admissibility costs \(o(1)\) and that the exact correction holds off an event of probability \(o(1)\) in the pattern model. By Theorem~\ref{movingD}, after conditioning on a possible signature this still holds for the empirical marked pattern. The signature term \(-\varepsilon_K e_0\) can be dropped at cost \(O((hM)^{-1/2})\) after the scalar replacement, using its conditional normal density. Hence it remains to compare the independent model
\[
 (hM+\sqrt{hM}Z_0)e_0+\sum_{\ell\notin S_*}Y_\ell+
 \sum_{\ell\in S_*}Y_\ell^*-R(D)
\]
to its Gaussian with the same mean and covariance. Here \(Z_0\) is standard normal independent of all prime summands.

Group coordinates by \(2^g\le r_{q,j}<2^{g+1}\), with at most \(w_0 2^g\) per group. Center and divide each coordinate by its standard deviation. The variance bounds preceding Lemma~\ref{rect7} and the bound of two for every local rank give exactly that lemma's assumptions with \(D_0=w_0\). For the countable sum, truncate first at a finite cutoff containing \(S_*\) and retaining at least half of each lower bound from the finitely many selected orders. Use the truncated means and variances in the comparison. For fixed \(D,X\), the probability of a nonzero omitted term tends to zero and the first two moments converge by absolute summability. The limiting Gaussian assigns no mass to box boundaries because each marginal has positive variance. Thus the bound passes to every box with the same constant. The quotient and signature assertions follow as before.
\end{proof}

The dependence on distance from the top in Lemma~\ref{rect7} is useful even on a single chain. The number of levels may be a power of \(s\), while the guaranteed variance at the last level grows only logarithmically or more slowly. Using that worst variance in every coordinate would lose the geometric summability in the proof.

\subsection{The last level of a single long factor}

\begin{corollary}[The last mean and variance]\label{last7}
Suppose \(D=C_2^{s-1}\times C_{2^k}\), \(S=\{2\}\), and \(2\log_2 s\le k\le s^\alpha\) with \(0<\alpha<1\) fixed. Write \(m_k,\Sigma_{kk}\) for the last entries of the mean and variance in the independent model. Then
\[
 m_k\asymp\Sigma_{kk}\asymp\log s.
\]
If in addition \(\log k=o(\log s)\), then both are asymptotic to \(\tfrac12\log s\). In the discriminant range of Theorem~\ref{thin7} the last genus rank has a normal approximation with center \(m_k-1\) and variance \(\Sigma_{kk}\).
\end{corollary}
\begin{proof}
Write \(e=2^k,\ H=2^s\). Only primes \(\ell\equiv1\bmod e\) contribute, with \(N_e=He/4\). Their probabilities satisfy
\[
 \pi_{\ell,e}\ll\min(e\ell^{-1+2/e},He\ell^{-2+2/e}).
\]
The variance is at least \(B_e\gg\log(s/\log(2e))\gg_\alpha\log s\) by Lemma~\ref{mass7} and at most the mean. Up to \(H\), \(\ell^{2/e}\) is bounded. Between \(e\) and \(2e\) at most one prime contributes. In each interval \((2^i e,2^{i+1}e]\) for \(i\ge1\), Brun--Titchmarsh \cite[Theorem 2]{bt7} gives \(O(2^i/i)\) primes, costing \(O(1/i)\) up to \(H\). Beyond \(H\) dyadic summation of the second bound gives \(O(H^{2/e}/\log(H/e))\). This proves the order estimates.

For the equivalence put \(v=k^2\) and suppose \(\log k=o(\log s)\). The contribution to either sum below \(\exp v\) is \(O(1+\log v)=o(\log s)\) by the same upper bound. Above \(H^{1/2}\) it is \(O(1)\), by summing \(1/i\) over the corresponding range through \(H\) and using the tail bound. For \(\exp v\le\ell\le H^{1/2}\) in the progression, the total weight of higher orders is at most \(He\ell^{-3/2}\), which is \(o(H/\ell)\) uniformly. The zero weight is asymptotic to \(H/\ell\), and \(\ell^{2/e}=1+o(1)\). Thus \(\pi_{\ell,e}\sim e/(4\ell)=o(1)\). The quantitative progression estimate used in Lemma~\ref{mass7} applies uniformly for all \(x\ge\exp v\) with modulus \(e\), since \(\log e=o(v)\) and the real conductors divide eight. Applying it to the cumulative sum through \(x\) and using partial summation gives
\[
 \sum_{\substack{\exp v\le\ell\le H^{1/2}\\\ell\equiv1\bmod e}}\frac1\ell
 \sim\frac1{\varphi(e)}\log\frac{\log H}{2v}
 \sim\frac{2\log s}{e}.
\]
This proves both equivalences. In the genus approximation there is no wild contribution and the kernel removes one last-level factor. The asserted normal approximation follows from Theorem~\ref{thin7}. The model estimates alone make no claim about convergence of empirical moments.
\end{proof}

\subsection{A finite cutoff and conditioning}\label{dytab7}
Here \(s=20\), \(H=2^{20}\), \(S=\{2\}\), and we take the group in Corollary~\ref{last7}. At cutoff \(L=2^{27}\) the last-coordinate sum \(Z\) is a sum of independent Bernoulli variables over primes \(\ell\le L,\ \ell\equiv1\bmod 2^k\). Multiplying the local weights by \(\ell^2\) gives
\[
 u_\ell=\frac{N_{2^k}\ell^{1/2^{k-1}}}
 {\ell(\ell+H-1)+\sum_{i=2}^{k}N_{2^i}\ell^{1/2^{i-1}}},
 \qquad N_{2^i}=H2^{i-2}.
\]
Write \(m=\sum u_\ell,\ v=\sum u_\ell(1-u_\ell)\) locally in this table. Entries are lower endpoints accurate to \(2\cdot10^{-6}\) at this cutoff.
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
\(k\)&primes&\(m\)&\(m-1\)&\(v\)\\
\midrule
2&3801622&117.212237&116.212237&116.446016\\
3&1900565&6.116406&5.116406&6.047664\\
4&950409&1.810163&0.810163&1.762318\\
6&237521&0.710554&\(-0.289446\)&0.696354\\
8&59465&0.496706&\(-0.503294\)&0.465584\\
12&3696&0.236869&\(-0.763131\)&0.230557\\
16&234&0.198087&\(-0.801913\)&0.172428\\
\bottomrule
\end{tabular}
\end{center}
The negative entries illustrate a limitation of unconditioned centering. To generate the long factor modulo two one needs \(Z>0\). With \(P_0=\prod_\ell(1-u_\ell)\),
\[
 \Pr(Z=0)=P_0\ge1-m,\qquad
 \mathbb E[Z-1\mid Z>0]=m/(1-P_0)-1\ge0 .
\]
At \(k=16\) the probability of missing the top is at least \(0.801912\). This single test imposes no generation condition on the other factors. The table includes neither the infinite tail nor conditioning on fields. It does not estimate the error of the limiting law.

\subsection{Several large cyclic factors}\label{denseproof8}
We use the following consequence of the estimate of Thorner and Zaman for powerful moduli \cite[Corollary 3.1]{tz8}. For \(m\) supported on a fixed finite set of primes and any fixed \(\delta>0\), uniformly for \(m\le x^{5/12-\delta}\) and reduced classes,
\[
 \#\{x<\ell\le2x:\ell\equiv a_0\bmod m\}
 \sim\frac{x}{\varphi(m)\log x}.
\]
Indeed, for growing \(m\) the conductors of the primitive real characters inducing the real characters modulo \(m\) are bounded, so there is eventually no exceptional zero in the shrinking exceptional region. The squarefree radical of \(m\) is bounded and the relative error there tends to zero, with interval length \(x\) and upper endpoint \(2x\). Bounded moduli follow from the fixed progression theorem. This result applies also to the exact gcd condition \((\ell-1,n)=e\) with \(e\in\mathcal E_n\) and \(e\le x^{5/12-2\delta}\), giving a lower bound \(\gg x/(e\log x)\). Use the modulus
\(m=e\operatorname{rad}(n/e)\ll e\), imposing \(1\bmod r^{v_r(e)}\) when \(v_r(e)=v_r(n)>0\) and \(1+r^{v_r(e)}\bmod r^{v_r(e)+1}\) when \(v_r(e)<v_r(n)\) at each \(r\mid n\). These are units since \(2\mid n\) implies \(2\mid e\).

\begin{proof}[Proof of Theorem~\ref{dense8}]
Retain \(B_e\) from Lemma~\ref{mass7} and write \(T=T_e\). At odd \(p\), put \(\theta=5(p-1)/(5p+7)\) and choose a small constant \(\delta>0\) such that
\[
 \gamma=(5/12-2\delta)^{-1},\qquad
 (\theta-\epsilon)(1+\gamma/(p-1))<1 .
\]
Use \(x=\max(T,e^\gamma)\). The progression estimate now applies even if \(e\) is too large at \(x=T\). With the prescribed gcd the total nonconstant weight is at most \(T/x\le1\), so zero has probability bounded below and the order \(e\) has probability \(\gg T x^{-\beta_e}\), using \(N_e\ge T/4\). Hence
\[
 B_e\gg \frac{T}{e x^{1/(p-1)}\log x}
 \gg \frac{\min(T^{1-\theta+\epsilon-1/(p-1)},
                 T^{1-(\theta-\epsilon)(1+\gamma/(p-1))})}{\log T}.
\]
Both powers are strictly positive since \(\theta<1-1/(p-1)\) for \(p\ge3\). This tends uniformly to infinity, and dominates both the logarithm of the number of hyperplanes of a nonempty block and the cost of summing the exponentially small failure probabilities over all \(j\). Indeed \(q^{a_{q,j}}\le T\) and \(T\ge e\ge q^j\), so one can sum by geometric growth in the length.

For \(p=2\) choose fixed \(12/17=\alpha<\beta<12/17+\epsilon/2\), decreasing \(\epsilon\) if needed. For \(T^\alpha\le x\le T^\beta\) the modulus bound holds since \(\alpha(5/12)=5/17\). The sum of all higher-order weights at a selected prime is \(O(T x^{-3/2})\) when \(e\) is a power of two. For mixed \(e=2q^j\), the same bound holds except for the possible order three when \(q=3\), whose weight is \(N_3\ell^{-4/3}\). If \(N_3>T^{4\alpha/3}\), then \(T\ge H3^{s_3}\) and \(T\ge H3^{s_3+j-1}\), so \(e\ll T^{1-4\alpha/3}\). In this case use the alternative fixed interval of scales \(T^{4/5}\le x\le T^{5/6}\), where the progression estimate holds as well. Thus in every case we can select a fixed positive logarithmic width \([T^{\alpha'},T^{\beta'}]\) with higher weight \(O(1)\) and \(e T^{\beta'}\le T^{1-c}\) for some fixed \(c>0\).

The zero weight is comparable to \(1+H/x\). With the same exact gcd, the order \(e\) has probability \(\gg T/(x(x+H))\) and the zero probability is \(\gg1\). Summing over disjoint dyadic intervals in the selected range gives
\[
 B_e\gg \frac{T}{e(H+T^{\beta'})}\gg\min\{T/(He),T^c\}.
\]
This proves uniform divergence unless some sequence has \(T/(He)\) bounded. Along such a sequence the extra hypothesis gives \(\log e=o(s)\). Put \(u=\sqrt{s\log(2e)}\). On the range \(\exp u\le x\le H\), the same progression estimate applies and \(Tx^{-4/3}=o(H/x)\), since \(\log(T/H)=O(\log(2e))=o(u)\). The preceding sum now gives \(B_e\gg (T/(He))\log((\log H)/u)\to\infty\), using \(T/(He)\ge1/2\). This subsequence argument shows \(\min_e B_e\to\infty\).

For a nonempty block the chance of a missing projection is at most \(2q^{a_{q,j}-1}\exp(-B_e/2)\) as in Lemma~\ref{mass7}. When the minimum in the last power bound is \(T^c\), the odd-prime summation argument works unchanged. Otherwise \(P=2T/(He)\) bounds \(q^{a_{q,j}-1}\) and is at least \(q^\ell\) for \(\ell\) longer nonempty blocks of the same prime, by the exact formula in Lemma~\ref{mass7}. The probability is at most \(O(\exp(-c' q^\ell))\) for an absolute-in-the-family \(c'>0\), by absorbing the linear prefactor in \(P\). For each fixed \(\ell\) it tends uniformly to zero by combining \(B_e\gg P\) with \(\min_e B_e\to\infty\). Summing this majorant over \(\ell\) and the fixed prime set proves simultaneous spanning.

Finally every nonfirst coordinate has variance at least its distance from the top, counting itself, times \(\min_e B_e\). For the first coordinate \(hM/k_p\to\infty\), with \(k_p=v_p(n)\), because \(\log d=o(\sqrt M)\). Taking the smaller of these two lower scales, and allowing an empty set of higher coordinates, Lemma~\ref{rect7} applies with bounded \(D_0\). The splitting and scalar comparison of Theorem~\ref{thin7} finish the proof.
\end{proof}

\subsection{A single long factor at and beyond linear length}\label{transitionproof8}
In the following local sums \(a\) may denote an integer multiplier rather than the discriminant exponent. Here \(D=C_2^{s-1}\times C_{2^k}\) and \(k\ge2\) need not be \(o(s)\). At each odd prime outside \(S\) let \(J_\ell\) record the length of the selected higher factor in the independent pattern, or zero when none is chosen. With \(H=2^s\), apart from the zero weight \(1+(H-1)/\ell\) the weights are
\[
 H2^{i-2}\ell^{-2+2^{1-i}},\qquad
 2\le i\le\min(k,v_2(\ell-1)).
\]
Use \(J_2\) for the length of the longest cyclic factor of the independent local image at two, zero for a trivial image. Write \(Z_j=\sum_{\ell}\mathbf1_{J_\ell\ge j}\) for \(2\le j\le k\), with ignored primes always trivial. The wild image is generated by the image of the sign and that of a procyclic generator, so it contributes at most one factor of length at least two.

\begin{lemma}[Exact generation and a bounded perturbation]\label{force8}
In the approximation of Theorem~\ref{movingD} admissibility is exactly \(Z_k>0\). The law of all higher ranks is within \(o(1)\) in total variation of
\[
 (Z_j-1)_{2\le j\le k}\mid Z_k>0.
\]
The full box law results by adjoining the first rank \(hM+\sqrt{hM}\,Z_0+R_{2,1}(T_\theta)-s\) using an independent standard normal \(Z_0\), as in the proof of Theorem~\ref{thin7}, with the same conditioning. One can couple the unconditioned and conditioned independent models by changing a bounded expected number of local maps, uniformly even when \(\Pr(Z_k>0)\to0\).
\end{lemma}
\begin{proof}
The quotient \(D/V\) is cyclic and a generator is detected by an image of order \(2^k\). The kernel argument of Lemma~\ref{split7} works with any such cyclic summand, including one at two, since it projects isomorphically onto the long block. Thus one factor is removed at each higher level. Theorem~\ref{movingD} already gives its error for the normalized admissible law. The good completion and conditional scalar estimates in its proof apply uniformly, including on either signature.

Enumerate the primes and let \(u_i\) be their probabilities of carrying a top factor. Sample an independent index \(I\) with the distribution of the first success given at least one. Force success at \(I\) and resample each earlier success as a failure, drawing maps from the appropriate conditional local distributions. All other maps are unchanged. If \(F_i=\prod_{a\le i}(1-u_a)\), then
\[
 \Pr(I>i)=\frac{F_i-F_\infty}{1-F_\infty}\le F_i .
\]
The expected number of earlier changes is at most \(\sum_i u_i F_{i-1}\le1\). Each change affects every rank by at most two.
\end{proof}

\begin{lemma}[Normal comparison for nested counts]\label{net8}
Consider the vector of the first \(b\) coordinates of the unconditioned normal-plus-pattern sum in the proof of Theorem~\ref{thin7}. If \(\mu_b\to\infty\), then this vector, even after a perturbation bounded in probability in the supremum norm, has box distance \(o(1)\) from its unperturbed Gaussian comparison.
\end{lemma}
\begin{proof}
For every odd prime the probability of a zero is bounded below by a fixed positive constant. In fact put \(a=\min(k,v_2(\ell-1))\). For \(a\ge2\) divide higher weights by \(H/\ell\). Their sum is at most
\[
 \tfrac14\sum_{i=2}^a2^{i-a+2a/2^i}=O(1).
\]
Through \(i\le a/2\) use \(2a/2^i\le a/2\), and above \(a/2\) use \(2a/2^i=O(1)\). Hence each variance at \(j\ge2\) is between \(c\mu_j\) and \(\mu_j+1\). The variance of a difference of two such coordinates is at most the corresponding difference of the means of the nested counts, including the local term at two.

Write \(\nu_j=\mathbb E Z_j\), \(L=\min(\mu_b,hM)\). Sort the higher coordinates into bins by the integer part of \(\nu_j\), selecting one representative per occupied bin. For each \(g\ge0\) group the representatives with \(L2^g\le\nu_j< L2^{g+1}\), adding the first coordinate separately to group zero. Each group contains \(O(L2^g)\) indices, and each standard deviation is \(\gg\sqrt{L2^g}\). After centering and scaling, Lemma~\ref{rect7} applies with \(B=L\) and \(D_0=O(L)\), with the truncation argument used there for infinitely many primes. Its comparison error tends to zero.

We justify the loss in reducing all boxes to these representatives. Within a bin the whole range of the raw counts is bounded by the difference of its extreme counts, a sum of independent indicators of total mean at most one. Its exponential moment at one is bounded by \(\exp(\exp(1)-1)\). Thus except with probability \(o(1)\) all within-bin fluctuations are \(O(\log(2+L2^g))\) simultaneously, by a union bound. This remains true after the stated perturbation.

For the Gaussian the same assertion follows from an elementary chaining argument. Within a bin partition the interval of means into \(2^t\) equal subintervals at step \(t\ge0\), selecting one coordinate in each occupied interval, using the original representative at \(t=0\). Each centered Gaussian difference to the representative of the parent interval has variance at most \(2^{1-t}\). At step \(t\ge1\), except on an event of probability \(O((2+L2^g)^{-3}2^{-t})\) per bin, all these differences are bounded in absolute value by
\[
 C 2^{-t/2}\sqrt{\log(2+L2^g)+t}
\]
by the Gaussian tail bound and the union bound over the at most \(2^t\) children. Sum over steps and bins. Equal means give identical centered coordinates almost surely, and the deterministic within-bin mean shift is at most one. This proves the assertion.

For each bin intersect the coordinate intervals after expanding them by the raw error just obtained, or after contracting by the same amount. They sandwich the box test on the representatives outside the exceptional event. Include the first coordinate with the group-zero error. Passing between the two enlarged and contracted representative tests under the Gaussian costs at most
\[
 O\left(\sum_{g\ge0}
 \frac{\log^{3/2}(2+L2^g)}{\sqrt{L2^g}}\right)=o(1)
\]
by Nazarov's inequality on each group after scaling. If the contracted intersection is empty, the expanded one, when nonempty, has width at most four times the error in a conflicting coordinate, which gives the same bound. Apply the sandwich to both vectors and the comparison on representatives.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{transition8}]
Lemmas~\ref{force8} and \ref{net8} prove sufficiency. For necessity suppose \(\mu_b\) is bounded along a subsequence. Then \(Z_b-1\) under the conditioning is tight by the coupling. The actual marginal thus puts mass bounded below on some integer, possibly changing with \(X\). Its Gaussian comparison is continuous since even a single prime in the progression with order \(2^b\) available gives positive variance. Intervals shrinking to that integer give the obstruction to box approximation.

For the explicit lower range choose \(\alpha<\beta<1\) with \(\alpha(5/12)>5/12-\epsilon/2\). For
\[
 b\le j\le \min(k-1,\lfloor(5/12-\epsilon/2)s\rfloor)
\]
use primes \(\ell\equiv1+2^j\bmod 2^{j+1}\) in dyadic intervals in \([H^\alpha,H^\beta]\). The preceding powerful-modulus estimate gives \(\gg x/(2^j\log x)\) such primes per interval. The uniform zero probability bound in Lemma~\ref{net8} shows that the probability of choosing order \(2^j\) is \(\gg 2^j/\ell\) there. Summing gives a positive constant per \(j\). The sets of primes are disjoint, and the number of lengths tends to infinity, as required.

At the top put \(\lambda=\mathbb E Z_k\). For \(e=2^k\), summing over all integers \(1+ae\), \(a\ge1\), gives
\[
 \mu_k\le \tfrac14 He\sum_{a\ge1}(ae)^{-2+2/e}\ll H/e.
\]
At two, when allowed, the sign has at most \(H\) choices and the procyclic generator has \(He/4\) choices of exact order \(e\). A fraction \(2^{i-1}/e\) of characters has order \(2^i\) on this generator, for \(1\le i\le k\), with conductor exponent \(i+2\). This follows from the unit filtration \(1+2^{i+2}\Z_2\) and cyclicity of \(1+4\Z_2\). The mean conductor is at least \(k\) by summing these terms. Since \(a=d/2\) in the discriminant normalization, each such map has weight at most \(e^{-2}\). The partition sum is \(\gg H^2\) by taking both images in \(D[2]\), with conductor exponent at most three. Thus \(\Pr(J_2=k)\ll1/e\). We have \(\lambda\ll H/e\). If \(k-s\to+\infty\), the probability conditional on success of at least two top factors is \(O(\lambda)\) by independence and \(1-\exp(-\lambda)\le\Pr(Z_k>0)\). This proves the asserted vanishing.

Define the uncapped model at odd primes by allowing every \(2\le i\le v_2(\ell-1)\) in the displayed local weights, taking an independent cyclic group \(C_{2^i}\) for the selected length, or the trivial group at zero. Ignore two in this model. Its direct sum \(T^\infty\) is finite almost surely since the preceding integer bound summed for \(i\ge j\) gives
\[
 \sum_{\ell}\Pr(J_\ell\ge j)\ll H2^{-j}\quad(j\ge2)
\]
in either the capped or uncapped model. The bound at two follows by repeating the conductor calculation with each exact generator order \(2^i\) and summing \(O(2^{-i})\). The unconditioned capped model at odd primes is within \(O(H/e)\) in total variation of the uncapped one, by redrawing selections longer than \(k\) under the cap.

Suppose \(k-s\to+\infty\) and put two first in the coupling of Lemma~\ref{force8}. The probability of any earlier change is at most \(\lambda\). When the forced prime is odd it satisfies \(\ell\ge e+1\), and the probability that its original map had any higher length is \(O(H/e)\) conditional on the index. Indeed the sum of higher weights is \(O(H/\ell)\) by the geometric estimate of Lemma~\ref{net8}. With complementary probability this adds exactly one factor \(C_{2^k}\), which the kernel removes in all higher ranks. When two is forced, its entire contribution to higher ranks is removed. Consequently up to total variation error \(o(1)+O(H/e)\), the doubled genus group has the law of \(2T^\infty\) plus an independent summand. This summand is trivial if the index is two and otherwise has the law of the doubled original image at two. Independence follows from sampling the index independently before changing the maps.

For completeness this extra summand can be dropped even when \(2\notin S\). Its undoubled length is uniformly tight by the wild estimate. For fixed \(i\ge2\), the law of \(T^\infty\) changes by \(o(1)\) in total variation on adding \(C_{2^i}\). To see this, select primes in \([H,2H]\) with \(v_2(\ell-1)=i\). There are \(\gg_i H/\log H\) by the fixed progression theorem. At each such prime, use a fair coin between zero and length \(i\) with probability twice the minimum of their probabilities, assigning residual mass according to the remaining weights. The coin activation probability is \(\gg_i H^{-1+2^{1-i}}\) from the local formula. The number of active coins tends to infinity in probability by independence. Given this number \(m\), the active locations and all other outcomes, the multiplicity contributed by the coins has distribution \(\operatorname{Bin}(m,1/2)\). Its distance to its shift by one is its largest atom by unimodality, hence \(O((1+m)^{-1/2})\). Average and pass to the doubled groups by contraction of total variation. Truncating the extra summand at any fixed length and then sending that length to infinity proves
\[
 d_{\rm TV}\big(\mathcal L_X(2\Gen(K)),\mathcal L(2T^\infty)\big)=o(1).
\]
All approximation errors from the field count hold on either signature by Theorem~\ref{movingD}.
\end{proof}

\begin{corollary}[Discrete limits and the genus exponent]\label{critical8}
Under Theorem~\ref{transition8} write \(\lambda=\mathbb E Z_k\) and let \(R_k\) be the last genus rank. The following assertions include either possible signature.
\begin{enumerate}
\item Along any sequence with \(\lambda\to0\), one has \(R_k\to0\) in probability. If \(\lambda\to\lambda_0\in(0,\infty)\), sort the local top probabilities in decreasing order, and pass to any subsequence along which their coordinatewise limits \(u_i\) exist. Then \(R_k\) converges in total variation to the law of \(W-1\) given \(W>0\), where independently
\[
 W=\operatorname{Pois}\left(\lambda_0-\sum_i u_i\right)+
 \sum_i\operatorname{Bern}(u_i).
\]
\item Suppose \(k=s+O(1)\). Pass to a subsequence on which \(r=2^{k-s}\) is constant and, for every fixed positive integer \(a\), the primality indicator of \(1+a2^k\) has a limit \(\eta_a\). The Poisson term vanishes. Use the probabilities
\[
 \frac{\eta_a}{4ra^2+4a+2},\qquad a\ge1,
\]
in any order in the preceding formula, taking \(R_k\to0\) if all vanish. On the original sequence \(R_k\to0\) in probability if and only if for each fixed \(A\) at most one of \(1+a2^k,\ 1\le a\le A\), is prime for all sufficiently large indices.
\item For fixed \(0<\epsilon<5/12\) and arbitrary integers \(w_s\to\infty\), with probability \(1-o(1)\),
\[
 \min\{k,\lfloor(5/12-\epsilon)s\rfloor\}-w_s
 \ \le\ \log_2\ex\Gen(K)\ \le\ \min\{k,s+w_s\}.
\]
\end{enumerate}
\end{corollary}
\begin{proof}
The first assertion when \(\lambda\to0\) follows from the two-success bound in the theorem's proof. Otherwise write \(u_{i,X}\) for the ordered probabilities. Beyond the first \(m\) terms the sum of squares is at most \(\lambda^2/(m+1)\). For large \(m\), the logarithm of the tail probability generating function on \(0\le z\le1\) thus differs from
\((z-1)\sum_{i>m}u_{i,X}\) by \(O(1/m)\), by Taylor expansion. Taking limits first in the head and then as \(m\to\infty\) gives the displayed distribution, since \(\sum_i u_i\le\lambda_0\). The laws are tight by their bounded means and generating functions determine discrete laws, so convergence holds in total variation. The probability of success stays bounded below, justifying conditioning. Lemma~\ref{force8} transfers the result.

If \(e=2^k\asymp H\), the top weight at \(\ell=1+ae\) is \(O(a^{-3/2})\) uniformly. For fixed \(a\) and prime \(\ell\), multiply all local weights by \(\ell^2/(He)\). The zero weight tends to \(ra^2+a\), the top weight to \(1/4\), and the sum over all higher lengths including the top tends to \(1/2\). Indeed the terms with \(i\le k/3\) are \(O(2^{k/3}\ell^{1/2}/e)=o(1)\) in total, and above this range \(\ell^{2^{1-i}}=1+o(1)\) uniformly. Use the geometric sum of \(2^{i-2}/e\). The local contribution at two tends to zero, so dominated convergence gives convergence of the probabilities in \(\ell^1\) in this indexing, proving the claim without a Poisson remainder. Subsequences with all indicators convergent always exist by diagonal selection. Two fixed indices with positive limiting probabilities give a positive limiting probability of at least two successes. Conversely, at most one positive limiting probability forces vanishing of the shifted rank. This proves the equivalence, by the finite pigeonhole principle for each \(A\).

For the lower bound in the final assertion use the displayed lower endpoint as \(b\) whenever \(b\ge2\). Then \(\mu_b\to\infty\), and the marginal comparison with mean \(\mu_b+O(1)\) and variance at most \(\mu_b+1\) implies that the rank is positive with high probability. For \(b=1\) use the first rank comparison of Lemma~\ref{force8}, whose conditional center is at least \(hM-s\). For the upper bound observe that under the coupling of that lemma the conditioned counts minus one are at most the original counts simultaneously. Forcing a top adds at most one and redrawing previous successes cannot increase any count. The tail estimate \(O(H2^{-j})\), including the wild term, now suffices at \(j=s+w_s+1\) if \(j\le k\). The exponent always divides \(2^k\).
\end{proof}

\begin{corollary}[Unbounded gaps at and above the critical length]\label{gap8}
There is an explicit increasing sequence of ranks \(s\) such that for every \(k\ge s\) satisfying the discriminant hypothesis of Theorem~\ref{transition8} and every fixed \(\epsilon>0\),
\[
 \Pr_X\left(\log_2\ex\Gen(K)\le
 s-(1-\epsilon)\log_2\log_2 s\right)\longrightarrow1 .
\]
This holds also on each signature.
\end{corollary}
\begin{proof}
For a growing integer \(m\) put \(A=m^3 2^m\), \(B=2A+1\), \(j=1+B!\) and \(s=j+m\). For \(1\le a\le A\) the odd number \(u=1+2a\) is at most \(B\). Since \(\varphi(u)\mid B!\), Euler's theorem gives \(u\mid1+a2^j\), so the latter number is composite. For each \(i=j+t\), \(t\ge0\), an odd prime supporting exact length \(i\) must be \(1+b2^i\) with \(b>A2^{-t}\). Putting \(\delta=2^{1-j}\), the total odd-prime probability of that length is at most
\[
 \frac{H2^i}{4}\sum_{b>A2^{-t}}(b2^i)^{-2+2^{1-i}}
 \ll H2^{-i}\min\{1,(2^t/A)^{1-\delta}\},
\]
since \(2^{i2^{1-i}}\) is bounded. Sum over \(t\), splitting at \(\log_2 A\), and use \(A^\delta=1+o(1)\). The result is \(O(2^m(1+\log A)/A)=o(1)\). Wild contributions at lengths at least \(j\) cost \(O(2^{-j})\). The simultaneous domination in Corollary~\ref{critical8} gives vanishing of the genus rank at \(j=s-m\) with probability \(1-o(1)\), even if success is rare. Now \(\log_2\log_2 s\le m+O(\log m)\), as required.
\end{proof}

\subsection{A simultaneous law near the exponent}\label{criticalproof9}
Take \(D=C_p^{s-1}\times C_{p^k}\) as in Theorem~\ref{critical9}, allowing \(k\) to vary. Use
\(\alpha=p/(p-1)\), \(H=p^s\), \(\kappa=(p-1)s\).
Fix an integer \(2\le b\le k\). For \(b\le j\le k\) let \(\mathcal U_j\) consist of the positive integers \(u\) for which
\[
 \ell=1+up^j \text{ is prime outside } S_*,\qquad
 p\nmid u\ \text{if }j<k .
\]
Thus \(j=\min(k,v_p(\ell-1))\). In particular distinct pairs represent different primes. Define
\[
 w_{j,u}=\left(1+p\,p^{j/(p-1)-s}u^\alpha+
                  p\,p^{j(\alpha-2)}u^{\alpha-1}\right)^{-1}.
\]
Independently activate each pair with probability \(w_{j,u}\). On activation choose an independent nonnegative integer \(t\) of law
\(\Pr(t=v)=(1-1/p)p^{-v}\) for \(v\ge0\), assigning length \(j-t\).
Ignore lengths below \(b\). The number \(W_i\) of assigned lengths at least \(i\), \(b\le i\le k\), is almost surely finite because
\[
 \sum_{u\in\mathcal U_j} w_{j,u}\ll_p p^{s-j/(p-1)}.
\]
The event \(W_k>0\) has positive probability by Dirichlet's theorem.

\begin{proposition}[Joint approximation on high levels]\label{band9}
Under the varying-group and discriminant hypotheses above, the law of
\((R_{p,i}(\Gen(K)))_{b\le i\le k}\) has total variation distance \(o(1)\) from
\[
 \mathcal L\big((W_i-1)_{b\le i\le k}\mid W_k>0\big)
\]
provided \(b\ge(p/(p+1)+\epsilon)s\) for fixed \(\epsilon>0\).
At \(p=2\) it suffices that \(b\ge16\log_2(2s)\).
There is no upper bound on \(k\) beyond the discriminant hypothesis. These approximations include conditioning on either possible signature.
\end{proposition}
\begin{proof}
First work with the independent model of Theorem~\ref{movingD}. Call the number of inertia factors of length at least \(i\) in this model \(Z_i\), extending the notation of Lemma~\ref{force8}. As in that lemma, admissibility is exactly \(Z_k>0\). A cyclic summand of order \(p^k\) at any prime projects isomorphically onto the long summand of \(D\). The argument of Lemma~\ref{split7} thus deletes one length \(k\) in the higher coordinates. Theorem~\ref{movingD} and its good completions therefore transfer the law of \((Z_i-1)_i\) given \(Z_k>0\) to the field law with total variation error \(o(1)\).

The wild prime contributes at length at least \(b\) with probability \(O_p(p^{-b/(p-1)})\). For two this was proved in Theorem~\ref{transition8}. For odd \(p\) the \(p\)-primary local source is procyclic. For image order \(p^i\) its characters have average conductor exponent
\[
 p^{-i}\sum_{v=1}^i(p-1)p^{v-1}(v+1)\ge i .
\]
Indeed a character of order \(p^v\) has conductor \(p^{v+1}\), by the unit filtration. The inequality follows by induction on \(i\). The weight per map is at most \(p^{-\alpha i}\), and there are at most \(Hp^{i-1}\) maps of that order. The partition sum is \(\gg_p H\) using images in \(D[p]\), unless \(p\in S\) when no contribution is possible. Summing proves the bound. The other prime in \(S_*\setminus S\), if present, cannot contribute at odd \(p\).

We compare the unconditioned tame laws first. Put \(x=up^j,\ \ell=1+x\),
\(A=Hp^{j-1}x^{-\alpha}\) and \(V_0=1+H/x\).
Then \(w_{j,u}=A/(A+V_0)\). In the approximating law give length \(i\le j\) unnormalized weight
\(A_i=A(1-1/p)p^{i-j}\), including the ignored lengths. In the exact model the zero weight is \(1+(H-1)/\ell\), and for \(2\le i\le j\) the weight is
\[
 A_i (x/\ell)^\alpha \ell^{\alpha/p^i},
\]
by counting elements of exact order \(p^i\). For \(i<2\) the exact higher-order weight is zero. In both laws all lengths below \(b\) and zero weight represent the same null outcome.

The zero weights have relative difference \(O(1/x)\). Changing them costs \(O(w_{j,u}/x)\) in total variation by direct normalization. The changes to all other weights cost at most a constant times the sum of their absolute differences divided by \(V_0+A\), by the triangle inequality for normalized positive measures. Since \(\sum_{i<2} A_i/A=p^{1-j}\) and
\(0\le \ell^{\alpha/p^i}-1\le \alpha p^{-i}(\log\ell)\ell^{\alpha/p^2}\) for \(i\ge2\), the total error at a prime is
\[
 \ll_p w_{j,u}p^{-j}\left(1+j(\log\ell)\ell^{\alpha/p^2}\right).
\]
Use \(w_{j,u}\le A\) and sum over all positive multipliers. Since \(\alpha(1-1/p^2)=1+1/p\), the error at level \(j\) is \(O_p(H(1+j)^2 p^{-(1+1/p)j})\). The sum for \(j\ge b\) tends to zero in the first range.

For the wider dyadic range first discard \(\ell>H^2\). For either model the sum of the probabilities of lengths at least \(b\) there is
\[
 \ll \sum_{i\ge b} H2^i
  \sum_{\substack{v\ge1\\1+v2^i>H^2}}(v2^i)^{-2+2^{1-i}}
 \ll (1+s)/H.
\]
Indeed for \(2^i\le H^2\) the inner sum is
\(O(2^{-i}(H^2)^{-1+2^{1-i}})\) by integration, and above this range the full integer sum suffices. For the approximating model use the same bound on the probability of length \(i\) since \(A_i\ll H2^i\ell^{-2}\).

For \(\ell\le H^2\) each weight of length \(i\ge b\) has relative error \(O(s2^{-b})\). To compare the denominators, split the sum at \(i=j/4\). For \(2\le i\le j/4\) the exact and approximating masses divided by \(V_0+A\) total
\[
 \ll w_{j,u} 2^{-3j/4}\ell^{1/2}\ll 2^{-j/4}
\]
since \(w_{j,u}\ll1/u\). Missing lengths \(i<2\) cost \(O(2^{-j})\). Above the split the relative error is \(O(s2^{-j/4})\), by \(j\ge b\). Thus after normalization the variation on the retained lengths and their complement is \(O(w_{j,u}s2^{-b/4})\) per prime. Summing \(w_{j,u}\ll1/u\) for \(j\le 2s\) and \(u\le H^2\) gives \(O(s^2)\). The total tends to zero. In both ranges the sum of local errors controls the joint law by independent coupling.

Finally the conditioning may be rare. Let \(L_k=\sum_{u\in\mathcal U_k} w_{k,u}\). If \(L_k\) is bounded away from zero then \(\Pr(W_k>0)\ge1-\exp(-(1-1/p)L_k)\), and the unconditioned comparison suffices. Along a subsequence with \(L_k\to0\), call the primes of level \(k\) together with the wild prime the top set. In both models the sum of probabilities of a retained outcome in this set tends to zero by the summed local error. Given a top success, the conditional probability of any second retained outcome there tends to zero. Indeed independence bounds the numerator by the sum of success probabilities times the sum of retained probabilities, and the denominator is at least one minus the exponential of the negative first sum. The single successful length is deleted in every retained coordinate. Outside the top set the variables are independent of the conditioning. This proves the comparison in the rare case as well, and the two subsequence alternatives suffice.
\end{proof}

\begin{corollary}[Limits at fixed offsets]\label{offsets9}
Let \(k=\kappa+c\) for a fixed integer \(c\) and retain the last \(r+1\) coordinates for a fixed \(r\ge0\). Along any subsequence on which the primality indicators of \(1+up^{k-d'}\) converge to \(\eta_{d',u}\) for every \(0\le d'\le r\) and fixed \(u\) allowed at that level, the joint law converges in total variation. The limit is given by Proposition~\ref{band9} with the same geometric marks and with \(j=k-d'\) and activation probabilities
\[
 \frac{\eta_{d',u}}{1+p^{1+(c-d')/(p-1)}u^\alpha+
                             2u\,\mathbf1_{p=2}} .
\]
The allowed multipliers satisfy \(p\nmid u\) for \(d'>0\), with all \(u\ge1\) permitted for \(d'=0\). If no top activation has positive limiting probability, omit the entire top level and use the lower levels without conditioning or subtraction.
\end{corollary}
\begin{proof}
Extend the finite-stage probabilities by zero for excluded primes and composites. Each row is dominated by \(O_{p,c,r}(u^{-\alpha})\), so its probabilities converge in \(\ell^1\) by dominated convergence. Couple the activations and use identical marks. When the limiting success probability is positive one can condition directly. Otherwise the last paragraph in the proof of Proposition~\ref{band9} applies. Every sequence has a subsequence of the indicated kind by diagonal extraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{critical9}]
Put \(k=\kappa\) first. There is a subsequence of \(s\) along which \(U_s\) tends to zero. Indeed for a growing positive integer \(A\) put
\[
 B=1+A p^{p-1},\qquad j=p-1+B!,\qquad k=j+(p-1),\qquad s=k/(p-1).
\]
For every \(1\le u\le A\) the number \(1+up^{p-1}\) divides \(1+up^j\), by Euler's theorem, since its totient divides \(B!\). The latter number is composite. For \(j\le i\le k\) every fixed \(1+vp^i\) is therefore composite eventually, using \(u=vp^{i-j}\le A\). Apply Corollary~\ref{offsets9}. This proves that any weak limit in (1) must be zero, which gives (2).

Suppose now \(1+up^t\) is prime for infinitely many \(t\) at one fixed \(u\) coprime to \(p\). Take \(k\) to be the least multiple of \(p-1\) strictly greater than \(t\). Then \(k-(p-1)\le t<k\). On a subsequence \(k-t\) is constant. The corresponding pair belongs to a lower level and has activation probability bounded away from zero. Mark zero assigns length \(t\), independently of the top event. That event itself supplies at least one factor, so after subtraction \(U_s\) is positive with probability bounded away from zero by Proposition~\ref{band9}. Thus (2) implies (4).

Conversely (4) makes every fixed primality indicator in Corollary~\ref{offsets9} eventually zero, after absorbing any power of \(p\) in a top multiplier into the exponent. Hence for each fixed \(r\), the rank at \(k-r\) vanishes with probability tending to one. This gives (3), which implies (2), and (2) implies (1). Finally if \(k-\kappa\to+\infty\) the top activation sum is \(O_p(p^{s-k/(p-1)})=o(1)\). The rare conditioning argument gives the last assertion.
\end{proof}

\begin{corollary}[A multiplier test at proportional lengths]\label{mult9}
For \(p=2\), \(k\ge16\log_2(2s)\), the full Gaussian approximation of Theorem~\ref{transition8} holds precisely when
\[
 \sum_{\substack{1\le u\le 2^{\max(s-k,0)}\\1+u2^k\ \mathrm{prime}}}
       \frac1u\longrightarrow\infty .
\]
If \(k\ge\epsilon s\) for fixed \(\epsilon>0\), it suffices and is necessary to test the sum only for \(u\le 2^{\delta s}\) within this range, for any one fixed \(\delta>0\).
\end{corollary}
\begin{proof}
The summed local error in Proposition~\ref{band9} with \(b=k\) gives
\(\mu_k=\tfrac12\sum_{u\in\mathcal U_k}w_{k,u}+o(1)\).
Above the first cutoff the sum is \(O(1)\) by summing \(2^{s-k}u^{-2}\). When \(k\le s\) the probabilities below it are comparable to \(1/u\), and when \(k>s\) both sums stay bounded. The fixed exceptional primes disappear as \(k\to\infty\). This proves the first criterion. For \(u\) in \((2^i,2^{i+1}]\) with \(i\ge1\), Brun--Titchmarsh as in Corollary~\ref{last7} gives \(O(2^i/i)\) candidates that are prime. The tail over \(\delta s-1\le i\le s\) therefore costs \(O_\delta(1)\), which proves the refinement.
\end{proof}

\subsection{Moving endpoints and simultaneous gaps}\label{windowproof10}
\begin{proof}[Proof of Theorem~\ref{window10}]
Work in Proposition~\ref{band9}, with \(b=b_s\). Encode each candidate once by \(v\ge1\) at the lowest level, so that the prime is \(1+vp^b\). Its row and multiplier are
\[
 j=b+z,\qquad z=\min(v_p(v),k-b),\qquad u=v/p^z.
\]
For fixed \(A\), every such candidate with \(v\le A\) has activation probability bounded below by a positive constant depending only on \(p,c,A\). Indeed \(j-\kappa\) and \(u\) stay bounded, and the last term in the denominator of \(w_{j,u}\) stays bounded since \(\alpha\le2\). Exclusion of a fixed finite set of primes has no effect here for large \(s\).

We record a tail estimate valid more generally for \(b\) in the range of Proposition~\ref{band9}. Write \(T(A)\) for the unconditioned sum of activation probabilities with \(v>A\). On extending the sum over \(z\) to infinity and ignoring primality, we obtain
\[
 \begin{split}
 T(A)&\ll_p p^{(\kappa-b)/(p-1)}
 \sum_{z\ge0}p^{-z/(p-1)}
 \sum_{u>A/p^z}u^{-p/(p-1)}\\
 &\ll_p p^{(\kappa-b)/(p-1)}
 (1+\log A) A^{-1/(p-1)}.
 \end{split}
\]
For \(z\le\log_p A\) each term after summing on \(u\) costs \(O_p(A^{-1/(p-1)})\), and the rest is geometric.

Suppose first there is no candidate with \(v\le A\). Lower rows are independent of success at the top and cost at most \(T(A)\). At the top, order the candidates and condition on the first activation with mark zero. Later candidates are unchanged. Earlier ones are conditioned to have no such success and each has conditional probability of activation at most its original probability, since
\[
 \frac{w/p}{1-(1-1/p)w}\le w .
\]
The first success is removed in every coordinate. The total chance of a remaining contribution is therefore at most \(2T(A)\), even when the conditioning event is rare. A bound of three times the same tail suffices when there is exactly one bounded candidate and it is at the top. Put it first in the ordering. If its activation with positive mark occurs before the first success, the latter must be in the tail. In that case the conditional probability of such a contribution is at most
\[
 \frac{(w/p)(1-1/p)T(A)}{(1-1/p)w}\le T(A)/p.
\]
The candidate contributes nothing extra if it is itself the first success. These bounds give sufficiency by sending \(A\) to infinity after \(s\).

Conversely a bounded candidate in a lower row has uniformly positive probability of activation with mark zero, independently of the required success above. Two bounded candidates at the top have uniformly positive probability of two successes even after conditioning, since two successes imply the conditioning event. Thus a failure of the criterion infinitely often prevents convergence to zero.

To exclude every other limit, choose an integer \(j_0\ge1\) congruent to \(c\bmod(p-1)\). For given \(A,L\), let \(M_0\) be a common multiple of the totients of \(1+u p^{j_0}\) for all integers \(1\le u\le A p^{(p-1)(L-1)}\). Take starts with \(b_s\equiv j_0\bmod M_0\), an infinite progression since \(\gcd(M_0,p-1)\mid j_0-c\). Euler's theorem makes \(1+u p^{j_0}\) a proper divisor of \(1+up^{b_s}\) once \(b_s>j_0\). This covers every offset \(i<L\) on replacing its multiplier by \(up^{(p-1)i}\). The tail bound gives the asserted runs for large enough \(A\), with the \(o(1)\) in the approximation taken along the chosen admissible sequence. Diagonal selection yields a subsequence converging to zero. Finally, if \(k-b_s\ge p-1\), each sufficiently large \(t\) belongs to a unique interval \([b_s,b_s+p-2]\). A prime \(1+up^t\) with fixed \(p\nmid u\) then has bounded multiplier at \(b_s\) and belongs to a lower row. Conversely a fixed bounded multiplier absorbs only a bounded power of \(p\), proving the last equivalence.
\end{proof}

\begin{corollary}[A growing gap at every prime]\label{gap10}
For every prime \(p\) there are explicit \(s\to\infty\) such that for any admissible sequence with \(k\ge\kappa\),
\[
 \Pr\left(\log_p\ex\Gen(K)\le
 \kappa-\log_p\log s+O_p(\log\log\log s)\right)\to1 .
\]
Here the error denotes a deterministic nonnegative allowance bounded by a fixed multiple of \(\log\log\log s\).
\end{corollary}
\begin{proof}
Let \(m\) tend to infinity through multiples of \(p-1\). Set \(A=m^{2(p-1)}p^m,\ B=1+A p^{p-1}\), \(b=p-1+B!\) and \(s=(b+m)/(p-1)\). The progression argument with \(j_0=p-1\) gives no candidate through \(A\). Proposition~\ref{band9} still applies as \(b=\kappa-m\sim\kappa\). The conditional error apart from \(o(1)\) is \(O_p(p^{m/(p-1)}(1+\log A)A^{-1/(p-1)})=O_p(1/m)\). On the complementary event the exponent has logarithm strictly less than \(b\). From \(\log(B!)\le B\log B\) we obtain \(\log_p\log s\le m+O_p(\log m)\), and \(B!\ge2^{B-1}\) gives \(\log m=O_p(\log\log\log s)\).
\end{proof}

\begin{corollary}[Odd-prime test for a single last rank]\label{normal10}
For \(p>2\), assume \(k\ge(p/(p+1)+\epsilon)s\) for fixed \(\epsilon>0\). Put \(L_s=p^{(\kappa-k)/p}\). A normal approximation in interval distance for the last rank with the mean and variance of the unconditioned top successes, subtracting one from the mean, holds exactly when
\[
 \sum_{\substack{u\ge1\\1+up^k\ {\rm prime}}}
          \min\{1,(L_s/u)^{p/(p-1)}\}\longrightarrow\infty .
\]
The mean and variance here refer to the independent activation model of Proposition~\ref{band9}. Together with Theorem~\ref{dense8} the two ranges overlap for every odd prime.
\end{corollary}
\begin{proof}
At \(j=k\) the first nonconstant denominator term is \(p(u/L_s)^\alpha\). At \(u=L_s\) the last term is \(p^{1+(s-(p-1)k)/p}\), uniformly bounded. Below that point it is smaller and above it grows with exponent \(\alpha-1<\alpha\). Hence the sum is comparable to the mean of the top successes, the fixed exclusions being irrelevant eventually. The probabilities of those independent successes are at most \(1-1/p\), so the variance is between \(1/p\) times the mean and the mean itself. Divergence gives the normal approximation by the bounded-summand central limit theorem, first truncating with discarded total expectation \(o(1)\). Failure to generate then has probability tending to zero. For a bounded-mean subsequence the conditional count is tight, since its conditional expectation is at most the mean divided by one minus the exponential of its negative. A positive mass at an integer obstructs interval approximation by any continuous law. Proposition~\ref{band9} transfers both assertions. Finally \(p/(p+1)<5(p-1)/12\) for \(p\ge3\), so a sufficiently small fixed \(\epsilon\) gives the overlap. The criterion is for a single coordinate and supplies no joint box estimate outside the earlier range.
\end{proof}

\subsection{Rare generation and the full critical profile}\label{profileproof11}
\begin{lemma}[Truncation after deleting the generator]\label{truncate11}
In the profile rule of Theorem~\ref{profile11}, or with the weights \(w_{j,u}\) of Proposition~\ref{band9} and \(b=b_s\), omit a collection of candidates of total activation mass \(T_1\). Apply the rule afresh on the remaining candidates. The total variation cost is \(O_p(T_1)\), uniformly even if the original conditioning probability tends to zero.
\end{lemma}
\begin{proof}
All activation masses are summable by the tail estimate in the proof of Theorem~\ref{window10}, which used only the first two terms in the denominator. Lower rows are independent of the conditioning and cost at most their deleted mass. If there is no finite top or no top candidate we are done. Put \(M\) equal to the retained top activation mass, \(T_2\le T_1\) the omitted top mass, and \(E,F\) the respective events of at least one activation with mark zero. Assume \(T_2>0\).

Conditional on \(E\), the retained experiment already has its required law after removing a success there. The omitted candidates contribute with probability at most \(T_2\). The other component of the mixture is \(E^c\cap F\) given \(E\cup F\), of weight at most
\[
 \min(1,T_2/[1-e^{-(1-1/p)M}])
\]
when \(M>0\), and one when \(M=0\). In this component the retained top rows, conditioned to have no success, contribute with probability at most \(M\), by the single-candidate inequality in the preceding proof. The omitted rows after removing their first success contribute with probability at most \(T_2\), by conditioning on its position. For infinitely many candidates the first position exists on \(F\) after enumerating them. In the fresh experiment the retained top rows after deletion have chance at most \(M\) of any contribution by the same argument, with zero contribution for \(M=0\). Comparison through the empty top configuration costs at most \(\min(1,2M+T_2)\) in this component. Multiplication by its mixture weight gives \(O_p(T_2)\) for \(M\le1\) and for \(M>1\). This proves the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{profile11}]
The tail sum over \(v>A\) from Theorem~\ref{window10} and Lemma~\ref{truncate11} prove the stated error including for arbitrary binary profiles. Along a convergent profile, for fixed \(A\) all indicators and all offsets \(z\) through \(A\) stabilize. When \(h_s\to\infty\) no such candidate is eventually at the top. If a top candidate survives in the finite list, its success probability has a positive limit. In Proposition~\ref{band9}, \(j=b_s+z\), so \(j/(p-1)-s=(c+z)/(p-1)\). The last term of the denominator vanishes at odd \(p\) and is \(2u\) at two. Thus the retained finite experiments converge in total variation by their finitely many relevant mark probabilities, including after conditioning. Sending \(A\to\infty\) and using Proposition~\ref{band9} proves total variation convergence of the padded vectors. Every sequence has a profile subsequence by diagonal selection. Uniqueness of weak limits proves the converse on the product space.

For the run assertion put \(\eta=\delta/(1-2\delta)\) and choose an integer \(D>2\eta(p-1)\). Take \(m\to\infty\) through multiples of \(p-1\), and set
\[
 A=m^{2(p-1)}p^m,\quad J=\lceil m^D p^{\eta m}\rceil,
 \]
and then
\[
 M=p^{p^m}(p-1)\prod_{i=0}^{J-1}\prod_{v=1}^{A}
       \varphi(1+vp^{(p-1)(i+1)}),\qquad s=1+(M+m)/(p-1).
\]
At index \(s+i\) choose the starting level \(b_i=(p-1)(s+i)-m=M+(p-1)(i+1)\). For \(i<J\) and \(v\le A\), Euler's theorem makes \(1+vp^{(p-1)(i+1)}\) a proper divisor of \(1+vp^{b_i}\). Only these \(AJ\) multipliers and shifts are needed. The sum of activation weights at and above \(b_i\) is
\[
 O_p\big(p^{m/(p-1)}(1+\log A)A^{-1/(p-1)}\big)=O_p(1/m).
\]
Apply Lemma~\ref{truncate11} with the entire list omitted, using its proof at \(b_i\), which depends only on summability and the mark law. Proposition~\ref{band9} applies since \(b_i/((p-1)(s+i))\to1\) uniformly. Its error is uniform over this run for the fixed admissible sequence, since otherwise a subsequence of offending offsets would itself satisfy the same hypotheses. Thus with probability tending to one the exponent has logarithm less than \(b_i\).

Finally \(p^m\ll_p\log s\ll_p p^m+AJ(m+J)\ll_p m^{2(p-1)+2D}p^{(1+2\eta)m}\). The choice of \(D\) makes \((\log s)^\delta\le J\) eventually. Taking logarithms gives \(m\ge(1-2\delta)\log_p\log s-O_{p,\delta}(\log\log\log s)\), as claimed.
\end{proof}

\subsection{Recurrence and the isolation question}\label{visibleproof12}
A shift backwards in the index preserves prime values if the multiplier is increased. We combine this observation with a progression avoiding small multipliers. A shift depending on the index would not give a fixed recurrent pair.

\begin{proof}[Proof of Theorem~\ref{visible12}]
For any integer \(A\ge1\), choose \(s_0\) with \(b_{s_0}\ge1\). Put
\[
 M_A=\prod_{j=1}^A\varphi(1+jp^{b_{s_0}}).
\]
If \(s>s_0\) and \(s\equiv s_0\bmod M_A\), each \(1+jp^{b_s}\), \(1\le j\le A\), is a strictly larger multiple of \(1+jp^{b_{s_0}}\), by Euler's theorem. Taking one such \(s\) increasingly for each \(A\) and extracting a profile subsequence gives the zero law.

Suppose \(v,w\) recur together. Fix \(A\) and restrict their occurrences to a single infinite residue class modulo \(M_A\). Choose a fixed \(0\le j<M_A\) shifting this class backwards to \(s_0\bmod M_A\). At indices \(s-j\) the two multipliers
\[
 v p^{(p-1)j},\qquad w p^{(p-1)j}
\]
give the original two primes. After removal of finitely many indices, no multiplier through \(A\) survives there. Pass to a convergent profile at the shifted indices. Both displayed entries survive. If one belongs to a row strictly below the endpoint, activation with mark zero gives a positive first rank with positive probability, independently of the top conditioning. If both are at the finite top, the event that both activate with mark zero has positive conditional probability and one remains. Thus the limit of the first rank is nonzero. By Theorem~\ref{profile11} its full vector law is within
\(O_{p,c}((1+\log A) A^{-1/(p-1)})\)
of the zero law. Taking \(A\) to infinity proves the accumulation claim, since a finite set of nonzero first-coordinate laws has strictly positive minimum distance from zero.

In the absence of a recurrent pair every limiting profile has at most one occupied coordinate, because two fixed ones in a limit would occur together eventually on that subsequence. A lone top candidate is removed with certainty after conditioning. A candidate strictly below the endpoint has exactly the distribution displayed in the theorem, by summing over its allowed marks. The strict inequality holds eventually on the converging subsequence. Conversely extract a profile from the defining infinite set for any visible \(v\). The inequality persists since the endpoint is integral or tends to infinity. This proves the list. If \(D_{\rm vis}\) is infinite, let its elements tend to infinity and use the same truncation bound. Finally if \(h_s\to\infty\), one recurring \(v\) makes \(v p^{(p-1)j}\) visible for every fixed \(j\ge0\) by shifting its occurrences. Without such a \(v\), all profiles are empty. This proves Theorem~\ref{visible12}.
\end{proof}

\begin{proposition}[Periodic exclusions for joint profiles]\label{period12}
Let \(M\ge1\), and let \(\mathcal R\) be any finite collection of primes dividing \(p^{(p-1)M}-1\). For \(1\le v\le B\) put
\[
 A_v=\{i\bmod M:\ \gcd(1+vp^{(p-1)i+c},\prod_{\ell\in\mathcal R}\ell)=1\},
\]
interpreting powers modulo that product by inverses when needed. The support through \(B\) of any limiting profile is contained in \(\{v:i\in A_v\}\) for one common \(i\). Thus its size is at most \(\max_i\#\{v:i\in A_v\}\). In particular two nonempty masks with empty intersection rule out a recurrent pair.
\end{proposition}
\begin{proof}
Restrict a defining subsequence to one residue class modulo \(M\). The powers agree modulo each prime of the list. For each fixed \(v\) the candidate tends to infinity, so eventually divisibility by one of these primes precludes primality. This proves the simultaneous containment. Empty intersections are sufficient exclusions. Nonempty intersections give no existence assertion.
\end{proof}

For example, at \(p=2,c=0\), the multipliers \(1\) and \(5\) cannot recur together, already by reduction modulo three. Thus a nontrivial pair obstruction can occur even when both masks are nonempty. The periodic test is the elementary covering-congruence principle. Here it constrains joint supports of the limiting random laws.

\subsection{Recognizing a profile from a law}\label{freqproof13}
Write \(\eta_p=1/(p-1)\). The following improvement in the truncation
error also describes the sparseness of candidate rows, independently
of the location of the endpoint.

\begin{lemma}[Sparsity and countable fibers]\label{fiber13}
In every limiting profile the number of occupied \(v\le X\) is
\(O_p(X/\log(2X))\) for \(X\ge1\). Truncation at \(A\ge2\) has
total variation cost
\[
 O_{p,c}\left(A^{-\eta_p}(1+\log\log(3A))\right).
\]
The map \((h,I)\mapsto\mathcal L(h,I)\) from limiting profiles is
continuous for total variation and has countable fibers. It is
injective on profiles with \(h=\infty\).
\end{lemma}
\begin{proof}
For any integer \(z\ge0\), candidates \(v=p^zu\), \(1\le u\le X\),
give primes at most \(1+p^{b_s+z}X\) congruent to one modulo
\(p^{b_s+z}\). Brun--Titchmarsh \cite[Theorem 2]{bt7} bounds their
number by \(O_p(X/\log(2X))\), with \(1\le X<2\) treated directly.
Pass to a profile with \(X,z\) fixed. For the tail in row \(z\)
use this bound even if the row requires \(p\nmid u\). Its weights
are at most \(C_{p,c}p^{-\eta_p z}u^{-1-\eta_p}\).
For \(p^z\le A\) a dyadic summation over \(u>A/p^z\) costs at most
\(C_{p,c}A^{-\eta_p}/\log(2A/p^z)\).
The remaining rows together cost \(O_{p,c}(A^{-\eta_p})\).
Sum the reciprocal logarithms and apply Lemma~\ref{truncate11}.
The truncated law is locally constant, since for \(h>\log_p A\)
no retained candidate is at the endpoint. This proves continuity.

Let the random vector with law \(\mathcal L(h,I)\) be \((Z_i)_{i\ge0}\).
Its differences \(D_i=Z_i-Z_{i+1}\) count the surviving offsets
equal to \(i\). First fix a finite \(h\). Let \(U\) be the set of
positive integers \(u\) with \(I(p^hu)=1\).
Before conditioning, the number of successes at the top has
probability generating function
\[
 P(x)=\prod_{u\in U}(1-q_u+q_ux),\qquad
 q_u=(1-1/p)w(p^hu).
\]
The probabilities are summable, are strictly decreasing as functions
of the candidate \(u\), and lie in \((0,1)\). The product converges
normally on compact subsets of \(\mathbb C\); its zeros are exactly
the displayed factor zeros. If \(U\ne\varnothing\), the observed
generating function \(Q\) of \(D_h\) satisfies
\[
 xQ(x)=\frac{P(x)-P(0)}{1-P(0)}.
\]
For each proposed member \(u_0\in U\) set \(x_0=1-1/q_{u_0}\).
Then \(x_0Q(x_0)=-P(0)/(1-P(0))\), determining \(P(0)\) uniquely.
The law thus gives at most one such \(P\) and its zeros recover \(U\).
The empty set is one further possibility. This deals also with a
single top success removed with certainty.

For each proposed top set, recover rows \(z=h-1,\ldots,0\) successively.
In the marginal generating function of \(D_z\), divide out the
contribution from the already known higher rows, including the
conditioned top. This is valid on \(0<x\le1\), where a probability
generating function is positive. The remaining function is the
product of \(1-q+qx\) for \(q=(1-1/p)w(p^zu)\) in row \(z\).
Its entire extension is unique and the zeros determine that row.

For \(h=\infty\) use the joint generating function of
\((D_z,D_{z+1})\) at \((x,y)\). Every row strictly above \(z\)
contributes factors
\[
 1+a(x-1)+pa(y-1)
\]
with \(a>0\), because marks on consecutive offsets have ratio \(p\).
There is no conditioning. The product extends to an entire function
of two variables by summability, uniquely determined by the law.
Setting \(y=1-(x-1)/p\) removes all these factors at once.
Lower rows contribute one and row \(z\) is recovered by its zeros.
This works for every \(z\). Taking the union over the countably
many possible endpoints proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{freq13}]
We give the interval argument directly, in the spirit of the
correspondence principle \cite{corr13}. On binary sequences indexed
by positive integers use the continuous map
\[
 (\mathcal T I)(v)=I(vp^{p-1}).
\]
One has \(\mathcal T I_s=I_{s+1}\). No nonempty limiting binary
profile can be periodic under this map. Indeed if the period is
\(l\ge1\) and \(I(v)=1\), then \(I(vp^{(p-1)lj})=1\) for every
\(j\ge0\). Choose a subsequence producing \(I\) with the indices
in one residue class \(a\bmod l\). Choose a fixed positive
\(r\equiv a\bmod l\) large enough that \(b_r\ge1\). Put
\(D=1+vp^{b_r}>1\). Pass to a further subsequence with constant
index modulo \(l\varphi(D)\). There exists a single \(j\ge0\)
with \(s+lj\equiv r\bmod l\varphi(D)\) on that subsequence.
Then \(1+vp^{b_{s+lj}}\) is eventually a strictly larger multiple
of \(D\), contradicting the specified coordinate.

Take interval empirical measures of pairs \((h_s,I_s)\) in the
compact metrizable product of the one-point compactification of
the nonnegative integers and the binary sequence space. Every
subsequential weak limit is supported on limiting profiles, since
each fixed initial segment has vanishing mass. Its binary marginal
is invariant by telescoping the two boundary terms, even when the
endpoints \(h_s\) have no dynamics. An atom of an invariant measure
for a single map must be periodic. Its forward masses cannot decrease,
so its orbit is eventually periodic. The inverse image of the final
cycle has the same mass as the cycle, ruling out a positive atom on
the transient part. Only the empty binary profile can be an atom.

Along any such convergent subsequence of measures the empirical
distribution of the actual laws converges to the image under
\(\mathcal L\). To see this, the closure of
\((h_s,I_s,\nu_s)\) is compact by the subsequence assertion of
Theorem~\ref{profile11}. Every limit along indices tending to
infinity belongs to the graph of \(\mathcal L\), by convergence
along profiles. Since any finite set of indices has vanishing
weight, every weak limit of the triple empirical measures is
carried by this graph. Lemma~\ref{fiber13} shows that mass over
nonempty binary profiles has nonatomic image, since a countable
fiber projects to a countable set of binary profiles. The empty
profile yields the zero law.

A positive upper density of the indices at one coordinate supplies
an empirical limit with positive mass on that clopen coordinate.
Conversely positive mass on the nonempty profiles gives such a
coordinate by countable subadditivity. For the actual laws
\(\Pr(R_s>0)\) is the distance in total variation from the zero
law, since the vector is nonincreasing. Its integral is positive
exactly when the empirical limit is not concentrated at zero.
These arguments give both equivalences. A nonatomic positive part
on a compact metric space of laws implies continuum many support
points outside zero, by the perfect set theorem or successive
splitting into two disjoint positive compact pieces with diameters
tending to zero. Each such point is a subsequential limit. The same
proof applies to initial intervals.
\end{proof}

\section{Recovering a recurrent profile}\label{tailproof14}
\begin{proof}[Proof of Theorem~\ref{tails14}]
The binary marginal is invariant under \(\mathcal T\) by the argument
for Theorem~\ref{freq13}. For each cylinder \(I(v)=1\), the set of
its members that never return has pairwise disjoint inverse images
under all nonnegative iterates, hence measure zero. Those making
only finitely many returns belong to the union of these inverse
images. Take the countable union over \(v\). This proves recurrence
without imposing any dynamics on endpoints.

In a nonempty recurrent profile there are occupied multipliers of
arbitrarily high valuation. Force any prescribed finite number of
them to be retained with mark zero. The probability before conditioning
is a positive finite product. When the endpoint is finite this event
either implies a top success or is independent of top successes.
The conditioning thus cannot reduce this lower bound. Deletion costs
at most one. This proves the unbounded support assertion.
For finite \(h\) there are infinitely many top candidates and
\(\Pr(D_h\ge1)>0\), while for infinite \(h\) there are arbitrarily
large \(i\) with \(\Pr(D_i\ge1)>0\). Thus \(h\) is read from the
last such index, with infinity for an unbounded set. Recovery at
infinity follows from the two-coordinate inversion above.

Let \(h<\infty\) and use the notation \(U,q_u,P,Q\) of the proof
of Theorem~\ref{freq13} for the top, extending the formula for
\(q_u\) to all \(u\ge1\). Write \(q=\Pr(D_h\ge1)>0\).
Condition on the least successful top candidate. By independence
the probability of another success is bounded by the sum of the
remaining success probabilities. Averaging gives
\[
 q\le\sum_{u\in U}q_u\le \sum_{u\ge\min U}q_u .
\]
The last tail tends to zero. This supplies a finite list for
\(\min U\). The evaluation at \(1-1/q_u\) in the preceding proof
shows that any one common member forces equality of two top sets.

There is no need to decide between these possibilities to recover
the lower rows. Use variables \(x\) for \(D_h\) and \(y_i\) for
\(D_i\), \(0\le i<h\). Put \(z'=\sum_{i<h}p^{i-h}(y_i-1)\).
Before conditioning, a top candidate contributes
\(1+q_u(x-1+z')\), since its probability of offset \(i<h\)
is \(q_up^{i-h}\). Discarding outcomes without top success,
normalizing, and deleting one top success gives the entire top
row's contribution, for positive variables at most one, as
\[
 \frac{P(x+z')-P(z')}{x(1-P(0))}
 =\frac{(x+z')Q(x+z')-z'Q(z')}{x}.
\]
The identity extends to negative arguments of \(Q\) by its entire
product representation with the removable singularity filled in.
The expression is positive on the stated domain by its probabilistic
meaning. Divide out this known function, then recover successively
the rows \(h-1,\ldots,0\) by the one-row products in the preceding
proof. When \(h=0\) there are no lower rows.

Finally take a subsequence attaining the lower limiting tail mean
and an interval limit of profiles on a further subsequence. By
invariance, the expected number of occupied multipliers among the
\(J\) specified shifts is at least \(J\delta_0\). Since the count is at
most \(J\), the probability of at least \(r+1\) occupied places is
at least \(\delta_0-r/J\ge \delta_0/2\). On this event require all occupied
members of this list to be retained with mark zero. The product
in the assertion is a uniform lower bound even if some are absent.
The graph convergence in the proof of Theorem~\ref{freq13} transfers
the bound to the actual tail mean, since evaluation of an event
is continuous in total variation. The converse uses
\(\{R_s\ge r\}\subseteq\{R_s>0\}\). This also proves the assertion
for initial intervals.
\end{proof}

\subsection{The simultaneous local obstruction}
For a finite nonempty set \(A\) of multipliers let \(E_A\) be the
indices at which all its candidates are prime. For \(M\ge1\) take
the primes \(\ell\) dividing \(p^{(p-1)M}-1\). Let \(B_M(A)\) be
the residues \(a\bmod M\) for which
\(1+vp^{(p-1)a+c}\not\equiv0\bmod\ell\) for all \(v\in A\)
and all these primes. Negative powers are interpreted using units.

\begin{proposition}[All finite congruence tests]\label{prof14}
The upper Banach density of \(E_A\) is bounded by
\(\inf_M |B_M(A)|/M\). This infimum equals the Haar probability
of passing all the corresponding tests in the profinite integers.
It is the best upper bound obtained by excluding fixed divisors
from any finite list of primes in this manner.
\end{proposition}
\begin{proof}
For each modulus the failures are periodic. Beyond a finite initial
segment the candidates exceed the listed primes, so failures exclude
primality. A residue class has interval frequency \(1/M+O(1/l)\)
on every interval of length \(l\). If \(M\mid M'\), passage at
\(M'\) implies passage at \(M\). Lift the sets to the inverse limit
of the finite cyclic groups with uniform probability. Continuity
from above on the cofinal factorial chain gives the asserted infimum.
Every finite list excluding \(p\) is tested for a common multiple
of the orders of \(p^{p-1}\) modulo its members. The prime \(p\)
itself never divides a candidate once \(b_s>0\).
\end{proof}

For \(c=0\), \(M=27720\), use only the primes through \(2^{26}\)
in this test. Write \(B(v)\) for the resulting set of residues
for the singleton \(v\). For \(1\le v\le2048\) let \(N_+\) count
nonempty masks, \(L\) be the largest number of these masks sharing
one residue, and \(V=\sum_v|B(v)|\). Let \(J_*\) be the largest
mask size for \(v>1,\ p\nmid v\), first attained at \(v_*\).
\[
\begin{array}{r|rrrrrr}
p&\#\{\ell\}&N_+&L&V&J_*&v_*\\\hline
2&110&2048&530&13730925&19462&165\\
3&156&1024&390&10183224&25281&938\\
5&169&629&326&8502032&27153&1708\\
7&189&610&299&7714335&25942&708
\end{array}
\]
Thus, for example, no limiting binary profile at \(p=7,c=0\)
can contain more than \(299\) of the first \(2048\) candidates.
Indeed on a subsequence with one residue modulo \(M\), every fixed
occupied coordinate eventually passes that residue's tests.
These finite exclusions give no positive lower density.

\subsection{Averaging the profinite bound}\label{sparseproof15}
For \(p=2\), Erd\H{o}s and Odlyzko \cite[Theorem 1]{eo15}
give positive lower density among odd multipliers for existence
of at least one prime. A prescribed positive frequency along
the exponents is a different requirement, even if the intervals
are allowed to move.
We combine a square-weight upper sieve with the order sum method
of Romanov's theorem on primes plus powers. We include the details
since the excluded residues can coincide.

\begin{lemma}[Order divisibility for a random difference]\label{order15}
Let \(a\ge2\) be an integer, let \(d_\ell\) be its multiplicative
order modulo each prime \(\ell\nmid a\), and let \(w\) be Haar
uniform on \(\widehat{\Z}\). For every \(C>0\),
\[
 \mathbb E\prod_{\ell\nmid a,\ d_\ell\mid w}(1+C/\ell)
 \ll_{a,C}1 .
\]
Here \(d_\ell\mid w\) means zero reduction modulo \(d_\ell\).
\end{lemma}
\begin{proof}
For squarefree \(n\) prime to \(a\), write \(d_n\) for the
least common multiple of the orders at its prime divisors,
with \(d_1=1\), and \(\omega(n)\) for their number. Expanding
finite products and using monotone convergence reduces the
claim to convergence of \(\sum_n C^{\omega(n)}/(nd_n)\) over
these integers. Indeed \(\Pr(d_n\mid w)=1/d_n\).
All \(n\) with \(d_n\le L\) divide
\(M_L=\prod_{1\le j\le L}(a^j-1)\). Thus
\[
 \sum_{d_n\le L}\frac{C^{\omega(n)}}{n}
 \le\prod_{\ell\mid M_L}(1+C/\ell)
 \ll_{a,C}(\log(2L))^C \qquad(L\ge2).
\]
For primes up to \(L^2\) use Mertens' estimate
\cite{mertens}. The number of larger factors is \(O_a(L^2)\)
since \(\log M_L=O_a(L^2)\), so their reciprocal sum is bounded.
Summing over \(2^j\le d_n<2^{j+1}\) now costs at most a
constant times \(\sum_{j\ge0}2^{-j}(j+1)^C\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sparse15}]
The pointwise bound is Proposition~\ref{prof14}. Start with
an integer \(r\ge1\). Draw independent Haar variables
\(z_1,\ldots,z_r\). The expected number of \(v\in I\) surviving
all \(r\) tests is \(\sum_{v\in I}\beta(v)^r\) by independence.
Fix the phases. Use only primes \(\ell>2r,\ \ell\ne p\).
There are \(1\le\nu_\ell\le r\) distinct prohibited residues
\(-p^{-c}a^{-z_i}\) for \(v\) modulo \(\ell\). Define
\(h(\ell)=\nu_\ell/\ell\), \(g(\ell)=h(\ell)/(1-h(\ell))\),
and extend \(\nu,h,g\) multiplicatively to squarefree products
of these primes with value one on the empty product.

Let \(Z=H^{1/10}\) and use this squarefree support in all sums
over \(d,e,b\). Write \(A_d(v)=1\) when \(v\) is prohibited at
every prime dividing \(d\), and zero otherwise. By the Chinese
remainder theorem \(\sum_{v\in I}A_d(v)=Hh(d)+O(\nu(d))\).
If \(\lambda_1=1\), a survivor contributes one to
\((\sum_{d\le Z}\lambda_d A_d(v))^2\). The sum of these squares
has main term
\[
 H\sum_{d,e\le Z}\lambda_d\lambda_e h([d,e])
 = H\sum_{b\le Z} y_b^2/g(b),\qquad
 y_b=\sum_{b\mid d,\ d\le Z}\lambda_d h(d),
\]
Here \([d,e]\) denotes the least common multiple. We used the identity
\(1/h(\gcd(d,e))=\sum_{b\mid\gcd(d,e)}1/g(b)\).
Put \(G=\sum_{b\le Z}g(b)\) and \(y_b=\mu(b)g(b)/G\), with
\(\mu\) the M\"obius function. Inversion over multiples gives
\(\lambda_d h(d)=\sum_{d\mid b,\ b\le Z}\mu(b/d)y_b\).
Thus \(\lambda_1=1\), \(|\lambda_d|\le1/h(d)\le d\), and the
main term is \(H/G\). The total remainder is \(O(Z^6)\)
since \(\nu([d,e])\le de\) and there are at most \(Z^2\) pairs.

Take \(x=Z^\kappa\) with a sufficiently small constant
\(\kappa>0\) depending only on \(r\). Normalize the weights
\(g(d)\) on all products of allowed primes through \(x\), without
restricting \(d\). The mean of \(\log d\) is
\(\sum_{\ell\le x} h(\ell)\log\ell\ll r\log x\) by the
elementary Chebyshev estimate and partial summation. Choose
\(\kappa\) so this is at most \((\log Z)/2\) for large \(H\).
Markov's inequality gives \(G\ge\frac12\prod_{\ell\le x}(1+g(\ell))\)
on the same prime support. At a prime without collisions,
\(1-h(\ell)=1-r/\ell\le(1-1/\ell)^r\). Otherwise the ratio to
\((1-1/\ell)^r\) is at most \(1+C_r/\ell\), for a constant
depending only on \(r\), since \(\ell>2r\).
Two residues coincide precisely when
\(d_\ell\mid z_i-z_j\) for the order of \(a=p^{p-1}\).
Consequently
\[
 G^{-1}\ll_{p,r}(\log(2H))^{-r}
 \prod_{i<j}\prod_{\substack{\ell\le x,\ \ell\ne p\\
 d_\ell\mid z_i-z_j}}(1+C_r/\ell).
\]
Here the full product of \(1-1/\ell\) up to \(x\) is at most
\(1/\sum_{n\le x}1/n\) by geometric expansion, and the finitely
many omitted factors have bounded cost.

Each difference is Haar uniform by translation invariance.
If there are \(m=\binom r2>0\) pairs, apply H\"older with
exponent \(m\) to their products. Use
\((1+C_r/\ell)^m\le1+C'_r/\ell\) and Lemma~\ref{order15}
for each expectation. This avoids any independence assumption
between different pairs. For \(r=1\) the product is empty.
Averaging \(H/G+O(Z^6)\) proves the integer moment bound,
as \(Z^6=H^{3/5}\) and bounded \(H\) can be absorbed.

For arbitrary \(r>0\) apply the power mean inequality on the
uniform interval with the next integer exponent. Markov's
inequality at exponent \(A\) proves the fixed-threshold count.
On \([2^j,2^{j+1})\) the reciprocal-weighted sum is
\(O_{p,r}((1+j)^{-r})\), proving convergence when \(r>1\).
\end{proof}

The same proof works for \(1+vba^s\) for fixed integers
\(a\ge2,\ b\ge1\), with the local product restricted to primes
not dividing \(ab\). Replace \(p^c\) by \(b\), omit the
finitely many primes of \(ab\), and apply Lemma~\ref{order15}
for this \(a\). The constants then depend on \(a,b,r\).
In the original family multiplying a particular \(v\) by
\(p^{p-1}\) simply shifts the sequence one place. Such a
geometric progression is compatible with all of these bounds.

\subsection{Conditioning before the upper sieve}\label{tailproof16}
We draw phases after fixing a multiplier with a large admissible set and reverse the order of counting only on tuples with few collisions.

\begin{lemma}[A summable tail of short orders]\label{short16}
With the orders of Lemma~\ref{order15}, for \(R\ge2\),
\[
 \sum_{\ell>R,\ \ell\nmid a}(\ell d_\ell)^{-1}\ll_a \frac{1}{\sqrt R\log R}.
\]
\end{lemma}
\begin{proof}
On \(L<\ell\le2L\) the orders exceeding \(\sqrt L\) contribute \(O(1/(\sqrt L\log L))\) by Chebyshev's prime counting bound. For each integer \(j\le\sqrt L\), primes of exact order \(j\) divide \(a^j-1\), hence number at most \(j\log a/\log L\). Multiplying by \(1/(Lj)\) and summing these bounds gives \(O_a(1/(\sqrt L\log L))\) again. Sum over \(L=2^iR\), \(i\ge0\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{large16}]
We work in both formulations, omitting the exceptional primes. The coefficient of \(va^z\) is a unit at each retained prime. The bound on the density by Haar measure follows from finite periodic tests as above.

For an integer \(r>0\) let \(z_1,\ldots,z_r\) be independent Haar variables. Put \(R=C_1(r/\delta)^4\), with \(C_1\) large enough to include the omitted primes below \(R\) and to give \(R>2r\). Call the tuple good if
\[
 W=\sum_{i<j}\ \sum_{\substack{\ell>R\\d_\ell\mid z_i-z_j}}\frac1\ell\le1 .
\]
For each \(v\) counted on the left of the theorem, condition on all \(r\) variables passing its tests. The event has probability \(\beta(v)^r\), and the conditional law is a product of normalized restrictions. Each residue modulo \(d_\ell\) has conditional mass at most \(1/(\delta d_\ell)\), by comparison with its unconditioned mass. Given \(z_i\), this bounds the chance of a match with \(z_j\). By monotone convergence and Lemma~\ref{short16} the conditional expectation of \(W\) is at most
\(O_a(r^2\delta^{-1}R^{-1/2})\le1/2\) after increasing \(C_1\).
Thus the probability of passing and being good is at least \(\delta^r/2\) for each such \(v\). Goodness itself depends only on the phases.

For a fixed good tuple put \(Z=H^{1/10}\), \(x=Z^{\kappa/r}\), with an absolute \(\kappa>0\) chosen below. Assume \(x>R\). At each \(R<\ell\le x\) the number \(\nu(\ell)\) of distinct forbidden residues lies between \(1\) and \(r\). Its deficit from \(r\) is bounded by the number of colliding pairs, since \(j\) equal entries cost \(j-1\le\binom j2\). Consequently \(\sum(r-\nu(\ell))/\ell\le1\) on this range. Use the diagonalized square weights in the proof of Theorem~\ref{sparse15} on this range. The bound \(H/G+O(Z^6)\) has an absolute remainder constant by \(|\lambda_d|\le d\), \(\nu([d,e])\le de\). The unrestricted mean of \(\log d\) is at most \(C_2 r\log x\) with \(C_2\) absolute. Taking \(\kappa<1/(2C_2)\) and applying the same truncation gives
\[
 G^{-1}\le 2\prod_{R<\ell\le x}(1-\nu(\ell)/\ell)
 \le 2e\exp\left(-r\sum_{R<\ell\le x}\ell^{-1}\right)
 \le 2e\left(\frac{C_3\log R}{\log x}\right)^r .
\]
The last inequality uses Mertens' prime harmonic estimate with bounded error. Summing the lower probability over multipliers and applying this bound for each good tuple gives the upper estimate
\[
 4eH\left(\frac{C_3\log R}{\delta\log x}\right)^r
       + O(\delta^{-r}H^{3/5}).
\]
Set \(L=\log\log(16H)\) and \(r=\lfloor\epsilon\delta\log H/L\rfloor\). If \(r=0\) the trivial estimate suffices after adjusting \(C_0\). Otherwise, for \(\epsilon\le1/10\) we have \(r/\delta\le\log H\), hence \(\log R\le C_4 L\) uniformly. The ratio inside the last power is bounded by \(10C_3 C_4\epsilon/\kappa\). Choose \(\epsilon\) so small that this is at most \(e^{-2}\) with \(C_3\ge1\), ensuring \(x>R\). Since \(\delta\log(1/\delta)\le1/e\), the error is \(O(H^{7/10})\). This proves the bound with \(c_0=\epsilon\) after absorbing the floor. For the series group the terms in \([2^j,2^{j+1})\). The two logarithmic ratios are asymptotic to \(j\log 2/\log j\) uniformly on this block. The resulting upper bounds decay at least as fast as \(\exp(-c_\delta\sqrt j)\) for large \(j\), for some \(c_\delta>0\) also depending on \(\xi\).
\end{proof}

\subsection{Several polynomial tests on one multiplier}\label{polyproof18}
\begin{proof}[Proof of Theorem~\ref{polytail18}]
For finitely many test primes the simultaneous sieve is periodic
in every variable. Its density in translated boxes tends uniformly
to its Haar probability by counting residue classes. A prime value
equal to a test prime can escape this sieve. For fixed \(v\) and
prime this requires one of finitely many fixed polynomial values,
each attained on \(O(M^{b-1})\) points of any such box. Indeed,
induct on the number of variables, separating the exceptional
fibers on which a nonzero leading coefficient vanishes and using
the univariate root bound on all other fibers. Passing through
increasing finite prime sets now gives the claimed pointwise bound.

We record a uniform estimate on the atoms of polynomial values.
If \(Q\) is any fixed nonconstant integral polynomial of total
degree \(j\), then for a Haar vector \(\mathbf z\) of the
appropriate dimension and integers \(n\ge1,t\),
\[
 \Pr(Q(\mathbf z)\equiv t\bmod n)
                   \ll_Q n^{-1/(2j)}.
\]
Choose a primitive integral vector where the top homogeneous
part is nonzero by choosing a nonvanishing integer vector and
dividing by its content. Complete it to a unimodular basis by
the Euclidean algorithm. The change of variables preserves Haar
measure. Fixing the other coordinates now gives a polynomial in
one variable with fixed nonzero leading coefficient \(c\).
At a prime power \(l^e\Vert n\) factor that polynomial minus \(t\)
over an algebraic closure of \(\Q_l\), using lifts of the other
coordinates in \(\Z_l\). If the order is at least \(e\), the
variable \(x\) satisfies \(v_l(x-\alpha_0)\ge(e-v_l(c))/j\) for some root \(\alpha_0\). Each of the resulting \(j\)
balls intersects \(\Z_l\) in a set of measure at most
\(l^{-(e-v_l(c))/j}\), by the ultrametric inequality and
integrality of valuations in \(\Q_l\). Multiplying gives
\(j^{\omega(n)}|c|^{1/j}n^{-1/j}\), which implies the estimate
after absorbing finitely many small primes.

Take \(r\ge1\) independent phase vectors. There are \(m=kr\)
prohibited residues at each retained prime before counting
coincidences. They have the form
\(-A_jB_j^{-1}a^{-P_j(\mathbf z_i)}\).
Omit also the finitely many primes dividing the nonzero
numerators of \(A_j B_{j'}-A_{j'}B_j a^t\) for constant
differences \(P_j-P_{j'}=t\). This only increases the sieve
upper bound. Coincidences within those pairs on one phase are
now impossible.

Reveal the phase vectors in order. Write \(\mathcal F_i\) for the
sigma-algebra generated by the first \(i\) vectors and take
\(\mathcal F_0\) trivial. At step \(i\) count coincidences of residues of two tests
in the new vector, and of one new test with a test in a previous
vector. There are at most \(km\) pairs at this step. Conditional
on \(\mathcal F_{i-1}\), each such coincidence at a retained
prime \(\ell\) has probability
\[
            \ll d_\ell^{-\alpha},\qquad
            d_\ell=\operatorname{ord}_\ell(a),
\]
for a fixed \(0<\alpha\le1/2\). Indeed, for a pair in the
same vector, constant differences were handled above. Otherwise
the coincidence is impossible or specifies one residue modulo
\(d_\ell\) of the nonconstant difference polynomial. For an
earlier vector its residue is now fixed, so the same assertion
uses just the new polynomial \(P_j\). Apply the atom estimate
to this finite list of polynomials, uniformly in the target
residue.

For \(R\ge2\) the order count of Lemma~\ref{short16} gives
\[
 \sum_{\ell>R,\ \ell\nmid a}\frac1{\ell d_\ell^\alpha}
               \ll_{a,\alpha} R^{-\alpha/2}.
\]
In fact on \(L<\ell\le2L\) the orders exceeding \(\sqrt L\)
cost \(O(L^{-\alpha/2})\) by counting integers. The others
cost \(O_a(L^{-1}\sum_{j\le\sqrt L}j^{1-\alpha})\) since
the primes of order \(j\) divide \(a^j-1\). Sum the geometric
tail. For the pairs at step \(i\), let \(W_i(R)\) denote
the sum of \(1/\ell\) over coincidences at retained primes
\(\ell>R\), counted with pair multiplicity. Thus
\[
       \mathbb E(W_i(R)\mid\mathcal F_{i-1})
                          \ll km R^{-\alpha/2}.
\]
Fix an integer \(R_0\ge2m\) of size \(O(m)\) exceeding all
the primes excluded by the fixed tests and the constant
differences. For \(i\ge1\) let \(R_i\) be the least integer
\(R\ge R_0\) with \(W_i(R)\le1\). The preceding bound and
Markov's inequality show that it exists almost surely, and
for integers \(R\ge R_0\),
\[
   \Pr(R_i>R\mid\mathcal F_{i-1})\ll km R^{-\alpha/2}.
\]
In particular,
\[
 \mathbb E\big((\log R_i)^k\mid\mathcal F_{i-1}\big)
                         \le (C\log(2m))^k
\]
with \(C\) independent of \(r\). To see this, integrate the
tail of \(\log R_i\) against \(k s^{k-1}\,ds\), using one up
to \(s=C'\log(2m)\) and \(O(km e^{-\alpha s/2})\)
afterwards. Choose \(C'\) sufficiently large in terms of the
fixed data. Since \(R_i\) depends only on \(\mathcal F_i\),
successive conditioning now gives
\[
             \mathbb E\prod_{i=1}^r(\log R_i)^k
                      \le (C\log(2m))^m .                 \tag{*}
\]
No independence of the cutoffs is asserted.

Fix the vectors. Apply the square weights from the proof of
Theorem~\ref{sparse15} to the progression index \(w\) in
\(v=v_0+qw\). Use the primes \(R_0<\ell\le x\)
with \(\ell\nmid q\), where \(Z=H^{1/10}\) and
\(x=Z^{\kappa/m}\) for a sufficiently small absolute
\(\kappa>0\). First suppose \(x\ge2\).
The change of variable on residues is bijective. Let
\(\nu_\ell\) be the number of distinct prohibited residues
at \(\ell\) from all \(m\) tests. The number surviving
is at most
\[
       2H\prod_{\ell}(1-\nu_\ell/\ell)+O(H^{3/5})
\]
on this support, with an absolute error constant.
Indeed \(\nu_\ell\le m<\ell/2\), the mean of \(\log d\)
under the unrestricted squarefree weights is
\(O(m\log x)\le(\log Z)/2\) by the choice of \(\kappa\),
and the remainder \(O(Z^6)\) uses only \(|\lambda_d|\le d\)
and \(\nu([d,e])\le de\).

At a test prime credit step \(i\) with \(k\) residues only
when \(\ell>R_i\). The number lost from that credit is bounded
by the pairs at this step that coincide at \(\ell\).
Indeed each repeated residue has an earlier occurrence within
the step or in a preceding vector, even if that vector received
no credit. After division by \(\ell\) and summation this costs
at most \(W_i(R_i)\le1\) at step \(i\). Hence
\[
 \begin{split}
 \prod_{\ell}(1-\nu_\ell/\ell)
 &\le e^r\prod_{i=1}^r
    \exp\left(-k\sum_{\substack{R_i<\ell\le x\\\ell\nmid q}}
                              \frac1\ell\right)\\
 &\le e^r\prod_{i=1}^r
       \left(C\,\frac{q}{\varphi(q)}
                      \frac{\log R_i}{\log x}\right)^k .
 \end{split}
\]
The second inequality uses Mertens' estimate and
\(\exp(\sum_{\ell\mid q}1/\ell)\le q/\varphi(q)\).
It remains true for \(R_i\ge x\) by increasing \(C\) to
at least one. In particular the cutoffs need not dominate
the prime divisors of the progression step.

By independence of the original draws, the expected count
passing \emph{all} tests is \(\sum_{v\in I}\beta_{\rm pol}(v)^r\).
Passing all tests entails passing the restricted sieve.
Averaging its bound and using \((*)\) gives
\[
 \frac1H\sum_{v\in I}\beta_{\rm pol}(v)^r
 \le \left(\frac{C m\log(2m)}{L_q}\right)^m+O(H^{-2/5}).
\]
The error can be absorbed by enlarging \(C\) uniformly in
\(m\). Indeed for \(B>0\) the maximum of \(y\log(B/y)\)
over \(y>0\) is \(B/e\). Take
\(B=\log(2H)/(C\log 2)\), so the displayed power is at
least \(\exp(-B/e)\). If \(x<2\) then \(\log H\ll m\)
and the trivial bound suffices. Since \(m=kr\) this proves
the moment inequality for integers. The power mean inequality
at \(r=\lceil u\rceil\) yields the stated form for all
\(u>0\).

For \(t\) sufficiently large take
\(r=\lfloor\epsilon t/\log(2+t)\rfloor\). Markov's
inequality bounds the exceptional proportion by
\((C_1r\log(2+r)/t)^{kr}\). Choose a fixed small
\(\epsilon>0\) making the base at most \(1/2\) and use the
trivial estimate on bounded \(t\). For the subset assertion
apply H\"older at \(u=y\ge1\), which costs
\((H/h)^{1/y}\le e\) before taking the \(k\)-th root.
Finally use \(q=1\) on consecutive dyadic intervals of
length \(2^j\). The reciprocal sum on such an interval
is \(O_u((1+j)^{-ku})\), proving convergence.
\end{proof}

\paragraph{Which estimates on the phases suffice?}
The moment and threshold bounds extend to a probability law on
a vector \((Y_1,\ldots,Y_k)\) of profinite integers in place
of \((P_1(\mathbf z),\ldots,P_k(\mathbf z))\). Suppose for some
\(\alpha>0\) and every retained prime \(\ell\) that each \(Y_j\)
and each nonconstant difference \(Y_i-Y_j\) gives mass at most
\(C d_\ell^{-\alpha}\) to any one residue modulo \(d_\ell\).
Require every constant difference to be an integer satisfying
the same noncoincidence condition as in the theorem. Define
the local probability by substituting \(Y_j\) in the exponents.
Taking independent copies of this vector gives the conditional
coincidence bound above directly, with \(\alpha\) reduced to
\(1/2\) if necessary. The rest of the proof is unchanged.
The resulting statement concerns the local probability.
To pass to frequencies of actual primes one needs the separate
finite-test comparison at the beginning of the proof.

\paragraph{Zero probability with no finite obstruction.}
Take an even \(a\), all \(A_j=B_j=1\), and \(v=a^d\)
with \(d\ge0\). Then \(\beta_{\rm pol}(v)=0\). Indeed put
\(Y=d+P_1(\mathbf z)\). The atom estimate at modulus \(2^e\)
shows that the two-adic component of \(Y\) is nonzero almost
surely. If its valuation is \(h\), choose any prime divisor
\(\ell\) of \(a^{2^h}+1\). It is odd, does not divide \(a\)
and has \(d_\ell=2^{h+1}\). Since
\(Y\equiv2^h\bmod 2^{h+1}\), the first test then fails at
\(\ell\). Yet if \(d+P_j(\mathbf z_0)=0\) in the profinite
integers for every \(j\) at a common \(\mathbf z_0\), every
finite set of tests passes on a neighborhood of \(\mathbf z_0\).
All tested values there are congruent to two at the specified
odd primes. This occurs for \(k=1\) and \(P_1(n)=n\).

In particular at \(p=2\), every multiplier \(v=2^d\)
in Theorem~\ref{sparse15} has \(\beta(v)=0\), even for an
arbitrary fixed integer shift \(c\). Use \(Y=z+c+d\) and
\(a=2\) in the same argument. Thus almost every profile in
any interval limit excludes all these coordinates at once,
by vanishing upper Banach density and countable subadditivity.
This leaves open their occurrence along sparse subsequences.

\section{A normal law inside a rank-growth family}\label{specialseven}
We illustrate a different sampling problem. The fields in this section come from values of a quartic form. The ambient counting law in Theorem~\ref{law} alone cannot be conditioned on a sparse subfamily. We give a separate argument using the local densities in that construction. For the general multivariate prime-divisor framework see El-Baz, Loughran and Sofos \cite{els7}. Here the extra steps are the discriminant constraint on the product, the joint sieve and the removal of repeated fields.

\begin{proposition}[Genus rank and simultaneous class groups]\label{weightedseven}
Let \(t\ge1\) be fixed, \(m=t+5\), and put \(E:y^2=x^3+x+2\), \(K=\Q(\sqrt{-403})\). In this section \(n\) denotes a level rather than a group exponent. Following the sixty-three character proposition in \cite{strict}, put
\[
 F_0=\Q(\sqrt2,\sqrt3,\sqrt{31},\sqrt{55},\sqrt{47})
\]
and let \(N_*\) be the compositum of the splitting field of \(x^3-x^2-3x-7\) with \(\Q(\sqrt{13})\). Write \(K_n\) for the maximal \(23\)-extension over \(K\) inside its ray class field of modulus \(23^n\mathcal O_K\). There is a family of totally real multiquadratic \(F/\Q\), of degree \(2^m\), counted up to absolute discriminant \(X\) by
\[
 (c_t+o(1))X^{1/2^m}(\log X)^{t-1},\qquad c_t>0.
\]
Every member satisfies \(\rk E(F)\ge \rk E(F_0)+t\). For all \(n\ge1\) it admits norm-compatible quotients
\[
 \operatorname{Cl}(FN_*K_n(E[23^n]))[23^\infty]\twoheadrightarrow
 (C_{23^{n-1}})^{6\cdot2^m+62}\oplus E[23^n]^t .
\]
On this same family with uniform field measure,
\[
 \frac{\dim_{\F_2}\Gen(F)-3t\log\log X}{\sqrt{3t\log\log X}}
 \ \Longrightarrow\ N(0,1).
\]
In particular the ordinary genus rank is unbounded in probability in a family carrying these fixed-level quotients. The genus group here is that of \(F\), not the genus group of the division field.
\end{proposition}
\begin{proof}
Use \(G(u,v)=v(u+v)(u^2-uv+2v^2)\) in the rational
construction of \cite[Theorem G]{seven}. Take a finite set of primes
containing \(2,7,23\), all primes ramifying in \(F_0 N_*\),
all primes of bad reduction and all primes through five.
Prescribe a primitive congruence with nonzero square value
locally. Indeed for \(v\) a square of sufficiently high valuation,
\(G(1,v)/v\) is close to one. Use openness and the Chinese
remainder theorem, fixing valuations as well. Take a small
sector with \(G>0\) bounded away from its roots on the unit
circle and avoiding nonidentity rational linear symmetries on
\(G=1\). These form a finite group by permutation of the roots
with finite scalar kernel. Require squarefree values away
from the fixed primes with pairwise disjoint nonempty varying
supports ordered by increasing norm products. These yield \(t\)
independent quadratic generators for \(L\) also over \(F_0N_*\)
by their private ramified primes.

Each class \(d\) gives a point on \(dy^2=x^3+x+2\)
with \(x=u/v\), since \(G(u,v)/v^4=x^3+x+2\). Delete the
finitely many directions giving torsion by Northcott applied
to the original curve and points of degree at most two.
All pairs are primitive, so this removes only boundedly many
per block. The independent characters give the rank gain.
Each twist has sign \(+1\) since \(w(E)=+1\), the character
is positive at infinity and trivial at bad primes.
By the parity and localization calculation in
\cite[Corollary E and the proof of Theorem G]{strict}, the
rational Selmer corank at \(23\) on such a character is even
and at least one, hence at least two, while its local image
above \(23\) has corank at most one. Rational character
projectors give at least \(t\) in the kernel corank.

The separate ray and division field input is Theorem J and
the proposition on sixty-three quadratic characters of
\cite{strict}. They give the displayed norm-compatible quotient
with one elliptic factor per unit of kernel corank for any
multiquadratic \(F\supseteq F_0\) unramified at \(23\) and
disjoint from \(N_*\). Indeed \(F_0\) has degree \(32\) by
valuations and is unramified at \(23\). The splitting field of
the cubic has group \(S_3\) by the rational root test and
negative discriminant. The only real quadratic subfield of
\(N_*\) is \(\Q(\sqrt{13})\), absent from \(F_0\).
Local prescriptions and private primes then give the required
conditions for \(F=F_0L\). Project onto \(t\) elliptic factors
at every level. The norm-compatible assertion uses this
external input. The normal limit requires only the sampling
argument below. 
 Here \(L\) is recovered uniquely from \(F\) as the largest subfield unramified at all primes ramifying in \(F_0\). Indeed a character nontrivial on the \(F_0\)-factor is ramified at one of these primes, where all \(L\)-characters are trivial.

For \(G(u,v)=v(u+v)(u^2-uv+2v^2)\), write \(z_i\) for the product of the primes outside the exceptional set dividing the \(i\)-th value. These products are squarefree, pairwise coprime, and the primes in them are exactly the varying ramified primes. Lemma~\ref{gen} gives
\[
 \dim_{\F_2}\Gen(F)=\sum_{i=1}^t\omega(z_i)+O_t(1),
\]
since odd ramified primes have inertia rank one and the real correction has rank at most one. We show that the \(t\) counts individually centered at \(3\log\log X\) and divided by \(\sqrt{3\log\log X}\) converge jointly to independent standard normals.

We recall the box argument of \cite[Theorem G]{seven}. For fixed \(\tau>1\) partition the variables \(\sqrt{z_i}\) into intervals \((\tau^j,\tau^{j+1}]\). Keep the increasing order, and the product at most \(U\), where \(U\) is a fixed positive multiple of \(X^{1/2^m}\). Before sieving, the intervals refer to the same fixed multiples of \(|G(u_i,v_i)|^{1/2}\) as in that proof. The proportion of boxes by point mass that meet the product boundary has upper limit \(O_t(\tau^t-\tau^{-t})\) as \(\tau\downarrow1\), by the integral comparison proved below. For fixed \(\tau\), tied indices and boxes with some \(j<\log U/(\log\tau\log\log X)\) have negligible mass. Indeed for \(t\ge2\) at total index \(l\) the number of such index tuples is
\[
 O_{t,\tau}((1+\log U/\log\log X)(1+l)^{t-2})
\]
and each costs \(O_{t,\tau}(\tau^l)\). Sum through \(\log_\tau U\). For \(t=1\) the discarded initial interval costs \(O_\tau(U^{1/\log\log X})\). Thus in the remaining product boxes the planar scales \(R_i\asymp\tau^{j_i/2}\) satisfy \(\log\log R_i=\log\log X+O_{t,\tau}(1+\log\log\log X)\).

First impose only the finitely many sieve conditions through a fixed large prime cutoff \(B\) and all fixed congruences. Conditional on an accepted residue vector of this finite sieve, the blocks are independent. In a planar block of scale \(R\) the region is a fixed bounded piecewise smooth annular sector dilated by \(R\). For every squarefree modulus \(a\) supported on primes exceeding \(B\), the residue distribution has total variation error \(O_{B,\tau}(a/R+a^2/R^2)\) from uniform. This follows by counting in each residue cell with the fixed congruence, with error \(O_{B,\tau}(1+R/a)\) per class from the boundary. At a good prime \(\ell>B\), the probability of divisibility for a uniform pair is
\[
 \pi_\ell=\frac{1+(\ell-1)(3+(\frac{-7}{\ell}))}{\ell^2},
\]
by counting the zero vector and the distinct projective roots. Hence both \(\sum_{\ell\le W,\ell>B}\pi_\ell\) and the corresponding sum of Bernoulli variances equal \(3\log\log W+O_B(1)\) by \cite{mertens}.

Set \(J=(\log\log X)^{1/4}\), \(W=R^{1/J}\). For every fixed positive integer \(k\) the moments up to order \(k\) of the sum of the divisibility indicators through \(W\) differ from the independent Bernoulli moments by at most
\[
 O_{B,\tau,k}(W^{2k}/R+W^{3k}/R^2).
\]
Expand into at most \(O_k(W^k)\) terms with modulus at most \(W^k\). This error still tends to zero after any fixed power of \(\log\log X\). For the independent sum each cumulant of fixed order at least two is \(O_k(\sum\pi_\ell)\), so after normalization all cumulants above two vanish in the limit. The method of moments applies since the normal law is moment determinate. Replacing the center and variance by \(3\log\log X\) is harmless by the bounds on \(R\) and \(\log J\). Primes larger than \(W\) contribute deterministically \(O(J)\) to each count since \(0<|G|\ll R^4\). The finite primes at most \(B\) contribute \(O_B(1)\). Both errors disappear on the normalized scale. This proves uniform weak convergence on the remaining boxes, for every accepted residue vector.

Here are details for the exclusions. A prime \(\ell\) beyond
the cutoff rules out \(O(R^2/\ell^2)\) nonprimitive pairs
when \(\ell\ll R\), and none otherwise. A depth \(j=1,2\)
projective root gives a planar lattice of index \(\ell^j\).
If there are two independent points in the box the lattice has
covering radius \(O(R)\), by using even their sublattice.
Disjoint cells give \(O(R^2/\ell^j)\) points. Otherwise there
are at most two primitive points on the one line. A prime
square divides a single factor of degree at most two at primitive
pairs, hence \(\ell\ll R\), so even the accumulated constant
term is \(O(R)\). For common primes of blocks with \(R\le R'\),
multiply the depth-one bounds through \(\ell\le R\).
Above this threshold each first value has boundedly many prime
divisors, each costing \(O((R')^2/R)\) in the other block.
This gives relative loss \(O_{t,\tau}(1/B+1/\min R_i)\).
The local densities are positive since a projective direction
avoiding the roots exists, and their product converges to a
positive number by the same prime-square and common-prime bounds
modulo \(\ell^2\).

The prime sets of the generators are recovered by grouping
equal inertia subgroups in \(L\). The ordering and fixed
valuations then recover each positive value. On the smooth
projective surface \(G(x)=G(x')\), smoothness following
from separability, a line with nonzero generic value is a
graph of a linear symmetry. Indeed if one of its two projections
has rank one then both do by separability. The two linear forms
are then proportional by the equation, contradicting injectivity.
Graphs over \(\Q\) are excluded by the sector except for the
identity, and nonrational lines have at most one rational point.
By \cite[Theorem 5.2]{ps18} an auxiliary hypersurface of degree
\(O(R^{3/4})\) contains all points of height \(O(R)\) without
containing the surface. The curve degrees \(e\) in the intersection
sum to \(O(R^{3/4})\), with nonrational components costing
\(O(R^{3/2})\) points by intersection with conjugates.
Off lines the rational components cost
\(O(e^2 R^{2/e}\log^{12}(2R))\) each by \cite[Theorem 1]{bck18}.
Use \(e^2\le7e\) for \(2\le e\le7\), then \(R^{2/e}\le R^{1/4}\)
for \(e\ge8\). This gives \(o(R^2)\) exceptional points with
at most two primitive lifts each.

The absolute discriminant equals a fixed constant times
\((\prod z_i)^{2^{m-1}}\) by tame inertia and the fixed local
conditions. Planar volumes in each sector are a fixed multiple
of interval length for \(\sqrt{z_i}\) by homogeneity. Thus the
field count has main term a positive constant times
\[
 \frac1{t!(t-1)!}\int_0^{\log U}e^v v^{t-1}\,dv
             \sim\frac{U(\log U)^{t-1}}{t!(t-1)!},
\]
by integrating in the coordinates \(\log\sqrt{z_i}\) with sum
\(v\). The boundary comparison used above follows by replacing
\(U\) by \(U\tau^{\pm t}\), first taking the large-volume limit,
then letting \(\tau\downarrow1\).

 Thus expectations of bounded continuous tests have the same limit after the full sieve and passage to fields. Let first \(X\), then \(B\), tend to infinity and finally let \(\tau\downarrow1\). Taking the normalized sum of the \(t\) coordinates proves the claim. This proof does not transfer unbounded moments by a total variation estimate.
\end{proof}

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880868}{\texttt{10.5281/zenodo.25880868}}.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

Use Python 3.12 with assertions enabled. From the \texttt{checks}
directory run the CPU scripts below with the Python interpreter.
Each has reference output with the same stem and extension
\texttt{.txt}. The files for independent CPU reproduction need
no GPU software. The historical GPU comparisons describe the
separate generation of the prime lists.

The program \texttt{genus18.py} checks the period and the simultaneous polynomial sieve fraction. Compare the output with \texttt{genus18.txt}.

For Proposition~\ref{prof14} the GPU implementation streams primes from a local CUDA adapter
in sixteen disjoint batches and runs the mask exclusions on the host.
The portable \texttt{density14\_cpu.py} uses Eratosthenes, direct
periods and residue membership. Both produce the same 3,957,809
primes through \(2^{26}\) as checked by count and digest and identical
summary data and mask digests. The CPU check is sufficient.

The GPU implementation and \texttt{period13\_cpu.py}
extend Proposition~\ref{period12} to a larger finite test with
\(M=27720,\ B=512,\ c=0\) and test primes through \(2^{25}\).
The former uses a CUDA sieve for primes and processes congruences
on the host. The latter uses Eratosthenes and the shortest
period at each prime. For \(p=2,3,5,7\), the respective upper
bounds on the number of simultaneous occupied positions are
\(139,106,91,83\). When \(p=2\) and multiplier one recurs,
\(s\) must be a power of two along its occurrences, since an odd
factor greater than one gives a factorization of \(1+2^s\).
There are 60 eventual residues of these powers modulo \(27720\).
In this restricted union 248 of the other 511 multipliers remain
possible and at most 136 of them fit any one residue. Thus the
test gives exclusions independently of any conjecture on Fermat
primes. It does not verify the density premise of
Theorem~\ref{freq13}.

For Proposition~\ref{period12} we used \(M=2520,\ B=256,\ c=0\) and all prime divisors of \(p^{(p-1)M}-1\) up to \(2^{24}\). Write \(a\) for the number of nonempty masks, \(b\) for the number of unordered pairs of such masks with empty intersection and \(d\) for the largest number of simultaneous survivors at a single residue.
\[
\begin{array}{r|rrrr}
 p&|\mathcal R|&a&b&d\\\hline
 2&59&256&9497&78\\
 3&78&128&928&59\\
 5&85&78&25&50\\
 7&99&77&403&45
\end{array}
\]
The GPU implementation uses PrimeLabCUDA 2.0.0 on an NVIDIA RTX 3050 Laptop GPU in four batches for the prime stream. The host marks residue classes with successive inverse powers. The separate \texttt{profiles12\_cpu.py} uses Eratosthenes, reduces the test exponent for a prime \(\ell\) by taking its gcd with \(\ell-1\), and compares by direct gcd with the product of eligible primes. The digest of \(1\,077\,871\) primes and all four digests of the full masks agree. These finite obstructions do not decide which patterns recur.

We tested the finite obstruction in Theorem~\ref{window10} for \(p=2,3,5,7,11\), \(b\ge2\), \(256p^b<2^{27}\), and all multipliers through 256. The GPU implementation uses PrimeLabCUDA 2.0.0 on an NVIDIA GeForce RTX 3050 Laptop GPU in eight successive batches. The host extracts the multipliers by division. The separate \texttt{levels11\_cpu.py} uses Eratosthenes and direct lookup of the candidate integers. The stream of \(7\,603\,553\) primes hashed as four little-endian bytes per prime and all 43 rows agree. The first offending cutoff is the smaller of the first lower-row multiplier and the second top multiplier, ignoring missing values. At \(p=3,b=8\) it is \(8,8,6\) for \(k-b=0,1,2\). The example checks the dependence on the upper endpoint, without asserting recurrence.

The sieve in \texttt{dyadic7\_cpu.py} reproduces the digest and bins of the GPU implementation (PrimeLabCUDA 2.0.0, RTX 3050 Laptop) in Section~\ref{dytab7}. Each successive root rounded down on a grid of step \(1/B\), \(B=10^{14}\), loses less than \(2/B\) by contraction on \([1,\infty)\). The numerator and denominator thus have relative error at most \(2/B\) from below. Including division gives absolute error at most \(5/B\) per probability and per variance term by the Lipschitz bound one.

For Section~\ref{layertable}, the GPU implementation uses PrimeLabCUDA 2.0.0 on an NVIDIA RTX 3050 Laptop GPU. The independent sieve in \texttt{layers\_cpu.py} matched the ordered digest for \(1{,}978{,}493\) primes, of which \(988{,}915\) were one modulo eight. The CPU script certifies the finite sums by integer arithmetic. No limit theorem relies on these finite checks.

The table in Section~\ref{tableinertia} is computed with \texttt{inertia\_cpu.py}. The independent PrimeLabCUDA run on the same GPU produced the identical ordered-list digest for \(4{,}062{,}450\) primes. No simulation enters the limit theorems.

The script \texttt{genus\_cpu.py} evaluates the intervals in Corollary~\ref{quartic} by integer arithmetic using \(2{,}880{,}504\) primes congruent to one modulo four. Its independent Eratosthenes sieve and the CUDA sieve using the GPU implementation on an NVIDIA GeForce RTX 3050 Laptop GPU produced the same SHA-256 digest of the ordered sequence encoded as little-endian four-byte integers. The proof of the interval uses only the integer calculation and the tail bound. The script \texttt{moments.py} checks the character calculation on small groups. The interval script also checks \(364\) cyclic quartic sign configurations and \(8454\) exponent-list cases with repetition across three primes. These finite tests complement the counting proof. They do not compute the full class groups of the division fields.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The check \texttt{quarticTail} in \texttt{DiscreteBounds.lean} verifies the final integer comparison bounding the tail in Corollary~\ref{quartic}. The program \texttt{ranks\_check.py} reconstructs the two finite products using integer square roots and outward rounding. It also computes sample kernels by enumeration. The limiting law requires the analytic estimates in the text.

\section{Scope and provenance}
Theorem~\ref{sparse15} bounds frequencies for multipliers in
every translated interval. It leaves the question of a single
exception in Theorem~\ref{freq13} undecided.
Theorem~\ref{transition8} does not decide the asymptotics of the prime sum at every proportional length. The limit formula of Corollary~\ref{critical8} does not assume or prove simultaneous primality for infinitely many exponents.
Theorem~\ref{critical9} transfers a convergence question to primes in exponential sequences and settles neither their infinitude nor their finiteness. The law describes the reduced ordinary genus group under discriminant ordering. A distribution of the full class group, relative errors throughout the discriminant transition in Theorem~\ref{rare20} and absolute minimality of the degree among all class group constructions remain outside its scope. The genus construction and the underlying abelian counting techniques have classical precedents. Priority for the group-valued formulation remains to be checked independently. ChatGPT and Codex assisted with source searches, proof development, drafting and computational checks.

\subsection*{Open questions}
\begin{enumerate}
\item For one fixed multiplier in Theorem~\ref{freq13},
does the prime event always have zero upper Banach density?
At \(p=2\), can one prove \(\beta(v)=0\) for every odd \(v>1\)
that survives every finite list of tests?
\item Can the factor \(\log(2+u_*)\) be removed from the
uniform moment bound in Theorem~\ref{polytail18}, even for
a single linear phase on consecutive integers?
The proof discards the primes up to twice the number of
sampled tests before it estimates repeated residues.
\item In Theorem~\ref{rare20}, what is the width of the transition
when \(L(A)/\log X\to1\)? Can one also obtain relative errors
when \(t(A)-m_X\) grows faster than \(\sqrt{m_X}\)?
\end{enumerate}

\end{document}